%% file: Goel_lower_bounds_algebraic_space_bounded_semidefinite_proof_systems_expanded_v4.tex
\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{calc,shapes.geometric}

\definecolor{unknownK}{gray}{0.90}
\definecolor{priorK}{RGB}{212,228,244}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Expanded Version of "Lower Bounds for Algebraic, Space-Bounded, and Semidefinite Proof Systems"},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\blk}{\operatorname{blk}}
\newcommand{\Sat}{\operatorname{Sat}}

\newcommand{\PC}{\mathrm{PC}}
\newcommand{\SoS}{\mathrm{SoS}}
\newcommand{\NCSoS}{\mathrm{NC\text{-}SoS}}
\newcommand{\GIP}{\mathrm{GIP}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\LTF}{\mathrm{LTF}}

\newcommand{\Tseitin}{\mathrm{Tseitin}}
\newcommand{\MaxCut}{\mathrm{MaxCut}}

\newcommand{\Pf}{\operatorname{Pf}}

\newcommand{\Arf}{\operatorname{Arf}}
\newcommand{\Sub}{\mathrm{Sub}}
\newcommand{\Part}{\mathrm{Part}}
\newcommand{\IPS}{\mathrm{IPS}}
\newcommand{\NCPC}{\mathrm{NC\text{-}PC}}
\newcommand{\NCNS}{\mathrm{NC\text{-}NS}}

\title[Expanded: Lower Bounds for Algebraic, Space-Bounded, and Semidefinite Proofs]{Expanded Version of ``Lower Bounds for Algebraic, Space-Bounded, and Semidefinite Proof Systems''}
\author{Dave Goel}

\skip\footins=7pt plus 11pt minus 3pt

\usepackage{enumitem}
\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}
\vspace{-26pt}
\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24685414}{November 30, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GLOFU.FXZVE}{mathpreprints.org/GLOFU.FXZVE}
\end{center}
\vspace{-8pt}
\medskip
\begin{center}
\small\textbf{NOTE:} This is an expanded version of the more focused article~\cite{GoelFocused}: \url{https://hexagonmath.org/2611.01492}
\end{center}
\medskip
\vspace{-8pt}

\begin{abstract}
This longer edition reproduces verbatim the full proofs of all four core lower-bound theorems from the companion focused paper (Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos}) and adds four further groups of results (Sections~\ref{sec:ext-positivstellensatz}--\ref{sec:polar-contextuality}). Section~\ref{sec:ext-positivstellensatz} gives further degree lower bounds and exact degrees for polynomial and matrix positivity certificates, including a compact set on which some positive polynomials have no Putinar certificate. Section~\ref{sec:ext-frege} proves memory and decision-diagram depth lower bounds when proof lines test properties of graphs. Section~\ref{sec:ext-ips-nc} proves size lower bounds in the Ideal Proof System, where a refutation is one algebraic expression (for most random instances in Sections~\ref{subsec:ml-formula-ips}--\ref{subsec:kpass-oabp-ips}, and an explicit instance in Section~\ref{subsec:comb-ips}). Section~\ref{sec:polar-contextuality} determines the classical and quantum maxima for three families of binary orthogonal polar graphs and identifies exactly when the quantum maximum exceeds the classical one.

More specifically, Section~\ref{sec:ext-positivstellensatz} confirms a case of a conjecture of Baldi and Ko\v{c}vara (an $\Omega(\varepsilon^{-1/4})$ Putinar lower bound for two transversal Archimedean constraints) on curved non-polyhedral Euclidean lenses, records explicit degree separations on product powers of the classical Jacobi--Prestel compact non-Archimedean domain, and proves an exact weighted-variance P\'olya degree law on the simplex and an exact $\ell_\infty$-versus-$\ell_1$ Krivine degree law comparing the cross-polytope and the hypercube. It also establishes linear-degree $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen lower bounds on $M$-fold products of Stein--Lyapunov, Quantum-Gaussian Heisenberg covariance, and Schur--Carath\'eodory--Fej\'er spectrahedra. Section~\ref{sec:ext-frege} proves memory-versus-axiom-load (space--download) and arbitrary-size directed acyclic graph (DAG) depth barriers across six classes of graph gates with any number of edges on a fixed number of vertices (over finite semirings and finite groups, with each edge switched by a function of boundedly many variables). Section~\ref{sec:ext-ips-nc} proves three size lower bounds for linear-multiplier variants of the Ideal Proof System ($\IPS_{\mathrm{LIN}}$ and $\IPS_{\mathrm{LIN}'}$). For most random parity-check or graph instances, it proves $N^{\Omega(\log N)}$ lower bounds for unbounded-depth syntactic multilinear formulas modulo any even integer, and exponential lower bounds for sums of $k$-pass oblivious algebraic branching programs ($\mathrm{oABP}$s) away from characteristic~$2$ when $k$ is small. For one explicit matching axiom, it proves linear and near-linear lower bounds on the vertex/order parameter~$d$ across seven combinatorial matrix and hypergraph multiplier families. Section~\ref{sec:polar-contextuality} derives the exact independence numbers $\alpha$ (by an $\F_2$-Gram-rank and Arf-invariant argument) and Lov\'asz numbers $\vartheta$ (from the graph spectra) of the families $VO^+(2m,2)$ and $NO^\pm(2m,2)$, establishing an exact $m=4$ contextuality phase transition on $VO^+/NO^+$ versus strict separation on $NO^-$ for every $m \ge 3$ (with $\vartheta/\alpha$ growing exponentially in~$m$).\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.0}{6.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-30, 16:12 UTC} --- v1.30: \href{https://doi.org/10.5281/zenodo.24685414}{doi:10.5281/zenodo.24685414} (latest \href{https://doi.org/10.5281/zenodo.24685413}{24685413}) $\cdot$ \href{https://hexagonmath.org/2611.01491}{Hexagon 2611.01491}
\item \textbf{2026-12-01, 09:37 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24712654}{doi:10.5281/zenodo.24712654}
\item \textbf{2026-12-01, 22:00 UTC} --- v3.10: \href{https://doi.org/10.5281/zenodo.24731617}{doi:10.5281/zenodo.24731617} $\cdot$ \href{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/v3.10}{GitHub v3.10}
\item \textbf{2026-12-23, 18:50 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25577638}{doi:10.5281/zenodo.25577638} $\cdot$ \href{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/expanded-v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/v3.10/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000017} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000017&version=1} registers 21 selected statements, covering Theorems~1.1--1.4, on tag \url{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/v3.11/lean} ). All 38 checked statements (Theorems~1.1--1.4, Lemmas~3.1, 3.2, 4.1, and~5.1, Remark~2.1, and the in-text supporting claims of~Sections~2--5) are proved unconditionally using only Lean's three standard axioms. All additional expanded-edition sections (Sections~6--9 on extended scalar and matrix Positivstellensatz separations, graph-test and semiring Frege space, Ideal Proof System lower bounds, and polar-graph contextuality, plus~Section~10 open problems) are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\input{fig1_before_after_v220.tex}

A proof system is a fixed set of rules for writing mathematical proofs. A lower bound shows that, under those rules, every proof of certain hard instances must be long, need much working memory, or have high polynomial degree. Since Cook and Reckhow~\cite{CR79} formulated propositional proof complexity as the structural program for separating $\mathsf{NP}$ from $\mathsf{coNP}$, the field has charted a rich hierarchy of algebraic, space-bounded, and semialgebraic proof systems---surveyed in the monographs and overviews of Kraj\'{i}\v{c}ek~\cite{Kra19}, Razborov~\cite{Raz16}, Nordstr\"om~\cite{Nor13}, and Fleming, Kothari, and Pitassi~\cite{FKP19}. While superpolynomial lower bounds for unrestricted Frege systems remain open, this expanded edition presents both the four core lower-bound theorems of the companion focused article~\cite{GoelFocused} (Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos}, reproduced verbatim) and four further groups of results (Sections~\ref{sec:ext-positivstellensatz}--\ref{sec:polar-contextuality}).

The four core areas addressed in Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos} are:
\begin{enumerate}
  \item \emph{Free-variable non-commutative algebraic proof systems} (Theorem~\ref{thm:nc-pc-ns}, Section~\ref{sec:nc-pc-ns}), extending non-commutative formula and algebraic proof analyses~\cite{Nis91,LTW18} with an exact full two-sided $\ge k^n$ written-out monomial-size lower bound over every nonzero unital associative ring $R$ (versus degree-$2$, $O(k^2 n)$ dynamic $\NCPC^{\mathrm{left}}/R$; as an algebraic formula, the static multiplier has size $O(kn)$, Remark~\ref{rem:nc-formula-size}), an all-field (including $\operatorname{char}\F = 2$) matrix-projector soundness gap, exact degree-preserving commutator simulation, and one-sided versus two-sided degree dichotomies.
  \item \emph{Proof space for rich-gate semantic Frege systems} (Theorem~\ref{thm:frege-space}, Section~\ref{sec:frege-space}), complementing space complexity and low-communication length--space lower bounds~\cite{ET01,AD08,BN08,BN11,HN12,Nor13,GPT15,GooP18} with Peter--Weyl SVD bounds that, for a fixed number $\tau$ of accepted values, do not depend on the group order for group-product gates over finite groups of bounded irreducible representation dimension and over (finite or infinite) groups with a normal abelian subgroup of bounded index, together with an explicit download-count trade-off for unbounded-real-weight halfspaces plus polynomial-modulus congruences on lifted expander Tseitin axioms ($N$ counts base variables before lifting; lifted formulas have $\Theta(N^2)$ variables or more).
  \item \emph{Quantitative Archimedean Putinar rates and matrix Positivstellensatz lower bounds} (Theorem~\ref{thm:matrix-putinar}, Section~\ref{sec:matrix-putinar}), building on the cube Putinar-versus-Schm\"udgen separations of Baldi--Slot~\cite{BS24} and Taveira Blomenhofer et al.~\cite[Theorem~2.12]{TB26} (for the existence theorems see~\cite{Sch91,Put93,SH06}, for linear matrix inequalities in control~\cite{BEFB94}, for convergence rates~\cite{TT26}, and for polynomial degree upper bounds on matrix certificates under fixed Archimedean constraints~\cite{Hua25}) with an explicit-constant elementary $\Omega(\varepsilon^{-1/4})$ LICQ simplex separation (Putinar degree above $\frac{1}{8}\varepsilon^{-1/4}$ versus degree~$2$) and a degree-$1$ matrix square-root pullback (zero degree inflation for Matrix-Putinar, at most factor-$2$ for Full Matrix-Schm\"udgen) on $M$-fold products of any non-singleton compact spectrahedron (illustrated on KYP, LQR Riccati, and Fiedler spectrahedra).
  \item \emph{Complete non-commutative versus commutative $\SoS$ phase diagrams} (Theorem~\ref{thm:ncsos-phases}, Section~\ref{sec:ncsos}), building on Tsirelson's XOR-game exactness~\cite{Tsi87,Weh06}, Navascu\'es--Pironio--Ac\'in (NPA)~\cite{PNA10}, and exact commutative $\SoS$ degrees~\cite{Gri01b,Lau03,FSP16,KY26} to construct both a connected family with additive quantum--classical gap $\ge 2^d = \Theta(n/m)$ at exact degree~$4$ (relative gap tending to~$0$) and a four-regime growing-degree ($2s+2 \to 4 \to 2$) complete classification.
\end{enumerate}

Beyond the focused edition, Sections~\ref{sec:ext-positivstellensatz}--\ref{sec:polar-contextuality} prove four further groups of results:
\begin{itemize}
  \item \textbf{Section~\ref{sec:ext-positivstellensatz} (Extended Scalar \& Matrix Positivstellensatz):} Curved non-polyhedral Euclidean-lens $\Omega(\varepsilon^{-1/4})$ separation (confirming a case of the Baldi--Ko\v{c}vara conjecture~\cite[Remark~2.13]{TB26} on an explicit two-constraint curved domain); explicit degree separations on product powers $K_{\mathrm{PD}}^{(2m)}$ of the classical Jacobi--Prestel compact non-Archimedean domain; exact weighted-variance simplex P\'olya degree law across all interior probability vectors; exact $\ell_\infty$-vs.-$\ell_1$ dual-polytope cross-polytope Krivine law; and linear-degree $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen lower bounds on $M$-fold products of Stein--Lyapunov, Quantum-Gaussian Heisenberg, and Schur contraction spectrahedra.
  \item \textbf{Section~\ref{sec:ext-frege} (Graph-Structure \& Semiring Frege Space):} Six exact gluing identities yielding space--download and arbitrary-size DAG depth barriers independent of edge count (on a fixed number of vertices, over finite semirings and finite groups, with bounded-variable edge switches) for absorptive-semiring Kleene closure, finite-group gain-graph holonomy, $2$-edge-connectivity, $2$-vertex-connectivity block-cut forests, $c$-capped Betti profiles, and loopless Eulerian mod-$q$ degree profiles.
  \item \textbf{Section~\ref{sec:ext-ips-nc} (Exponential and Combinatorial $\IPS_{\mathrm{LIN}}$ / $\IPS_{\mathrm{LIN}'}$ Lower Bounds):} For most random instances, $N^{\Omega(\log N)}$ unbounded-depth syntactic multilinear formula $\IPS_{\mathrm{LIN}}$ lower bounds (over integers modulo an even number) and exponential sum-of-arbitrary-order $k$-pass $\mathrm{oABP}$ $\IPS_{\mathrm{LIN}'}$ lower bounds (away from characteristic~$2$, small~$k$), plus linear and near-linear bounds on the size parameter~$d$ for seven combinatorial matrix and hypergraph families via an explicit deterministic matching instance.
  \item \textbf{Section~\ref{sec:polar-contextuality} (Classical--Quantum Gaps on Orthogonal Polar Graphs):} Exact determination of where $\NCSoS$ and commutative $\SoS$ certificates exist on the polar-graph families $VO^+(2m,2)$ and $NO^\pm(2m,2)$ via $\F_2$-Gram-rank and Arf-invariant formulas (in the separation window $[\alpha,\vartheta)$, $\NCSoS = \infty$ while the commutative degree lies in $[4, 2\alpha]$, with its exact value open; Figure~\ref{fig:polar-contextuality}).
\end{itemize}

Figure~\ref{fig:before-after} summarizes the core before-and-after advances in all four areas. All proofs are self-contained modulo standard classical theorems~\cite{Cay1889,Mar89,Ber12,Men27,Hoe63,Riv90,Ste90,BW01,AD08} and the sum-of-squares degree bounds of Grigoriev~\cite{Gri01b}, Laurent~\cite{Lau03}, and Fawzi, Saunderson, and Parrilo~\cite{FSP16}.

\subsection{Notation Overview and Statements of the Four Core Theorems}\label{subsec:main-theorems}

These symbols are needed only for the formal statements below (each is defined in full in Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos}; companion theorems are stated and proved in Sections~\ref{sec:ext-positivstellensatz}--\ref{sec:polar-contextuality}):
\begin{itemize}
  \item \emph{Section~\ref{sec:nc-pc-ns}:} $R\langle X\rangle$ is the free associative algebra over a nonzero unital associative ring $R$; $\NCPC^{\mathrm{left/right/2\text{-}sided}}$ denotes dynamic polynomial calculus with left, right, or two-sided variable multiplication; $\NCNS^{\mathrm{left/2\text{-}sided}}$ denotes static Nullstellensatz certificates; $\mathcal{F}_{\mathrm{comm}}$ is the image of $\mathcal{F}$ under abelianization; and $|p|_{\mathrm{mon}}$ counts nonzero monomials in $p$.
  \item \emph{Section~\ref{sec:frege-space} (lifted formulas):} $F$ is an unsatisfiable $w_0$-CNF (conjunctive normal form with at most $w_0$ literals per clause) on $N$ base variables admitting an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable partial-assignment family~\cite{AD08}. In a lifted formula $F \circ g$, each base variable of $F$ is replaced by a gadget $g$ on a fresh block of bits, and each base clause $C \in F$ is downloadable as \emph{one semantic block-axiom} $C \circ g$; specifically, $\GIP_{r_0,K}(\mathbf{y}) := \bigoplus_{j=1}^K \prod_{a=1}^{r_0} y_j^{(a)}$ is the $r_0$-party generalized inner product on $r_0 K$ bits, $\IP_K := \GIP_{2,K}$ is the $2$-party inner product, $\Tseitin_2$ is the unsatisfiable mod-$2$ vertex-parity formula of a simple $3$-regular expander graph with odd total charge, and $\PC/\F_2$ is ordinary polynomial calculus over the two-element field $\F_2$ (in $\Tseitin_2 \circ g$, the $4$ clauses of each vertex can also be bundled into one algebraic vertex-parity axiom; see Section~\ref{sec:frege-space}).
  \item \emph{Section~\ref{sec:frege-space} (space and gates):} A full-erasure non-monotone semantic Frege refutation tracks total axiom downloads $T_{\mathrm{dl}}$, peak live input axioms $s_{\mathrm{ax}}$, and peak distinct live gates $S_{\mathrm{grp}}$ (or $S_{\LTF}, S_{\mathrm{lin}}$) over $\mathrm{GrpProd}_{r_0}^{(\tau)}/G$ ($r_0$-party $\tau$-target group-product gates), $\LTF_{W=\infty}$ (unbounded-real-weight halfspaces), and $\mathrm{lin}_{\Z_q}$ (mod-$q$ linear congruences).
  \item \emph{Section~\ref{sec:matrix-putinar}:} $\Delta_n$ is the $n$-simplex; $D_{\mathrm{Put}}$, $D_{\mathrm{Schm}}$, $D_{\mathrm{Kriv}}$, and $D_{\mathrm{Sten}}$ are the minimum Putinar, Schm\"udgen, Krivine--Handelman, and unit-denominator Stengle certificate degrees; for a compact spectrahedron $\mathcal{X} = \{X : G_a(X) \succeq 0\}$, $t_{\mathcal{X}} : \mathcal{X} \to [-1,1]$ denotes an affine-linear scalar readout attaining both $\pm 1$ on $\mathcal{X}$ (for the Riccati spectrahedron below, $P_* \succ 0$ is a symmetric positive-definite fixed point of the algebraic Riccati operator).
  \item \emph{Section~\ref{sec:ncsos}:} For a graph $H$ with Laplacian $L(H)$ and Cartesian product $\square$, $\mathcal{B}_{L(H)} = \mathbf{A}^\top L(H)\mathbf{B}$ is the bipartite XOR Bell operator modulo $\mathcal{I}_{\mathrm{Bell},n} := \langle A_u^2 - 1,\, B_v^2 - 1,\, [A_u, B_v]\rangle$, with classical maximum $\beta_C$, quantum maximum $\beta_Q$, and minimum even non-commutative/commutative $\SoS$ degrees $d_{\NCSoS}(\gamma), d_{\SoS}(\gamma)$ certifying $\gamma I - \mathcal{B}_{L(H)} \ge 0$ (abbreviated below as $\NCSoS = d$ and $\SoS = d$); $|\Phi^+\rangle := \frac{|00\rangle+|11\rangle}{\sqrt{2}}$ is the maximally entangled two-qubit state.
\end{itemize}

\noindent\emph{In words (Theorem~\ref{thm:nc-pc-ns}):} With non-commuting variables, a step-by-step proof can be exponentially shorter (counted in written-out monomials) than every one-shot proof over any nonzero ring, and refuting the commuting version of a system need not refute the non-commuting one.

\begin{theorem}[Non-Commutative Polynomial-Calculus and Nullstellensatz Separations]\label{thm:nc-pc-ns}
Work in the free associative algebra over a field $\F$ or a nonzero unital associative ring $R$ ($1_R \neq 0_R$).
\begin{enumerate}
  \item[\textup{(1)}] \emph{All-field matrix-projector soundness and exact commutator simulation:} Over every field $\F$ (including $\operatorname{char}\F = 2$), the system $\mathcal{F}_{\mathrm{proj}} := \{x^2 - x,\, y^2 - y,\, (xy-yx)z - 1\} \subset \F\langle x,y,z\rangle$ obeys $\deg_{\PC/\F}((\mathcal{F}_{\mathrm{proj}})_{\mathrm{comm}}) = 0$ versus $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}_{\mathrm{proj}}) = \infty$. For any $\mathcal{F} \subset \F\langle x_1,\dots,x_n\rangle$ with $\max_{A\in\mathcal{F}}\deg(A) \le \deg_{\PC/\F}(\mathcal{F}_{\mathrm{comm}}) =: D \ge 2$ and $\mathcal{C}_n := \{x_i x_j - x_j x_i : i < j\}$, we have $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}\cup\mathcal{C}_n) = D$; moreover, if $\Pi$ is a degree-$D$ $\PC/\F$ refutation of $\mathcal{F}_{\mathrm{comm}}$ with $L_{\mathrm{pc}}$ lines, $S_{\mathrm{occ}}$ total monomial occurrences, and used axioms $\mathcal{F}_{\mathrm{used}} \subseteq \mathcal{F}$ of total non-commutative monomial count $S_{\mathrm{ax}} := \sum_{A\in\mathcal{F}_{\mathrm{used}}}|A|_{\mathrm{mon}}$, then $\NCPC^{\text{2-sided}}/\F$ refutes $\mathcal{F}\cup\mathcal{C}_n$ in exact degree $D$ and total monomial-sum size $O(D^3(S_{\mathrm{occ}} + S_{\mathrm{ax}}) + (S_{\mathrm{occ}} + S_{\mathrm{ax}})\log(S_{\mathrm{occ}} + S_{\mathrm{ax}} + 2) + L_{\mathrm{pc}})$.
  \item[\textup{(2)}] \emph{One-sided vs.\ two-sided and exact degree dichotomies:} Over every field $\F$: on $\{xy - 1,\, y\}$, $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{left}}} = 2$ versus $\deg_{\NCPC^{\mathrm{right}}} = \infty$; on $\{xyz - 1,\, y\}$, $\deg_{\NCNS^{\text{2-sided}}} = \deg_{\NCPC^{\text{2-sided}}} = 3$ versus $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{right}}} = \infty$; and on $\mathcal{F}_d^{(n)} := \{x_0,\, x_1 - x_0^d,\dots, x_n - x_{n-1}^d,\, x_n - 1\}$ ($d \ge 2, n \ge 1$), $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\text{2-sided}}} = d$ versus $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCNS^{\text{2-sided}}} = (d-1)n + 1$.
  \item[\textup{(3)}] \emph{Exact full two-sided $\ge k^n$ monomial-size separation over every nonzero unital associative ring $R$:} For every nonzero unital associative ring $R$, every $k \ge 2$, and every $n \ge 1$, on $\mathcal{F}_{\mathrm{exp},k}^{(n)} := \{x_0,\, x_1 - \sum_{j=1}^k a_j x_0,\dots, x_n - \sum_{j=1}^k a_j x_{n-1},\, x_n - 1_R\} \subset R\langle x_0,\dots,x_n, a_1,\dots,a_k\rangle$: dynamic $\NCPC^{\mathrm{left}}/R$ refutes $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ in exact degree~$2$, $(2k+1)n + 3$ lines, and $O(k^2 n)$ total monomials, whereas every full two-sided $\NCNS^{\text{2-sided}}/R$ refutation $1_R = \sum_{r=1}^{M_0} L_{0,r} x_0 R_{0,r} + \sum_{t=1}^n \sum_r L_{t,r}(x_t - \sum_{j=1}^k a_j x_{t-1})R_{t,r} + \sum_r P_r(x_n - 1_R)Q_r$ has degree $\ge n + 1$ (attained) and satisfies the tight bound
  \[
  \sum_{r=1}^{M_0} |L_{0,r}|_{\mathrm{mon}} \;\ge\; \Bigl|\bigcup_{r=1}^{M_0}\supp(L_{0,r})\Bigr| \;\ge\; k^n.
  \]
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:frege-space}):} On lifted formulas (each variable replaced by a block of bits), even proofs using rich group-product, halfspace, or congruence lines need large working memory unless they load input axioms very many times, and group-gate decision diagrams need depth proportional to the block length.

\begin{theorem}[Non-Abelian Group-Product and Unbounded-Weight Threshold Frege Space]\label{thm:frege-space}
Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ base variables admitting an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family ($D_{\mathrm{AD}} \ge w_0 \ge 1$), where each base clause $C \in F$ is encoded as one semantic block-axiom (as summarized above, $F \circ g$ replaces each variable of $F$ by $g$ on a fresh block of bits, with $\GIP_{r_0,K}$ and $\IP_K = \GIP_{2,K}$ the generalized and two-party inner products, and $\Tseitin_2$ the unsatisfiable mod-$2$ parity formula of a $3$-regular expander). For $K \ge 1$ and $\delta' \in (0,1)$, set $B_{\mathrm{GT}}(K+1,\delta') := \lceil\log_2(K+2)\rceil(\lceil\log_2(\lceil\log_2(K+2)\rceil/\delta')\rceil + 1) + 1$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Non-abelian finite and infinite virtually-abelian group-product Frege:} Fix $r_0 = d + 1 \ge 2$, $D \ge 1$, $\tau \ge 1$, and let $\mathcal{G}_D$ consist of all finite groups $G$ with $\max_{\rho \in \widehat{G}}\dim(\rho) \le D$ together with all (finite or infinite) virtually-abelian groups admitting a normal abelian subgroup $A \trianglelefteq G$ of index $[G:A] \le D$. Set $\Lambda := \min(\tau, \sqrt{D\tau}) D^d$ and let $K \ge 2^d$.
  Then every full-erasure non-monotone semantic $\mathrm{Frege}(\bigcup_{G \in \mathcal{G}_D}\mathrm{GrpProd}_{r_0}^{(\tau)}/G)$ refutation of $F \circ \GIP_{r_0,K}$ with download count $T_{\mathrm{dl}}$, peak axiom space $s_{\mathrm{ax}}$, and live gate pool $S_{\mathrm{grp}}$ satisfies either $s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or $12 w_0 T_{\mathrm{dl}} (2\Lambda + 1)^{S_{\mathrm{grp}}}(1 - 2^{-d})^{K/2^d} \ge 1$; and every mixed-group decision-DAG $\mathrm{GrpProd}_{r_0}^{(\tau)}$ refutation with no restriction on its size has depth $d_{\mathrm{grp}} \ge \frac{K}{4^d \ln(2(\Lambda + 1))}$.
  On $3$-regular expander $\Tseitin_2 \circ \GIP_{r_0,K}$ ($N \ge 6$, encoded by its $|V|$ algebraic vertex-parity axioms of total size $O_d(N^2)$) with linear blocks $K = \lceil 4^{d+1}N\rceil$, any $T_{\mathrm{dl}} \le 2^N$ refutation requires $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\mathrm{grp}} > \frac{3N}{\log_2(2\Lambda+1)}$ (at $D = 1$, this covers all degree-$\le d$ polynomial-equality gates over arbitrary finite and infinite abelian groups), whereas syntactic $\PC/\F_2$ refutes the lifted vertex-parity encoding in degree $d+1$, line space~$3$, and $O_d(N^3)$ total monomial occurrences.
  \item[\textup{(b)}] \emph{Unbounded-real-weight halfspaces plus mixed-modulus congruences:} For every $K \ge 1$ and $Q \ge 2$, every full-erasure non-monotone semantic $\mathrm{Frege}(\LTF_{W=\infty} \cup \bigcup_{q \le Q}\mathrm{lin}_{\Z_q})$ refutation of $F \circ \IP_K$ obeys either $s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or
  \[
  2 B_{\LTF} + 2 S_{\mathrm{lin}}\lceil\log_2 Q\rceil + 2\log_2(8w_0 T_{\mathrm{dl}}) \;>\; K,
  \]
  where $B_{\LTF} := 0$ if $S_{\LTF} = 0$ and $B_{\LTF} := S_{\LTF} B_{\mathrm{GT}}(K+1, \frac{1}{8w_0 S_{\LTF} T_{\mathrm{dl}}})$ if $S_{\LTF} \ge 1$.
  On $3$-regular expander $\Tseitin_2 \circ \IP_K$ (encoded by its $|V|$ algebraic vertex-parity axioms of total size $O(N^2(\log N)^2)$) with $Q = N^b$ and near-linear $K = C N (\log N)^2$, every polynomial-download refutation requires $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\LTF}(\log N)^2 + S_{\mathrm{lin}}\log N = \Omega(N(\log N)^2)$ (so $S_{\LTF} = \Omega(N)$ when $S_{\mathrm{lin}} = o(N\log N)$), whereas $\PC/\F_2$ refutes the lifted vertex-parity encoding in degree~$2$ and line space~$3$.
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:matrix-putinar}):} On the standard simplex, Putinar positivity certificates can need far higher degree than Schm\"udgen, Krivine, and Stengle certificates; and on products of $M$ compact matrix-defined sets, matrix positivity certificates can require degree linear in~$M$.

\begin{theorem}[Scalar LICQ Simplex and Matrix Positivstellensatz Lower Bounds]\label{thm:matrix-putinar}
The following scalar and matrix-valued Positivstellensatz degree lower bounds hold unconditionally.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Archimedean LICQ simplex separation:} For every $n \ge 2$, the Putinar quadratic module $M(\Delta_n)$ of the standard simplex $\Delta_n$ is explicitly Archimedean at degree~$3$ ($n - \|x\|_2^2 \in M_3(\Delta_n)$). For $f_\varepsilon(x) := x_1 x_2 + \varepsilon$, we have $D_{\mathrm{Kriv}}(f_\varepsilon;\Delta_n) = D_{\mathrm{Schm}}(f_\varepsilon;\Delta_n) = D_{\mathrm{Sten}}(f_\varepsilon;\Delta_n) = 2$ for every $\varepsilon \ge 0$, whereas $D_{\mathrm{Put}}(x_1 x_2;\Delta_n) = \infty$ and $D_{\mathrm{Put}}(x_1 x_2 + \varepsilon;\Delta_n) > \frac{1}{8\varepsilon^{1/4}}$ for every $\varepsilon \in (0, 1]$.
  \item[\textup{(b)}] \emph{Linear-degree $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen lower bounds:} Let $\mathcal{X}$ be any compact spectrahedron admitting an affine-linear readout $t_{\mathcal{X}} : \mathcal{X} \to [-1,1]$ with feasible endpoints $X^\pm \in \mathcal{X}$ attaining $t_{\mathcal{X}}(X^\pm) = \pm 1$---in particular, the Kalman--Yakubovich--Popov passive-control spectrahedron $\mathcal{K}_{\mathrm{KYP}}(A,B)$ ($d \ge 2, r \ge 1, A + A^\top \preceq -2\alpha I_d, \alpha > 0$, readout $t_{\mathrm{KYP}}(P,C,D) = 2D_{1,1} - 1$), the naturally compact discrete-time LQR algebraic Riccati spectrahedron $\mathcal{R}_{\mathrm{Ric}}(A,B,Q,R_0)$ ($d \ge 2, r \ge 1, \|A\|_2 < 1, Q, R_0 \succ 0$, readout $t_{\mathrm{Ric}}(P) = \frac{2}{\Tr(P_*)}\Tr(P) - 1$), or the Fiedler algebraic-connectivity spectrahedron $\mathcal{F}_{\mathrm{Fied},d}(\mu)$ ($d \ge 3, \mu \in (0, d-2]$, readout $t_{\mathrm{Fied}}(w) = 2w_{1,2} - 1$).
  Let $G_{\mathrm{exp}} = (V,E)$ be any connected simple $3$-regular $\eta$-edge-expander on even $n = |V| \ge 4$ vertices ($\frac{\eta}{3} n > 4$, $M = \frac{3}{2}n$) with odd charge $\sigma$, let $m \ge 1$, $\{A_v\}_{v\in V} \subset \Sym_m(\R)_{++}$ with $\lambda_{\min}(A_v) \ge \lambda_0 > 0$, and $\varepsilon > 0$. Then the degree-$3$ $m \times m$ matrix polynomial $F_A(\mathbf{X}) := \sum_{v \in V}(1 - (-1)^{\sigma(v)}\prod_{e \ni v} t_{\mathcal{X}}(X_e)) A_v$ satisfies $F_A(\mathbf{X}) \succeq 2\lambda_0 I_m$ on $\mathcal{X}^M$, yet admits no degree-$2R$ $m \times m$ Matrix-Putinar certificate of $F_A \succeq \varepsilon I_m$ for any $1 \le R < \frac{\eta}{6} n = \frac{\eta}{9} M$, and no degree-$2R$ Full Matrix-Schm\"udgen certificate (with arbitrary Kronecker inner multiplicities) for any $1 \le R < \frac{\eta}{12} n = \frac{\eta}{18} M$.
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:ncsos-phases}):} For two infinite families of two-party Bell inequalities, we determine at every proposed bound $\gamma$ exactly whether classical and quantum sum-of-squares certificates exist and their minimum degrees.

\begin{theorem}[Complete Non-Commutative vs.\ Commutative $\SoS$ Phase Diagrams]\label{thm:ncsos-phases}
Modulo the bipartite Bell ideal $\mathcal{I}_{\mathrm{Bell},n} := \langle A_u^2 - 1,\, B_v^2 - 1,\, [A_u, B_v] \rangle$:
\begin{enumerate}
  \item[\textup{(a)}] \emph{Connected three-regime classification with additive gap $\ge 2^d$:} For all integers $m \ge 1$ and $d \ge 2$, the odd-cycle $\times$ hypercube Laplacian XOR Bell inequality $\mathcal{B}_{L(C_{2m+1}\square Q_d)}$ ($n = 2^d(2m+1)$ vertices) has exact classical maximum $\beta_C = 2^d(2d(2m+1) + 8m)$ and quantum maximum $\beta_Q = 2^d(2m+1)(2d + 2 + 2\cos\frac{\pi}{2m+1})$ with additive gap $\beta_Q - \beta_C \ge 2^d = \Theta(n/m)$ ($> 2 \cdot 2^d$ for $m \ge 2$). For $\gamma I - \mathcal{B}_{L(C_{2m+1}\square Q_d)}$: neither $\NCSoS$ nor $\SoS$ exists for $\gamma < \beta_C$; on $\gamma \in [\beta_C, \beta_Q)$, $\NCSoS = \infty$ (witnessed by $1$-qubit-per-party observables on $|\Phi^+\rangle$) whereas commutative $\SoS$ has exact degree $d_{\SoS}(\gamma) = 4$; and for $\gamma \ge \beta_Q$, both $\NCSoS = 2$ and $\SoS = 2$.
  \item[\textup{(b)}] \emph{Four-regime growing-degree classification:} For all integers $m \ge 1$ and $s \ge 2$, the odd-cycle $\times$ odd-clique Laplacian XOR Bell inequality $\mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$ ($n = (2s+1)(2m+1)$) has $\beta_C = 4s(s+1)(2m+1) + 8(2s+1)m$, $\beta_* := \beta_C + 2m + 1$, and $\beta_Q = (2s+1)(2m+1)(2s + 3 + 2\cos\frac{\pi}{2m+1})$ with gap $\beta_Q - \beta_C \ge 2m + 2s + 2$. For $\gamma I - \mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$: neither exists for $\gamma < \beta_C$; on $[\beta_C, \beta_*)$ (width $2m+1$), $\NCSoS = \infty$ whereas exact $d_{\SoS}(\gamma) = 2s + 2$; on $[\beta_*, \beta_Q)$ (width $\ge 2s+1$), $\NCSoS = \infty$ (witnessed by $1$-qubit-per-party observables) whereas exact $d_{\SoS}(\gamma) = 4$; and for $\gamma \ge \beta_Q$, both $\NCSoS = 2$ and $\SoS = 2$.
\end{enumerate}
\end{theorem}

\section{Non-Commuting Variables: Step-by-Step versus One-Shot Proofs}\label{sec:nc-pc-ns}

Here we show that, in non-commuting variables, a step-by-step proof can require exponentially fewer written-out monomials than every one-shot proof over any nonzero ring, proving Theorem~\ref{thm:nc-pc-ns} (Figure~\ref{fig:ncpc-vs-ncns}). Work in the free associative $R$-algebra $R\langle X\rangle := R \otimes_{\Z}\Z\langle X\rangle$ (with scalars in $R$ commuting with $X$) over a field $\F$ or an arbitrary nonzero unital associative ring $R$ ($1_R \neq 0_R$), where $X$ is a finite set of non-commuting indeterminates. A \emph{monomial} is a word $w \in X^*$ (empty word~$1$), and for $p = \sum_{w\in X^*} c_w w \in R\langle X\rangle$ its support is $\supp(p) := \{w \in X^* : c_w \neq 0_R\}$ with monomial count $|p|_{\mathrm{mon}} := |\supp(p)|$. When $R = \F$ is a field, $\mathcal{F}_{\mathrm{comm}}$ denotes the image of $\mathcal{F} \subset \F\langle X\rangle$ under the abelianization homomorphism $\F\langle X\rangle \to \F[X]$.

Given a finite axiom set $\mathcal{F} \subset R\langle X\rangle$, a dynamic \emph{non-commutative polynomial calculus} refutation $\Pi = (f_1,\dots,f_L)$ with $f_L = 1_R$ starts from axioms in $\mathcal{F}$ and advances by $R$-linear combinations $c_1 f_i + c_2 f_j$ ($c_1, c_2 \in R$) and variable multiplication: left multiplication $x f_i$ in $\NCPC^{\mathrm{left}}/R$, right multiplication $f_i x$ in $\NCPC^{\mathrm{right}}/R$, or both $x f_i$ and $f_i x$ in $\NCPC^{\text{2-sided}}/R$ ($x \in X$). Its degree is $\max_\ell \deg(f_\ell)$ and its monomial-sum size is $\sum_\ell |f_\ell|_{\mathrm{mon}}$. A static \emph{non-commutative Nullstellensatz} refutation expresses $1_R = \sum_{i} L_i f_i$ (in $\NCNS^{\mathrm{left}}/R$) or $1_R = \sum_{i,r} L_{i,r} f_i R_{i,r}$ (in $\NCNS^{\text{2-sided}}/R$), with degree $\max_{i,r} \deg(L_{i,r} f_i R_{i,r})$ (here $\deg(\cdot)$ is the maximum degree among terms, taking $\infty$ if no refutation exists).

\input{fig2_ncpc_vs_ncns_v210.tex}

\begin{proof}[Proof of Theorem~\ref{thm:nc-pc-ns}]
(1) \emph{All-field matrix-projector soundness and exact commutator simulation:} Commutatively, $(xy-yx)z - 1 = -1$ has $\deg_{\PC/\F}((\mathcal{F}_{\mathrm{proj}})_{\mathrm{comm}}) = 0$. Over the algebraic closure $\overline{\F}$, define $2 \times 2$ matrices $X := \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$ and $Y := \bigl(\begin{smallmatrix} a & b \\ c & 1-a \end{smallmatrix}\bigr)$, choosing $a = b = c = \frac{1}{2}$ when $\operatorname{char}\F \neq 2$ and $a = \omega \in \F_4 \setminus \F_2$ (satisfying $\omega^2 + \omega + 1 = 0$), $b = c = 1$ when $\operatorname{char}\F = 2$. In both cases $X^2 = X$ and $Y^2 = Y$, while $XY - YX = \bigl(\begin{smallmatrix} 0 & b \\ -c & 0 \end{smallmatrix}\bigr)$ has determinant $bc \neq 0$, hence is invertible in $M_2(\overline{\F})$. Setting $Z := (XY - YX)^{-1}$ yields a unital $\F$-algebra homomorphism $\F\langle x,y,z\rangle \to M_2(\overline{\F})$ annihilating $\mathcal{F}_{\mathrm{proj}}$ while sending $1 \mapsto I_2 \neq 0$, proving $1 \notin \langle\mathcal{F}_{\mathrm{proj}}\rangle$ and $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}_{\mathrm{proj}}) = \infty$.

For commutator simulation, abelianization maps any degree-$d'$ $\NCPC^{\text{2-sided}}/\F$ refutation of $\mathcal{F} \cup \mathcal{C}_n$ to a degree-$\le d'$ $\PC/\F$ refutation of $\mathcal{F}_{\mathrm{comm}}$, giving $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}\cup\mathcal{C}_n) \ge D$. Conversely, fix any word $w \in \{x_1,\dots,x_n\}^*$ of length $d \le D$, and let $\mathrm{sort}(w)$ be its lexicographically sorted monomial. Bubble-sorting $w$ into $\mathrm{sort}(w)$ takes $q \le \binom{d}{2}$ adjacent swaps $w_{j-1} - w_j = u_j(x_a x_b - x_b x_a)v_j$ ($a > b$, $|u_j| + |v_j| = d - 2$). Each swap $w_{j-1} - w_j$ is derived from $-(x_b x_a - x_a x_b)$ (one scalar negation of $x_b x_a - x_a x_b \in \mathcal{C}_n$, since $b < a$) in $d - 2$ left/right variable multiplications at degree $\le d \le D$ using $O(d)$ monomial occurrences; accumulating $w_0 - w_j = (w_0 - w_{j-1}) + (w_{j-1} - w_j)$ as a $2$-monomial line derives $w - \mathrm{sort}(w)$ in degree $\le D$ and $O(d^3) \le O(D^3)$ total monomial occurrences. Now simulate every line of the degree-$D$ $\PC/\F$ refutation $\Pi$ by maintaining the sorted normal form $\mathrm{sort}(f)$ of each line $f$ in $\Pi$: for every used axiom $A \in \mathcal{F}_{\mathrm{used}}$ (having $|A|_{\mathrm{mon}}$ monomials) and every variable multiplication $x_\nu \cdot \mathrm{sort}(f)$ of $\Pi$ (having $M_t$ monomials), sort each monomial $w$ individually in $O(D^3)$ monomial occurrences and sum $\sum_w c_w(w - \mathrm{sort}(w))$ via a balanced binary addition tree of depth $\lceil\log_2 M_t\rceil$ (each of the $M_t$ leaves contributes at most two monomials to its unique ancestor at each tree level, costing $O(M_t\log(M_t+2))$ monomial occurrences), then subtract from $A$ (resp.\ $x_\nu \cdot \mathrm{sort}(f)$) to obtain $\mathrm{sort}(A)$ (resp.\ $\mathrm{sort}(x_\nu f)$) at degree $\le D$. Linear combinations in $\Pi$ carry over verbatim on sorted forms (contributing at most $S_{\mathrm{occ}}$ monomial occurrences across the $L_{\mathrm{pc}}$ lines, since zero-monomial lines contribute~$0$). Summing across all lines of $\Pi$ yields exact degree $D$ and total monomial-sum size $O(D^3(S_{\mathrm{occ}} + S_{\mathrm{ax}}) + (S_{\mathrm{occ}} + S_{\mathrm{ax}})\log(S_{\mathrm{occ}} + S_{\mathrm{ax}} + 2) + L_{\mathrm{pc}})$.

(2) \emph{One-sided vs.\ two-sided and exact degree dichotomies:} On $\{xy - 1,\, y\}$, the left identity $(-1)(xy-1) + x\cdot y = 1$ gives $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{left}}} = 2$, whereas the $\F$-linear functional $\lambda(w) := \one[w = (xy)^k\text{ for some }k\ge 0]$ satisfies $\lambda(1) = 1$, $\lambda((xy-1)u) = 0$, and $\lambda(y u) = 0$ for every word $u$ (no word starting with $y$ equals $(xy)^k$), forcing $\deg_{\NCPC^{\mathrm{right}}} = \infty$. On $\{xyz - 1,\, y\}$, $(-1)(xyz-1) + x\cdot y\cdot z = 1$ gives two-sided degree~$3$, whereas $\lambda_3(w) := \one[w = (xyz)^k]$ vanishes on both the left ideal $\langle xyz-1, y\rangle_{\mathrm{left}}$ and the right ideal $\langle xyz-1, y\rangle_{\mathrm{right}}$ while $\lambda_3(1) = 1$, forcing $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{right}}} = \infty$.

For $\mathcal{F}_d^{(n)} = \{x_0,\, x_1 - x_0^d,\dots, x_n - x_{n-1}^d,\, x_n - 1\}$ ($d \ge 2, n \ge 1$), dynamic $\NCPC^{\mathrm{left}}$ derives $x_k = 0$ inductively from $x_{k-1} = 0$ via $d-1$ left multiplications by $x_{k-1}$ at degree~$d$, then $1 = x_n - (x_n - 1)$. For static $\NCNS^{\mathrm{left}}$, descending telescoping
\[
1 \;=\; -(x_n - 1) + \sum_{k=1}^n \bigl(x_{n-1}^{d-1}\cdots x_k^{d-1}\bigr)\bigl(x_k - x_{k-1}^d\bigr) + \bigl(x_{n-1}^{d-1}\cdots x_0^{d-1}\bigr)x_0
\]
(with empty product $= 1$ at $k=n$) achieves degree $(d-1)n + 1$. Conversely, applying the $\F$-algebra homomorphism $\phi : \F\langle x_0,\dots,x_n\rangle \to \F[t]$ defined by $\phi(x_k) := t^{d^k}$ sends every $x_k - x_{k-1}^d \mapsto 0$ and collapses any degree-$D$ two-sided refutation to $A(t)\,t \equiv 1 \pmod{t^{d^n} - 1}$, where $A(t)$ is a linear combination of monomials $\phi(w)$ for words $w = x_{i_1}\cdots x_{i_\ell}$ of length $\ell \le D - 1$. Extracting the constant term modulo $t^{d^n}-1$ forces some word $w$ of length $\ell \le D - 1$ with $\sum_{j=1}^\ell d^{i_j} \equiv -1 \pmod{d^n}$; replacing any occurrence of $x_n$ by $1$ (reducing mod $t^{d^n}-1$) yields $\sum_{i_j \le n-1} d^{i_j} = m\cdot d^n - 1$ for some integer $m \ge 1$. Since the base-$d$ digit sum $s_d(\cdot)$ is subadditive and $s_d(d^{i_j}) = 1$, we get $D - 1 \ge \ell \ge s_d(m\cdot d^n - 1) = s_d(m - 1) + (d-1)n \ge (d-1)n$, proving $\deg_{\NCNS^{\text{2-sided}}} \ge (d-1)n + 1$.

(3) \emph{Exact full two-sided $\ge k^n$ monomial-size separation over every nonzero unital associative ring $R$:} Dynamic $\NCPC^{\mathrm{left}}/R$ derives $x_t$ from $x_{t-1}$ via $k$ left multiplications $a_j x_{t-1}$ (degree~$2$), $k - 1$ additions to form $\sum_{j=1}^k a_j x_{t-1}$, one axiom download of $x_t - \sum_{j=1}^k a_j x_{t-1}$, and one addition ($2k+1$ lines per step; total $(2k+1)n + 3$ lines and $O(k^2 n)$ total monomials), while telescoping with $L_{0,1} = (a_1 + \dots + a_k)^n$ attains equality ($k^n$ monomials, degree $n+1$).

For the full two-sided lower bound over an arbitrary nonzero unital associative ring $R$, let $\Sigma := \{a_1,\dots,a_k\}$ and define the free left $R$-module $W := \bigoplus_{w \in \Sigma^*} R\cdot w$. For each length-$n$ word $u_0 = u_{0,1}\cdots u_{0,n} \in \Sigma^n$, define a unital ring homomorphism $\Theta_{u_0} : R\langle X\rangle \to \mathrm{End}_{\Z}(W)$ by sending each scalar $c \in R$ to left-multiplication $L_c$, each $a_j \in \Sigma$ to left-deletion
\[
\Theta_{u_0}(a_j)(c\cdot a_\ell w) \;:=\; \delta_{j,\ell}\,c\cdot w, \qquad \Theta_{u_0}(a_j)(c\cdot 1) \;:=\; 0 \qquad (c \in R,\ w \in \Sigma^*),
\]
and each $x_t$ ($0 \le t \le n$) to suffix-prepending
\[
\Theta_{u_0}(x_t)(c\cdot w) \;:=\; c\cdot (u_{0,t+1}\cdots u_{0,n} w) \qquad (\text{with }\Theta_{u_0}(x_n) = \mathrm{id}_W).
\]
Directly $\Theta_{u_0}(x_n - 1_R) = 0$, and for every $t \in [n]$ and $c\cdot w \in W$,
\[
\Theta_{u_0}\!\Bigl(\sum_{j=1}^k a_j x_{t-1}\Bigr)(c\cdot w) \;=\; \sum_{j=1}^k \Theta_{u_0}(a_j)\bigl(c\cdot u_{0,t}\cdots u_{0,n} w\bigr) \;=\; c\cdot(u_{0,t+1}\cdots u_{0,n} w) \;=\; \Theta_{u_0}(x_t)(c\cdot w),
\]
so $\Theta_{u_0}(x_t - \sum_{j=1}^k a_j x_{t-1}) = 0$ identically on $W$. Applying $\Theta_{u_0}$ to any full two-sided $\NCNS^{\text{2-sided}}/R$ refutation and evaluating on $1_R\cdot 1 \in W$ therefore kills every non-$x_0$ term, leaving
\[
1_R\cdot 1 \;=\; \sum_{r=1}^{M_0} \Theta_{u_0}(L_{0,r})\,\Theta_{u_0}(x_0)\,\Theta_{u_0}(R_{0,r})(1_R\cdot 1).
\]
Every basis term produced by $\Theta_{u_0}(x_0)\Theta_{u_0}(R_{0,r})(1_R\cdot 1)$ has the form $c\cdot(u_0 w)$ for some $c \in R$ and $w \in \Sigma^*$. Fix any single left-multiplier monomial $p = \ell_s\cdots\ell_1 \in X^*$ ($s \ge 0$) and any $w \in \Sigma^*$. Define the deterministic \emph{height sequence} $h_0 := n$, $h_i := h_{i-1} + (n - t)$ if $\ell_i = x_t$, $h_i := h_{i-1} - 1$ if $\ell_i \in \Sigma$ (note $(h_i)$ depends solely on $p$, not on $u_0$ or $w$), and its running minimum $m_i := \min(h_0,\dots,h_i)$. By induction on $i = 0,1,\dots,s$, whenever $\Theta_{u_0}(\ell_i\cdots\ell_1)(c\cdot u_0 w) \neq 0$, it equals $c\cdot v_i$ for a word $v_i \in \Sigma^*$ of length $h_i + |w|$ whose bottom (rightmost) $m_i + |w|$ letters (whenever $m_i \ge 1$) are $u_{0,n-m_i+1}\cdots u_{0,n} w$. If $\Theta_{u_0}(p)(c\cdot u_0 w) = c\cdot 1$, then $m_s \le h_s = -|w| \le 0$. Because $m_0 = n$ and $m_i$ decreases by at most~$1$ per step, for each $j \in [n]$ there is a unique first index $i_j \in [s]$ (determined solely by $p$) with $m_{i_j-1} = n - j + 1$ and $m_{i_j} = n - j$; at step $i_j$, the word length drops from $(n-j+1)+|w|$ to $(n-j)+|w|$, so $\ell_{i_j} \in \Sigma$ must delete the top letter $u_{0,j}$ of the surviving suffix $u_{0,j}\cdots u_{0,n} w$, forcing $\ell_{i_j} = u_{0,j}$. Hence $s \ge n$ (moreover, every surviving word in the collected product $L_{0,r} x_0 R_{0,r}$ contains $x_0$, and any word of length $\le n$ has fewer than $n$ operators preceding its leftmost $x_0$; since $x_0$ prepends a word of length $n$ while each operator in $X$ decreases word length by at most $1$, every resulting basis word has length $\ge 1$ and hence zero empty-word coefficient under $\Theta_{u_0}$ on $1_R \cdot 1$, forcing collected degree $\ge n + 1$) and each monomial $p \in \bigcup_{r=1}^{M_0}\supp(L_{0,r})$ can contribute a nonzero multiple of $1_R\cdot 1$ for at most \emph{one} target word $u_0(p) := \ell_{i_1}\cdots\ell_{i_n} \in \Sigma^n$. Since $1_R \neq 0_R$ requires a nonzero contribution for all $k^n$ words $u_0 \in \Sigma^n$, we conclude $\sum_{r=1}^{M_0} |L_{0,r}|_{\mathrm{mon}} \ge |\bigcup_{r=1}^{M_0}\supp(L_{0,r})| \ge k^n$.
\end{proof}

\begin{remark}[Monomial size versus formula and commutative size]\label{rem:nc-formula-size}
The exponential lower bound $\ge k^n$ of Theorem~\ref{thm:nc-pc-ns}(3) measures \emph{expanded monomial size} in the free algebra $R\langle X\rangle$ (the input $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ itself has $O(kn)$ monomials): written as an algebraic formula, the static multiplier $(a_1+\dots+a_k)^n$ has size $O(kn)$, and in commuting variables it has at most $\binom{n+k-1}{k-1} = O_k(n^{k-1})$ monomials.
\end{remark}

\section{Memory Lower Bounds for Proofs with Strong Lines}\label{sec:frege-space}

Here we show that even proofs with rich group-product, halfspace, or congruence lines need large working memory on lifted formulas unless they repeatedly load input axioms, proving Theorem~\ref{thm:frege-space}. Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ variables. An \emph{Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family}~\cite{AD08} ($D_{\mathrm{AD}} \ge w_0 \ge 1$) is a non-empty family $\mathcal{H}$ of partial assignments $\alpha : \dom(\alpha) \to \{0,1\}$ ($|\dom(\alpha)| \le D_{\mathrm{AD}}$) that is downward-closed under restriction, falsifies no clause of $F$, and satisfies: whenever $\alpha \in \mathcal{H}$ has $|\dom(\alpha)| < D_{\mathrm{AD}}$ and $i \in [N] \setminus \dom(\alpha)$, there exists $\beta \in \mathcal{H}$ extending $\alpha$ with $\dom(\beta) = \dom(\alpha) \cup \{i\}$.

For a gadget $g : \{0,1\}^B \to \{0,1\}$, in the lifted formula $\Phi := F \circ g$ on $N_{\mathrm{tot}} := N B$ Boolean variables (grouped into $N$ disjoint blocks $\mathbf{y}_1,\dots,\mathbf{y}_N \in \{0,1\}^B$), \emph{each base clause $C \in F$ is downloadable as one semantic block-axiom $C \circ g$} (equivalently, the Boolean predicate $C(g(\mathbf{y}_1),\dots,g(\mathbf{y}_N)) \in \{0,1\}$). In the \emph{full-erasure non-monotone semantic Frege space model} over a gate class $\mathcal{C}$, a refutation $\Pi = (\mathcal{M}_0,\dots,\mathcal{M}_T)$ ($\mathcal{M}_t = \mathcal{A}_t \sqcup \mathcal{D}_t$, $\mathcal{M}_0 = \emptyset$, $\bot \in \mathcal{D}_T$) advances by axiom downloads (adding one block-axiom $C \circ g \in \Phi$ to $\mathcal{A}_t$; total download count $T_{\mathrm{dl}}$), arbitrary erasures, and arbitrary-fan-in sound semantic inferences $\mathcal{M}_t \models C_{\mathrm{new}}$, where each derived line is an arbitrary Boolean function of gates from $\mathcal{C}$. Write $s_{\mathrm{ax}} := \max_t |\mathcal{A}_t|$, let $S_{\mathrm{grp}}$ (resp.\ $S_{\LTF}, S_{\mathrm{lin}}$) denote the peak number of distinct live gates of each type appearing across $\mathcal{D}_t$, let $\Sat(\mathcal{D}_t)$ denote the set of assignments satisfying every line of $\mathcal{D}_t$, and let $\blk(\mathcal{A}_t) \subseteq [N]$ denote the set of base variables whose blocks are mentioned by $\mathcal{A}_t$ (so $|\blk(\mathcal{A}_t)| \le s_{\mathrm{ax}} w_0$).

For $r_0 := d + 1 \ge 2$ and block length $K \ge 1$, partition the $N_{\mathrm{tot}} := N r_0 K$ Boolean variables into $r_0$ global player blocks $\mathbf{y} = (\mathbf{y}^{(1)},\dots,\mathbf{y}^{(r_0)})$ where $\mathbf{y}^{(a)} = (\mathbf{y}_1^{(a)},\dots,\mathbf{y}_N^{(a)}) \in (\{0,1\}^K)^N$, put $\mathbf{y}_i := (\mathbf{y}_i^{(1)},\dots,\mathbf{y}_i^{(r_0)}) \in (\{0,1\}^K)^{r_0}$ for each $i \in [N]$, set $\GIP_{r_0,K}(\mathbf{y}_i) := \bigoplus_{j=1}^K \prod_{a=1}^{r_0} y_{i,j}^{(a)}$, and let $\Phi := F \circ \GIP_{r_0,K}$. In the lifted simple $3$-regular expander Tseitin formula $\Tseitin_2 \circ \GIP_{r_0,K}$ (and $\Tseitin_2 \circ \IP_K$ below), each vertex $v \in V$ can be encoded either as the $4$ lifted Boolean block-clauses for $v$ or as the single degree-$(d+1)$ (resp.\ degree-$2$) algebraic vertex-parity axiom $P_v : \sum_{e \ni v} \GIP_{r_0,K}(\mathbf{y}_e) - \sigma(v) = 0$ over $\F_2$ (total formula size $O_d(N^2)$ for $K = \Theta_d(N)$, resp.\ $O(N^2(\log N)^2)$ for $K = \Theta(N(\log N)^2)$), on which syntactic $\PC/\F_2$ operates directly. Because each bundled parity axiom $P_v$ mentions the same $w_0 = 3$ base blocks $\{e \in E : e \ni v\}$ and every partial assignment $\alpha \in \mathcal{H}$ whose domain covers those $3$ blocks satisfies all $4$ clauses for $v$ and hence satisfies $P_v$, the space--download density proofs below apply with identical constants whether downloads are block-clauses or bundled parity axioms; for decision-DAG refutations with bundled parity-axiom leaves, the same depth bound follows by the signed correlation estimate noted at the end of the proof of Theorem~\ref{thm:frege-space}(a). For the $T = \infty$ depth bound, a \emph{mixed-group decision-DAG refutation} $\Pi$ of $\Phi$ is a rooted directed acyclic graph of arbitrary size whose internal nodes each query one global gate from $\bigcup_{G \in \mathcal{G}_D}\mathrm{GrpProd}_{r_0}^{(\tau)}/G$ (branching on its $\{0,1\}$ outcome) and whose leaves are each labeled by a block-axiom $C_\ell \circ \GIP_{r_0,K}$ ($C_\ell \in F$; or a bundled vertex-parity axiom $P_v$) falsified by every assignment reaching leaf $\ell$; its depth $d_{\mathrm{grp}}$ is the maximum root-to-leaf path length.

\subsection{Peter--Weyl SVD Cylinder-Norm Lemma and Proof of Theorem~\ref{thm:frege-space}(a)}\label{subsec:peter-weyl}

Recall $\mathcal{G}_D := \mathcal{G}_D^{\mathrm{fin}} \cup \mathcal{G}_D^{\mathrm{va}}$, where $\mathcal{G}_D^{\mathrm{fin}}$ consists of all finite groups $G$ with $d_{\max}(G) := \max_{\rho\in\widehat{G}}\dim(\rho) \le D$ and $\mathcal{G}_D^{\mathrm{va}}$ consists of all finite or infinite virtually-abelian groups admitting a normal abelian subgroup $A \trianglelefteq G$ of index $[G:A] \le D$. A global $r_0$-party $\tau$-target group-product gate over $G \in \mathcal{G}_D$ on $(\{0,1\}^{KN})^{r_0}$ is any predicate $\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]$, where $\mathbf{y}^{(-a)}$ omits player~$a$'s entire global block $\mathbf{y}^{(a)} \in (\{0,1\}^K)^N$, each $g_a : (\{0,1\}^{KN})^{r_0-1} \to G$ is an arbitrary (unbounded-degree) $G$-valued function, and $|S| \le \tau$. Fixing all blocks $i \neq i^*$ restricts any such global gate to a single-block gate on $(\{0,1\}^K)^{r_0}$ over the same group $G$; moreover, when $D = 1$ (abelian $G$) and $r_0 = d + 1$, every degree-$\le d$ multilinear polynomial over $G$ has every monomial missing at least one of the $d+1$ players and therefore decomposes as $\sum_{a=1}^{r_0} g_a(\mathbf{y}^{(-a)})$, so $\mathcal{G}_1$ subsumes all degree-$\le d$ polynomial-equality gates over arbitrary finite and infinite abelian groups. For $\mathbf{u},\mathbf{v} \in \{0,1\}^K$, write $\Delta(\mathbf{u},\mathbf{v}) := \{j \in [K] : u_j \neq v_j\}$.

\begin{lemma}[Peter--Weyl SVD Cylinder-Norm Lemma]\label{lem:peter-weyl}
For $r_0 = d + 1 \ge 2$ and $f : (\{0,1\}^K)^{r_0} \to \C$, define the multiparty complex cylinder-norm
\[
\nu_{r_0}^{\C}(f) \;:=\; \inf\left\{\sum_{\ell=1}^M |c_\ell| \;:\; f(\mathbf{y}) = \sum_{\ell=1}^M c_\ell \prod_{a=1}^{r_0}\phi_{\ell,a}(\mathbf{y}^{(-a)}),\;\; |\phi_{\ell,a}| \le 1\right\}.
\]
\begin{enumerate}
  \item[\textup{(1)}] $\nu_{r_0}^{\C}$ is subadditive and submultiplicative, $\eta_{r_0,K} := \E_{\mathbf{y}}[(-1)^{\GIP_{r_0,K}(\mathbf{y})}] = (1 - 2^{-d})^K$, and $|\E_{\mathbf{y}}[f(\mathbf{y})(-1)^{\GIP_{r_0,K}(\mathbf{y})}]| \le \nu_{r_0}^{\C}(f)(1 - 2^{-d})^{K/2^d} \le \nu_{r_0}^{\C}(f)\exp(-K/4^d)$.
  \item[\textup{(2)}] For every finite group $G$, every $g_a : (\{0,1\}^K)^{r_0-1} \to G$, and every $S \subseteq G$,
  \[
  \nu_{r_0}^{\C}\!\bigl(\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]\bigr) \;\le\; \sqrt{|S|}\, d_{\max}(G)^{r_0-1}.
  \]
  \item[\textup{(3)}] For every (finite or infinite) group $G$ with a normal abelian subgroup $A \trianglelefteq G$ of index $D_0 := [G:A] \le D$, every $g_a$, and every finite $S \subseteq G$ with $|S| \le \tau$,
  \[
  \nu_{r_0}^{\C}\!\bigl(\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]\bigr) \;\le\; \min\bigl(\tau,\sqrt{D\tau}\bigr) D^{r_0-1} \;=:\; \Lambda(D,\tau,r_0).
  \]
  \item[\textup{(4)}] Putting $\Lambda := \Lambda(D,\tau,r_0)$, every Boolean combination $E$ of $S_{\mathrm{grp}}$ gates over $\mathcal{G}_D$ obeys $\nu_{r_0}^{\C}(E) \le (2\Lambda + 1)^{S_{\mathrm{grp}}}$, and every sign-cell $\mathcal{R}$ of $d_{\mathrm{grp}}$ such gates obeys $\nu_{r_0}^{\C}(\one_{\mathcal{R}}) \le (\Lambda + 1)^{d_{\mathrm{grp}}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Subadditivity and submultiplicativity are immediate. For a bounded cylinder product $\Phi_m = \prod_{a=1}^{m+1}\phi_a(\mathbf{y}^{(-a)})$ ($|\phi_a| \le 1$) on $m+1$ inputs and $F_{m,M}(\mathbf{y}) := \prod_{j\in M}(-1)^{\prod_{a=1}^{m+1} y_j^{(a)}}$, induction on $m \in \{0,\dots,d\}$ (following~\cite{BNS92}) gives $|\E[\Phi_m F_{m,M}]|^{2^m} \le (1 - 2^{-m})^{|M|}$: at $m=0$, $\Phi_0$ is independent of $\mathbf{y}^{(1)}$ giving $0^{|M|}$ (with $0^0 := 1$); for $m \ge 1$, factoring out $|\phi_1| \le 1$, applying Cauchy--Schwarz over $\mathbf{y}^{(2\dots m+1)}$, expanding the square over two independent copies $\mathbf{u},\mathbf{v} \in \{0,1\}^K$ of $\mathbf{y}^{(1)}$, and raising to power $2^{m-1}$ via Jensen's inequality before invoking the induction hypothesis gives $|\E[\Phi_m F_{m,M}]|^{2^m} \le \E_{\mathbf{u},\mathbf{v}}[(1 - 2^{-(m-1)})^{|M \cap \Delta(\mathbf{u},\mathbf{v})|}] = (1 - 2^{-m})^{|M|}$. Setting $m=d, M=[K]$ proves (1).

(2) Let $\widehat{G}$ be a complete set of irreducible unitary representations $\rho : G \to U(d_\rho)$ ($\sum_{\rho\in\widehat{G}} d_\rho^2 = |G|$, \cite{Ser77}), and set $\widehat{S}(\rho) := \sum_{h\in S}\rho(h)$. By Schur orthogonality and Plancherel,
\[
\one[g \in S] = \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho \Tr(\widehat{S}(\rho)^*\rho(g)), \qquad \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho \|\widehat{S}(\rho)\|_F^2 = |S|.
\]
Writing the SVD $\widehat{S}(\rho) = U_\rho\Sigma_\rho V_\rho^*$ ($\Sigma_\rho = \operatorname{diag}(\sigma_{\rho,1},\dots,\sigma_{\rho,d_\rho})$) and substituting $g = g_1\cdots g_{r_0}$, trace cyclicity yields
\[
\Tr(\widehat{S}(\rho)^*\rho(g_1)\cdots\rho(g_{r_0})) \;=\; \sum_{i_1,\dots,i_{r_0}=1}^{d_\rho} \sigma_{\rho,i_1}\,(U_\rho^*\rho(g_1))_{i_1,i_2}\,\rho(g_2)_{i_2,i_3}\cdots (\rho(g_{r_0})V_\rho)_{i_{r_0},i_1}.
\]
Every unitary matrix entry has modulus $\le 1$ and depends only on $\mathbf{y}^{(-a)}$. Summing coefficient moduli and applying Cauchy--Schwarz twice ($\sum_j \sigma_{\rho,j} \le \sqrt{d_\rho}\|\widehat{S}(\rho)\|_F$, then over $\rho\in\widehat{G}$) yields
\[
\nu_{r_0}^{\C}(\one[g_1\cdots g_{r_0}\in S]) \;\le\; \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho^{r_0}\sum_{j=1}^{d_\rho}\sigma_{\rho,j} \;\le\; \sqrt{|S|}\sqrt{\frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho^2\cdot d_\rho^{2r_0-2}} \;\le\; \sqrt{|S|}\, d_{\max}(G)^{r_0-1}.
\]

(3) Write $H := G/A$ ($|H| = D_0 \le D$) with coset representatives $\{s_t : t \in H\}$, conjugation automorphisms $\phi_t(\alpha) := s_t\alpha s_t^{-1} \in A$, and $2$-cocycle $s_{t_1}s_{t_2} = c(t_1,t_2)s_{t_1t_2}$. Decompose $g_a(\mathbf{y}^{(-a)}) = \alpha_a(\mathbf{y}^{(-a)}) s_{\tau_a(\mathbf{y}^{(-a)})}$ (with $\tau_a : (\{0,1\}^K)^{r_0-1} \to H$) and $S = \bigsqcup_{t\in H}(S_t\cdot s_t)$ ($\sum |S_t| = |S| \le \tau$). Pushing all $s_{\tau_a}$ right (using that $A$ is abelian so conjugation by $s_{t_1}\cdots s_{t_{a-1}}$ equals $\phi_{t_1\cdots t_{a-1}}$ independently of the cocycle factor), writing the abelian group $A$ additively from here on, and setting $\tilde{\alpha}_{a,\mathbf{t}} := \phi_{t_1\cdots t_{a-1}}\circ \alpha_a$ yields
\[
\one[g_1\cdots g_{r_0} \in S] \;=\; \sum_{t\in H}\sum_{\substack{\mathbf{t}\in H^{r_0} \\ t_1\cdots t_{r_0}=t}} \Bigl(\prod_{a=1}^{r_0}\one\bigl[\tau_a(\mathbf{y}^{(-a)}) = t_a\bigr]\Bigr)\,\one\!\Bigl[\sum_{a=1}^{r_0}\tilde{\alpha}_{a,\mathbf{t}}(\mathbf{y}^{(-a)}) \in S_t - C(\mathbf{t})\Bigr],
\]
where $C(\mathbf{t}) \in A$ is the accumulated cocycle constant of $\mathbf{t}$.
For each $\mathbf{t}$ with $S_t \neq \emptyset$, the finitely generated abelian subgroup $\Gamma \le A$ spanned by the finite image of $\tilde{\alpha}_{a,\mathbf{t}}$ and $S_t - C(\mathbf{t})$ decomposes as $\Gamma \cong \Z^s \oplus T$ ($T$ finite abelian); choosing an integer $M > \max\|\pi_{\Z^s}(u - v)\|_\infty$ over all $r_0$-fold sums $u$ of $\tilde{\alpha}_{a,\mathbf{t}}$ and all targets $v \in S_t - C(\mathbf{t})$ projects $\Gamma$ onto the finite abelian quotient $\overline{\Gamma} = (\Z/M\Z)^s \oplus T$ without sending any nonzero difference $u - v$ to~$0$, thereby preserving membership in $S_t - C(\mathbf{t})$. Applying Part~(2) to $\overline{\Gamma}$ ($d_{\max}(\overline{\Gamma}) = 1$) bounds each $\mathbf{t}$-summand by $\sqrt{|S_t|}$, so summing over the $D_0^{r_0-1}$ tuples $\mathbf{t}$ per $t \in H$ gives $\nu_{r_0}^{\C} \le D_0^{r_0-1}\sum_{t\in H}\sqrt{|S_t|} \le D^{r_0-1}\min(\tau,\sqrt{D\tau}) = \Lambda$.

(4) Expanding $E(z) = \sum_{\alpha\in\{0,1\}^{S_{\mathrm{grp}}}} E(\alpha)\prod_{\alpha_u=1} z_u\prod_{\alpha_u=0}(1-z_u)$ with $\nu_{r_0}^{\C}(z_u) \le \Lambda$ and $\nu_{r_0}^{\C}(1-z_u) \le \Lambda + 1$ gives $\nu_{r_0}^{\C}(E) \le (2\Lambda + 1)^{S_{\mathrm{grp}}}$, and a single sign-cell gives $(\Lambda+1)^{d_{\mathrm{grp}}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frege-space}(a)]
Assume $s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$. For $\alpha \in \mathcal{H}$, let $\mu_\alpha$ be uniform on $(\{0,1\}^{r_0 K})^N$ conditioned on $\GIP_{r_0,K}(\mathbf{y}_i) = \alpha(i)$ for $i \in \dom(\alpha)$. For any step $t$ and free block $i^* \notin \dom(\alpha)$, fixing all blocks $i \neq i^*$ restricts every global gate over $G_u \in \mathcal{G}_D$ to a single-block gate on block $i^*$ over the same $G_u$. By Lemma~\ref{lem:peter-weyl}(1)--(4), $|\E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}]| \le (2\Lambda+1)^{S_{\mathrm{grp}}}(1-2^{-d})^{K/2^d} =: \varepsilon_0$. For $K \ge 2^d$, $\eta_0 := (1-2^{-d})^K \le e^{-1} < \frac{1}{2}$ gives $\frac{2}{1-\eta_0^2} < 3$ and $\eta_0 \le \varepsilon_0$; setting $p := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$, $\delta := \E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}]$, and $q_b := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t) \mid \GIP_{r_0,K}(\mathbf{y}_{i^*}) = b]$, exact Bayes conditioning gives $|q_b - p| \le |q_0 - q_1| = \frac{2}{1-\eta_0^2}|\delta - \eta_0 p| \le \frac{2(\varepsilon_0+\eta_0)}{1-\eta_0^2} < 6\varepsilon_0$ ($b \in \{0,1\}$). We now maintain $\alpha_t \in \mathcal{H}$ with $\dom(\alpha_t) = \blk(\mathcal{A}_t)$ (so $|\dom(\alpha_t)| \le s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$) and track $p_t := \Pr_{\mu_{\alpha_t}}[\Sat(\mathcal{D}_t)]$ from $p_0 = 1$ to $p_T = 0$. Because $\alpha_t \in \mathcal{H}$ covers $\blk(\mathcal{A}_t)$ and falsifies no base clause, every assignment in $\supp(\mu_{\alpha_t})$ satisfies $\mathcal{A}_t$; hence sound semantic inference ($\mathcal{A}_t \cup \mathcal{D}_t \models C_{\mathrm{new}}$) and derived-line erasure never decrease $p_t$. On axiom erasure or download, we first drop removed blocks from $\alpha_t$ (each drop from $\alpha$ to $\alpha'$ changes $p$ by $|q_b - p'| < 6\varepsilon_0$, by the single-block bound applied at $\alpha'$) and then extend $\alpha_t \in \mathcal{H}$ to any newly downloaded blocks (each extension changes $p$ by $< 6\varepsilon_0$). Since each of the $T_{\mathrm{dl}}$ downloads introduces at most $w_0$ blocks, there are at most $w_0 T_{\mathrm{dl}}$ extensions and at most $w_0 T_{\mathrm{dl}}$ drops, yielding $0 = p_T \ge 1 - 12 w_0 T_{\mathrm{dl}}\varepsilon_0$.

For a connected simple $3$-regular $\eta$-edge-expander $\Tseitin_2$ ($w_0 = 3, N = \frac{3}{2}|V| \ge 6$, where $|\partial(S)| \ge \eta|S|$ for every $|S| \le |V|/2$), every balanced cut $|V|/3 \le |S| \le 2|V|/3$ has $|\partial(S)| \ge \frac{\eta|V|}{3}$, so resolution width is at least $\frac{\eta |V|}{3} = \frac{2\eta N}{9}$ by Ben-Sasson--Wigderson~\cite{BW01}, giving an Atserias--Dalmau extendable family~\cite{AD08} with $D_{\mathrm{AD}} = \lceil\frac{2\eta N}{9}\rceil - 1 = \Omega(N)$; with $K = \lceil 4^{d+1}N\rceil$, $T_{\mathrm{dl}} \le 2^N$ gives $36\cdot 2^N e^{-4N} < 2^{-3N}$ (since $e^4 > 32$ and $2^6 = 64 > 36$), forcing $S_{\mathrm{grp}} > \frac{3N}{\log_2(2\Lambda+1)}$, whereas summing the $|V| = \frac{2}{3}N$ lifted vertex-parity polynomials in $\F_2[\mathbf{y}]$ via one running accumulator refutes $\Phi$ in degree $d+1$, line space~$3$, and $O(K N^2) = O_d(N^3)$ total monomial occurrences. Finally, for an arbitrary-size mixed-group decision-DAG refutation $\Pi$, walking root-to-leaf under $\mu = \Unif((\{0,1\}^{r_0 K})^N)$ and choosing at each internal node the outgoing branch maximizing conditional probability given the prefix sign-cell traces a path $\pi$ to a leaf $\ell$ whose path sign-cell $\mathcal{R}_\pi$ (the intersection of the $\le d_{\mathrm{grp}}$ gate outcomes along $\pi$, a subset of the inputs reaching $\ell$) obeys $\Pr_\mu[\mathcal{R}_\pi] \ge 2^{-d_{\mathrm{grp}}}$ and falsifies the leaf axiom. If leaf $\ell$ is labeled by a block-clause $C_\ell \circ \GIP_{r_0,K}$ (non-empty since $\bot \notin F$), picking $i^* \in \blk(C_\ell)$ makes $\GIP_{r_0,K}(\mathbf{y}_{i^*})$ constant on $\mathcal{R}_\pi$, so conditioning on all blocks $i \neq i^*$ and applying Lemma~\ref{lem:peter-weyl}(1),(4) gives $2^{-d_{\mathrm{grp}}} \le \Pr_\mu[\mathcal{R}_\pi] = \bigl|\E_\mu\bigl[\one_{\mathcal{R}_\pi}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}\bigr]\bigr| \le (\Lambda + 1)^{d_{\mathrm{grp}}} e^{-K/4^d}$; if leaf $\ell$ is labeled by a bundled vertex-parity axiom $P_v$ on $\Tseitin_2 \circ \GIP_{r_0,K}$, then $\prod_{e \ni v}(-1)^{\GIP_{r_0,K}(\mathbf{y}_e)} = (-1)^{1+\sigma(v)}$ identically on $\mathcal{R}_\pi$, so fixing one incident edge $e^* \ni v$ and conditioning on all blocks $i \neq e^*$ yields the same bound $2^{-d_{\mathrm{grp}}} \le \Pr_\mu[\mathcal{R}_\pi] = \bigl|\E_\mu\bigl[\one_{\mathcal{R}_\pi}\prod_{e \ni v}(-1)^{\GIP_{r_0,K}(\mathbf{y}_e)}\bigr]\bigr| \le (\Lambda + 1)^{d_{\mathrm{grp}}} e^{-K/4^d}$ by Lemma~\ref{lem:peter-weyl}. In both encodings, $d_{\mathrm{grp}} \ge \frac{K}{4^d\ln(2(\Lambda+1))}$.
\end{proof}

\subsection{Unbounded-Weight Halfspaces and Proof of Theorem~\ref{thm:frege-space}(b)}\label{subsec:unbounded-ltf}

Here $\IP_K(\mathbf{u}_i,\mathbf{v}_i) := \bigoplus_{j=1}^K u_{i,j} v_{i,j}$ on global player blocks $(\mathbf{u},\mathbf{v}) \in \{0,1\}^{KN} \times \{0,1\}^{KN}$; $\LTF_{W=\infty}$ denotes the class of all real-weight linear threshold predicates $\one[a^\top \mathbf{u} + b^\top \mathbf{v} \ge \theta]$ ($a,b \in \R^{KN}, \theta \in \R$); and $\mathrm{lin}_{\Z_q}$ denotes the class of modular linear congruences $\one[a^\top \mathbf{u} + b^\top \mathbf{v} \equiv c \pmod q]$ ($a,b \in \Z_q^{KN}, c \in \Z_q$). Fixing all blocks $i \neq i^*$ restricts each global gate to a single-block gate on $\{0,1\}^K \times \{0,1\}^K$ of the same class. Both real halfspaces and modular congruences admit small two-party randomized communication protocols (via Nisan~\cite{Nis93} and direct $\lceil\log_2 q\rceil$-bit transmission), placing lines built from them within the general low-communication length--space framework of Huynh--Nordstr\"om~\cite{HN12} and G\"o\"os--Pitassi~\cite{GooP18}; Theorem~\ref{thm:frege-space}(b) provides an explicit closed-form trade-off parameterized by axiom download count $T_{\mathrm{dl}}$ (allowing unlimited zero-download internal inferences) and Atserias--Dalmau extendability on expander $\Tseitin_2 \circ \IP_K$, separating these systems from degree-$2$, line-space-$3$ $\PC/\F_2$. Recall $B_{\mathrm{GT}}(K+1,\delta') := \lceil\log_2(K+2)\rceil(\lceil\log_2(\lceil\log_2(K+2)\rceil/\delta')\rceil + 1) + 1$.

\begin{lemma}[Unbounded-Weight Halfspace Discrepancy]\label{lem:ltf-lindsey}
For any $K \ge 1$ and $Q \ge 2$, the following single-block communication and discrepancy bounds hold.
\begin{enumerate}
  \item[\textup{(1)}] For every real halfspace $G(u,v) = \one[a^\top u + b^\top v \ge \theta]$ (with arbitrary $a,b \in \R^K$ and $\theta \in \R$) and every $\delta' \in (0,1)$, there is a public-coin two-party protocol $\mathcal{P}_G$ exchanging at most $B_{\mathrm{GT}}(K+1,\delta')$ bits with $\Pr_\omega[\mathcal{P}_G(u,v;\omega) \neq G(u,v)] \le \delta'$ for all $u,v \in \{0,1\}^K$.
  \item[\textup{(2)}] For any Boolean function $E : \{0,1\}^K \times \{0,1\}^K \to \{0,1\}$ of $S_{\LTF}$ real halfspaces and $S_{\mathrm{lin}}$ congruences mod $q \le Q$ and any $\varepsilon_0 \in (0,1)$, putting $B := B'_{\LTF} + S_{\mathrm{lin}}\lceil\log_2 Q\rceil$ where $B'_{\LTF} := 0$ if $S_{\LTF} = 0$ and $B'_{\LTF} := S_{\LTF} B_{\mathrm{GT}}(K+1, \frac{\varepsilon_0}{2S_{\LTF}})$ if $S_{\LTF} \ge 1$, we have
  \[
  \bigl|\E_{u,v}\bigl[E(u,v)(-1)^{\IP_K(u,v)}\bigr]\bigr| \;\le\; \frac{\varepsilon_0}{2}\one[S_{\LTF}\ge 1] + 2^{B - K/2}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Sort the distinct values $r_0 < r_1 < \dots < r_{M-1}$ ($M \le 2^K$) of $\{a^\top u : u \in \{0,1\}^K\}$. Alice maps $u$ to the rank $x(u) \in \{0,\dots,M-1\}$ with $a^\top u = r_{x(u)}$; Bob maps $v$ to the least $y(v) \in \{0,\dots,M-1\}$ with $r_{y(v)} + b^\top v \ge \theta$ (or $M$ if none exists). Then $G(u,v) = \one[x(u) \ge y(v)]$ reduces exactly to Greater-Than on $(K+1)$-bit integers. Binary search on the first differing bit takes $R = \lceil\log_2(K+2)\rceil$ rounds, with Alice sending $r = \lceil\log_2(R/\delta')\rceil$ public-coin inner products mod~$2$ and Bob replying $1$ bit per round, plus $1$ final bit from Alice (following Nisan~\cite{Nis93}), totaling $\le B_{\mathrm{GT}}(K+1,\delta')$ bits and error $\le \delta'$ by a union bound.

(2) Run Part~(1) with $\delta' = \frac{\varepsilon_0}{2S_{\LTF}}$ on each halfspace and have Alice send $a_j^\top u \bmod q_j$ in $\lceil\log_2 q_j\rceil \le \lceil\log_2 Q\rceil$ bits for each congruence. For each fixed coin tape $\omega$, the transcript partitions $\{0,1\}^K \times \{0,1\}^K$ into $\le 2^B$ rectangles, inside each of which Bob carves out one accepting sub-rectangle $A_\tau \times B_\tau^{(1)}$. By Lindsey's lemma~\cite{CG88} ($\|(-1)^{\IP_K}\|_{2\to 2} = 2^{K/2}$), each sub-rectangle contributes $\le 2^{-K/2}$, so summing over $\le 2^B$ rectangles and averaging over $\omega$ gives (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frege-space}(b)]
Note first that $T_{\mathrm{dl}} \ge 1$ for any valid refutation (since $\mathcal{M}_0 = \emptyset$ and $\emptyset \not\models \bot$, so $\log_2(8w_0 T_{\mathrm{dl}})$ is well-defined). Suppose $s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$ and the stated inequality fails; clearly $S_{\LTF} + S_{\mathrm{lin}} \ge 1$ by $D_{\mathrm{AD}}$-extendability. Put $\varepsilon_0 := \frac{1}{4w_0 T_{\mathrm{dl}}} \le \frac{1}{4}$; then $2B + 2\log_2(2/\varepsilon_0) \le K$ implies both $2^{B - K/2} \le \frac{\varepsilon_0}{2}$ and $\eta_0 := 2^{-K} \le \frac{\varepsilon_0^2}{4} \le \frac{\varepsilon_0}{16} \le \frac{1}{64}$. By Lemma~\ref{lem:ltf-lindsey}(2), at every step the single-block discrepancy $\delta := \E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\IP_K(\mathbf{y}_{i^*})}]$ obeys $|\delta| \le \varepsilon_0$. Letting $p := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$ and $q_b := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t) \mid \IP_K(\mathbf{y}_{i^*}) = b]$ (with $\Pr[\IP_K = b] = \frac{1 + (-1)^b\eta_0}{2}$), exact Bayes conditioning gives
\[
|q_b - p| \;=\; \frac{|\delta - \eta_0 p|}{1 + (-1)^b \eta_0} \;\le\; \frac{\varepsilon_0 + \eta_0}{1 - \eta_0} \;\le\; \frac{\varepsilon_0 + \varepsilon_0/16}{1 - 1/64} \;=\; \frac{68}{63}\,\varepsilon_0 \qquad (b \in \{0,1\}).
\]
Running the amortized Atserias--Dalmau density maintenance of Part~(a) (at most $2w_0 T_{\mathrm{dl}}$ total extensions and drops, with $2w_0 T_{\mathrm{dl}}\varepsilon_0 = \frac{1}{2}$) yields $p_T \ge 1 - 2w_0 T_{\mathrm{dl}}\cdot\frac{68}{63}\varepsilon_0 = \frac{29}{63} > 0$, contradicting $\bot \in \mathcal{D}_T$. On expander $\Tseitin_2 \circ \IP_K$ with $K = C N (\log N)^2$, $Q = N^b$, and $T_{\mathrm{dl}} \le N^{O(1)}$, if $S_{\LTF} \ge N$ the claimed bound holds trivially; otherwise $S_{\LTF} < N$ gives $B_{\mathrm{GT}}(K+1, \frac{1}{8w_0 S_{\LTF} T_{\mathrm{dl}}}) = O((\log N)^2)$, forcing $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\LTF}(\log N)^2 + S_{\mathrm{lin}}\log N = \Omega(N(\log N)^2)$, whereas summing the $|V|$ degree-$2$ lifted vertex-parity polynomials in $\PC/\F_2$ refutes $\Phi$ in degree~$2$ and line space~$3$.
\end{proof}

\section{Degree Lower Bounds for Scalar and Matrix Positivity Certificates}\label{sec:matrix-putinar}

Here we bound from below the polynomial degree required by scalar and matrix positivity certificates, proving Theorem~\ref{thm:matrix-putinar}: first the short elementary Archimedean LICQ separation on $\Delta_n$ (Part~(a)), then a degree-$1$ change of variables (matrix square-root pullback, with zero degree inflation for Matrix-Putinar and at most a factor-$2$ inflation for Full Matrix-Schm\"udgen) yielding linear $m \times m$ degree lower bounds across $M$-fold products of any non-singleton compact spectrahedron, instantiated on KYP, LQR Riccati, and Fiedler spectrahedra (Part~(b), Figure~\ref{fig:matrix-pullback}).

\input{fig3_matrix_pullback_v300.tex}

\subsection{Proof of Theorem~\ref{thm:matrix-putinar}(a): Archimedean LICQ Separation on \texorpdfstring{$\Delta_n$}{Delta\_n}}\label{subsec:simplex-putinar}

Let $\Delta_n := \{x \in \R^n : g_1 := x_1 \ge 0,\dots, g_n := x_n \ge 0,\ g_{n+1} := 1 - \sum_{i=1}^n x_i \ge 0\}$ (satisfying LICQ at every boundary point, since any proper subset of $\{e_1,\dots,e_n, -\mathbf{1}\}$ is linearly independent). Denote Putinar's degree-$D$ quadratic module~\cite{Put93} by $M_D(\Delta_n) := \{\sigma_0 + \sum_{i=1}^{n+1}\sigma_i g_i : \sigma_j \in \Sigma[x],\ \deg(\sigma_0) \le D,\ \deg(\sigma_i g_i) \le D\}$, Schm\"udgen's degree-$D$ preordering~\cite{Sch91} by $T_D(\Delta_n) := \{\sum_{S \subseteq [n+1]}\sigma_S\prod_{i\in S} g_i : \sigma_S \in \Sigma[x],\ \deg(\sigma_S\prod_{i\in S}g_i) \le D\}$, and Krivine--Handelman's degree-$D$ cone~\cite{Kri64,Han88} by $K_D(\Delta_n) := \{\sum_{|\alpha| \le D} c_\alpha \prod_{i=1}^{n+1} g_i^{\alpha_i} : c_\alpha \ge 0\}$. Define the minimum certificate degrees $D_{\mathrm{Put}}(f;\Delta_n) := \inf\{D : f \in M_D(\Delta_n)\}$, $D_{\mathrm{Schm}}(f;\Delta_n) := \inf\{D : f \in T_D(\Delta_n)\}$, $D_{\mathrm{Kriv}}(f;\Delta_n) := \inf\{D : f \in K_D(\Delta_n)\}$, and the restricted unit-denominator Stengle Positivstellensatz degree~\cite{Ste74} by $D_{\mathrm{Sten}}(f;\Delta_n) := \inf\{D : \exists\, t_1 \in T_{D - \deg f}(\Delta_n),\, t_2 \in T_D(\Delta_n)\text{ with } f(1 + t_1) = t_2\}$.

\begin{proof}[Proof of Theorem~\ref{thm:matrix-putinar}(a)]
For each $i \in [n]$, $1 - x_i = g_{n+1} + \sum_{j \neq i} g_j \in M_1(\Delta_n)$ and $1 + x_i = 1^2 + g_i \in M_1(\Delta_n)$, so $1 - x_i^2 = \frac{1}{2}(1-x_i)^2(1+x_i) + \frac{1}{2}(1+x_i)^2(1-x_i) \in M_3(\Delta_n)$; summing yields $n - \|x\|_2^2 \in M_3(\Delta_n)$. Clearly $f_\varepsilon = \varepsilon \cdot 1^2 + g_1 g_2 \in K_2(\Delta_n) \subseteq T_2(\Delta_n)$ (and $f_\varepsilon(1 + 0) = f_\varepsilon \in T_2(\Delta_n)$), giving $D_{\mathrm{Kriv}} = D_{\mathrm{Schm}} = D_{\mathrm{Sten}} = 2$ for every $\varepsilon \ge 0$ (as $\deg f_\varepsilon = 2$ rules out degree $\le 1$).

Setting $x_3 = \dots = x_n = 0$ (write $x := x_1, y := x_2$) reduces any $M_D(\Delta_n)$ representation of $f_\varepsilon$ to
\[
x y + \varepsilon \;=\; \sigma_0(x,y) + \sigma_1(x,y) x + \sigma_2(x,y) y + \sigma_3(x,y)(1 - x - y), \qquad \sigma_j \in \Sigma[x,y].
\]
At $\varepsilon = 0$: restricting to $y=0, x \in [0,1]$ forces $\sigma_0(x,0) = \sigma_1(x,0) = \sigma_3(x,0) \equiv 0$, so $y^2 \mid \sigma_0,\sigma_1,\sigma_3$; symmetrically $x^2 \mid \sigma_0,\sigma_2,\sigma_3$. Every RHS term vanishes to order $\ge 3$ at $(0,0)$ while LHS $= xy$ has order~$2$, proving $D_{\mathrm{Put}}(x_1 x_2; \Delta_n) = \infty$.

For $\varepsilon \in (0, 1]$, put $r := \lfloor D/2\rfloor \ge 1$ and write $\sigma_0 = \sum q_\ell^2$, $\sigma_3 = \sum q_{3,\ell}^2$, $\sigma_1 = \sum s_\ell^2$, $\sigma_2 = \sum \tilde{s}_\ell^2$ (each polynomial of degree $\le r$), collecting them into vector polynomials $\mathbf{q} := (q_\ell)_\ell$, $\mathbf{q}_3 := (q_{3,\ell})_\ell$, and $\mathbf{s} := (s_\ell)_\ell$; below $\mathbf{u}$ denotes an arbitrary unit vector of matching dimension. Recall for any univariate degree-$\le m$ polynomial $p$: Markov's inequality $\|p'\|_{[a,b]} \le \frac{2m^2}{b-a}\|p\|_{[a,b]}$~\cite{Mar89} (iterating gives $\|p''\|_{[a,b]} \le \frac{4m^4}{(b-a)^2}\|p\|_{[a,b]}$); Bernstein's inequality $|p'(t)| \le \frac{m}{\sqrt{a^2-t^2}}\|p\|_{[-a,a]}$~\cite{Ber12}; and Chebyshev extrapolation $|p(t)| \le |T_m(\frac{2t-(a+b)}{b-a})|\|p\|_{[a,b]}$ for $t \notin (a,b)$ (with $T_m$ increasing on $[1,\infty)$)~\cite{Riv90}. For $\delta := \frac{1}{16r^2}$, $z_0 := \frac{1/2+\delta}{1/2-\delta} \le 1 + \frac{2}{7r^2} < 1 + \frac{1}{2r^2}$ gives $T_m(z_0) < \cosh(1) < 2$ for all $0 \le m \le r$. We bound each term of $1 = \partial_{xy}(xy + \varepsilon)|_{(0,0)}$:
\begin{itemize}
  \item \emph{Term 1 ($\sigma_0$):} On $y=0, x\in[0,1]$, $\sigma_0(x,0) \le \varepsilon$ (and symmetrically on $x=0$), so Markov gives $\|\mathbf{q}(0,0)\|_2 \le \sqrt{\varepsilon}$, $\|\partial_x\mathbf{q}\|_2, \|\partial_y\mathbf{q}\|_2 \le 2r^2\sqrt{\varepsilon}$, and $\|\partial_{xx}\mathbf{q}\|_2, \|\partial_{yy}\mathbf{q}\|_2 \le 4r^4\sqrt{\varepsilon}$ at $(0,0)$. On the diagonal $x=y=t \in [0,\frac{1}{2}]$, $h(t) := \langle\mathbf{u}, \mathbf{q}(t,t)\rangle$ obeys $|h(t)| \le t + \sqrt{\varepsilon}$; putting $w(t) := \frac{h(t)-h(0)}{t}$ ($\deg w \le r-1$), $|w(t)| \le 1 + 32r^2\sqrt{\varepsilon}$ on $[\delta, \frac{1}{2}]$, so Chebyshev extrapolation + Markov on $[0,\frac{1}{2}]$ give $|h''(0)| = 2|w'(0)| \le 16r^2(1 + 32r^2\sqrt{\varepsilon})$. Since $h''(0) = \langle\mathbf{u}, (\partial_{xx} + 2\partial_{xy} + \partial_{yy})\mathbf{q}(0,0)\rangle$, the triangle inequality gives $\|\partial_{xy}\mathbf{q}(0,0)\|_2 \le 8r^2 + 260r^4\sqrt{\varepsilon}$, and $\partial_{xy}\sigma_0 = 2\langle\mathbf{q}, \partial_{xy}\mathbf{q}\rangle + 2\langle\partial_x\mathbf{q}, \partial_y\mathbf{q}\rangle$ gives $|\partial_{xy}\sigma_0(0,0)| \le 16r^2\sqrt{\varepsilon} + 528r^4\varepsilon$.
  \item \emph{Term 2 ($\sigma_3(1-x-y)$):} Since $1 - x - y = 1$ at $(0,0)$, evaluating at $(0,0)$ gives $\sigma_3(0,0) \le \varepsilon$, so $\|\mathbf{q}_3(0,0)\|_2 \le \sqrt{\varepsilon}$. On $[0,\frac{1}{2}]\times\{0\}$, $1-x \ge \frac{1}{2} \implies \sigma_3(x,0) \le 2\varepsilon$, so Markov on $[0,\frac{1}{2}]$ gives $\|\partial_x\mathbf{q}_3\|_2, \|\partial_y\mathbf{q}_3\|_2 \le 4r^2\sqrt{2\varepsilon}$ and $\|\partial_{xx}\mathbf{q}_3\|_2, \|\partial_{yy}\mathbf{q}_3\|_2 \le 16r^4\sqrt{2\varepsilon}$ at $(0,0)$, whence $|\partial_x\sigma_3(0,0)|, |\partial_y\sigma_3(0,0)| \le 8\sqrt{2}\,r^2\varepsilon$. On the diagonal $t \in [0,\frac{1}{4}]$, setting $h_3(t) := \langle\mathbf{u}, \mathbf{q}_3(t,t)\rangle$ ($1 - 2t \ge \frac{1}{2} \implies |h_3(t)| \le \sqrt{2}(t + \sqrt{\varepsilon})$), putting $w_3(t) := (h_3(t) - h_3(0))/t$ on $[\delta_3,\frac{1}{4}]$ ($\delta_3 := \frac{1}{32r^2}$, same $z_0$) gives $|w_3(t)| \le \sqrt{2} + 32(\sqrt{2}+1)r^2\sqrt{\varepsilon}$; Chebyshev extrapolation ($<2$) and Markov on $[0,\frac{1}{4}]$ yield $|h_3''(0)| = 2|w_3'(0)| \le 32r^2(\sqrt{2} + 32(\sqrt{2}+1)r^2\sqrt{\varepsilon})$ and hence $|\partial_{xy}\sigma_3(0,0)| \le 32\sqrt{2}\,r^2\sqrt{\varepsilon} + (1024(\sqrt{2}+1) + 32\sqrt{2} + 64)r^4\varepsilon < 46r^2\sqrt{\varepsilon} + 2582r^4\varepsilon$. By $\partial_{xy}(\sigma_3(1-x-y))|_{(0,0)} = \partial_{xy}\sigma_3 - \partial_x\sigma_3 - \partial_y\sigma_3$ and $16\sqrt{2}\,r^2\varepsilon < 23 r^4\varepsilon$ ($r \ge 1$), we obtain $|\partial_{xy}(\sigma_3(1-x-y))(0,0)| \le 46r^2\sqrt{\varepsilon} + 2605r^4\varepsilon$.
  \item \emph{Terms 3 \& 4 ($\sigma_1 x$ and $\sigma_2 y$):} Evaluating $\partial_x$ at $(0,0)$ gives $\sigma_1(0,0) = \sigma_3(0,0) - \partial_x\sigma_0(0,0) - \partial_x\sigma_3(0,0) \le (1 + 4r^2 + 8\sqrt{2}\,r^2)\varepsilon \le 17r^2\varepsilon \implies \sqrt{\sigma_1(0,0)} \le 5r\sqrt{\varepsilon}$. For any $y \in [0,\frac{1}{2}]$ and $x \in [\delta,\frac{1}{2}]$ (so $x + y \le 1$), dividing $xy + \varepsilon \ge x\sigma_1(x,y)$ by $x \ge \delta$ gives $\sigma_1(x,y) \le y + 16r^2\varepsilon$, hence $|\langle\mathbf{u},\mathbf{s}(x,y)\rangle| \le \sqrt{y + 16r^2\varepsilon} \le \sqrt{y} + 4r\sqrt{\varepsilon}$; Chebyshev extrapolation in~$x$ (since $\deg_x s_\ell \le r$ and $T_r(z_0) < 2$) to $x=0$ gives $|g(y)| := |\langle\mathbf{u},\mathbf{s}(0,y)\rangle| \le 2(\sqrt{y} + 4r\sqrt{\varepsilon})$. Setting $y = t^2$ on $[-a,a]$ ($a := \frac{1}{\sqrt{2}}$), the odd polynomial $H(t) := \frac{g(t^2)-g(0)}{t}$ ($\deg H \le 2r-1$, $H(0)=0, H'(0)=g'(0)$) obeys $|H'(t)| \le 4r M$ on $|t| \le \frac{1}{2}$ by Bernstein ($M := \|H\|_{[-a,a]}$). If $M > 0$, then $H(0) = 0$ and the mean value theorem give $|H(t)| \le 4rM|t| \le \frac{1}{2}M$ for $|t| \le \frac{1}{8r}$, forcing $M$ to be attained at some $|t_*| \in (\frac{1}{8r}, a]$, whence $M = |H(t_*)| \le (2|t_*| + 8r\sqrt{\varepsilon} + 5r\sqrt{\varepsilon})/|t_*| < 2 + 104r^2\sqrt{\varepsilon}$ (trivially true if $M = 0$), and Bernstein at $t=0$ ($a^{-1} = \sqrt{2}$, $2\sqrt{2} < 3$) gives $|g'(0)| = |H'(0)| < 3r(2 + 104r^2\sqrt{\varepsilon})$. Thus $|\partial_{xy}(\sigma_1 x)(0,0)| = |\partial_y\sigma_1(0,0)| = 2|\langle\mathbf{s}(0,0),\partial_y\mathbf{s}(0,0)\rangle| \le 60r^2\sqrt{\varepsilon} + 3120r^4\varepsilon$, and identically for $\sigma_2 y$.
\end{itemize}
Summing all four terms yields $1 \le 182 r^2\sqrt{\varepsilon} + 9373 r^4\varepsilon$. Setting $u := r^2\sqrt{\varepsilon}$, $u = \frac{1}{250}$ gives $0.728 + 0.149968 < 1$, forcing $r^2\sqrt{\varepsilon} > \frac{1}{250}$ and $D \ge 2r > \frac{2}{\sqrt{250}\,\varepsilon^{1/4}} > \frac{1}{8\varepsilon^{1/4}}$.
\end{proof}

\subsection{\texorpdfstring{Degree-$1$}{Degree-1} PSD Pullback and Proof of Theorem~\ref{thm:matrix-putinar}(b)}\label{subsec:matrix-putinar-proof}

Write $\Sym_m(\R)_{++}$ (resp.\ $\Sym_d(\R)_+$) for the cone of $m \times m$ real symmetric positive definite (resp.\ $d \times d$ positive semidefinite) matrices. A graph $G_{\mathrm{exp}} = (V,E)$ is an (unnormalized) \emph{$\eta$-edge-expander} if $|\partial(S)| \ge \eta|S|$ for every $S \subseteq V$ with $|S| \le |V|/2$ (where $\partial(S)$ is the set of edges crossing between $S$ and $V \setminus S$), and an \emph{odd charge} is a map $\sigma : V \to \{0,1\}$ with $\sum_{v \in V}\sigma(v) \equiv 1 \pmod 2$.

Let $\mathcal{X} = \{X \in \R^p : G_a(X) \succeq 0\ (a \in [q])\}$ be a compact spectrahedron defined by affine-linear symmetric matrix inequalities $G_a(X) \in \Sym_{k_a}(\R)$ (including scalar linear inequalities as $k_a = 1$). On $\mathcal{X}^M$, a \emph{degree-$2R$ $m \times m$ Matrix-Putinar certificate}~\cite{Put93,SH06} (see Huang~\cite{Hua25} for complementary polynomial degree upper bounds for fixed Archimedean matrix constraints) of $F(\mathbf{X}) \succeq \varepsilon I_m$ is an identity
\[
F(\mathbf{X}) - \varepsilon I_m \;=\; \sum_\ell W_{0,\ell}(\mathbf{X})^\top W_{0,\ell}(\mathbf{X}) + \sum_{e=1}^M \sum_{a=1}^q \sum_\ell W_{e,a,\ell}(\mathbf{X})^\top \bigl(G_a(X_e) \otimes I_{r_{e,a,\ell}}\bigr) W_{e,a,\ell}(\mathbf{X})
\]
with matrix polynomials $W_{0,\ell}(\mathbf{X}) \in \R^{r_{0,\ell}\times m}[\mathbf{X}]$ ($r_{0,\ell} \ge 1$) of degree $\le R$ and $W_{e,a,\ell}(\mathbf{X}) \in \R^{(k_a r_{e,a,\ell})\times m}[\mathbf{X}]$ ($r_{e,a,\ell} \ge 1$) of degree $\le R - 1$ (since $\deg G_a = 1$, $2\deg W + 1 \le 2R \implies \deg W \le R - 1$). A \emph{degree-$2R$ Full Matrix-Schm\"udgen certificate}~\cite{Sch91,SH06} additionally allows arbitrary finite Kronecker products $\bigotimes_{j=1}^k G_{a_j}(X_{e_j}) \otimes I_r$ ($r \ge 1$) conjugated by $W \in \R^{(r\prod_{j=1}^k k_{a_j})\times m}[\mathbf{X}]$ with $2\deg W + k \le 2R$.

\begin{lemma}[General Spectrahedral Degree-$1$ PSD Pullback]\label{lem:spectrahedral-pullback}
Suppose a compact spectrahedron $\mathcal{X} = \{X : G_a(X) \succeq 0\ (a \in [q])\}$ admits an affine-linear readout $t_{\mathcal{X}} : \mathcal{X} \to [-1, 1]$ and two feasible points $X^+, X^- \in \mathcal{X}$ with $t_{\mathcal{X}}(X^\pm) = \pm 1$ (which holds for every compact spectrahedron containing at least two distinct points, by normalizing any separating linear functional to $[-1,1]$). Let $G_{\mathrm{exp}} = (V,E)$ be any connected simple $3$-regular $\eta$-edge-expander on even $n = |V| \ge 4$ vertices ($\frac{\eta}{3}n > 4$, $M = \frac{3}{2}n$) with odd charge $\sigma$, let $m \ge 1$, $\{A_v\}_{v\in V} \subset \Sym_m(\R)_{++}$ ($\lambda_{\min}(A_v) \ge \lambda_0 > 0$), and $\varepsilon > 0$. Then $F_A(\mathbf{X}) := \sum_{v\in V}(1 - (-1)^{\sigma(v)}\prod_{e\ni v} t_{\mathcal{X}}(X_e)) A_v$ satisfies:
\begin{enumerate}
  \item[\textup{(1)}] $F_A(\mathbf{X}) \succeq 2\lambda_0 I_m$ for all $\mathbf{X} \in \mathcal{X}^M$;
  \item[\textup{(2)}] no degree-$2R$ $m \times m$ Matrix-Putinar certificate of $F_A \succeq \varepsilon I_m$ exists on $\mathcal{X}^M$ for $1 \le R < \frac{\eta}{6}n$;
  \item[\textup{(3)}] no degree-$2R$ Full Matrix-Schm\"udgen certificate of $F_A \succeq \varepsilon I_m$ exists on $\mathcal{X}^M$ for $1 \le R < \frac{\eta}{12}n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any unit $u \in \R^m$, $u^\top F_A(\mathbf{X}) u$ is multilinear in $t_e = t_{\mathcal{X}}(X_e) \in [-1,1]$, so its minimum is attained at a corner $t \in \{\pm 1\}^M$. Since $\prod_{v\in V}\prod_{e\ni v} t_e = \prod_{e\in E} t_e^2 = +1$ while $\prod_{v\in V}(-1)^{\sigma(v)} = -1$, at least one vertex $v^*$ has $(-1)^{\sigma(v^*)}\prod_{e\ni v^*} t_e = -1$, giving $u^\top F_A(\mathbf{X}) u \ge 2 u^\top A_{v^*} u \ge 2\lambda_0$.

(2)--(3) Set $D := \max(2R, 4)$ (Putinar) or $D := \max(4R, 4)$ (Full Schm\"udgen), so $4 \le D < \frac{\eta}{3}n$ by hypothesis ($\frac{\eta}{3}n > 4$ and $2R < \frac{\eta}{3}n$, resp.\ $4R < \frac{\eta}{3}n$). Define the degree-$D$ truncated Tseitin ideal span in $\R[z_e : e \in E]$ by
\[
\mathcal{I}_{\mathrm{Ts}}^{(D)} \;:=\; \operatorname{span}_\R\Bigl(\bigl\{q\,(z_e^2 - 1) : \deg q \le D - 2\bigr\} \cup \bigl\{q\,\bigl(\prod_{e\ni v} z_e - (-1)^{\sigma(v)}\bigr) : \deg q \le D - 3\bigr\}\Bigr),
\]
and define the degree-$1$ segment pullback $\Phi(X_e) := \frac{1+z_e}{2} X^+ + \frac{1-z_e}{2} X^-$. For every $a \in [q]$, let $S_{a,\pm} := G_a(X^\pm)^{1/2} \succeq 0$. By affine-linearity of $t_{\mathcal{X}}$ and $G_a$, $\Phi(t_{\mathcal{X}}(X_e)) = z_e$ and
\begin{align*}
G_a(\Phi(X_e)) &\;=\; M_a(z_e)^2 + R_a(z_e), \\
M_a(z_e) &\;:=\; \frac{1+z_e}{2} S_{a,+} + \frac{1-z_e}{2} S_{a,-}, \qquad R_a(z_e) \;:=\; \frac{1 - z_e^2}{4}(S_{a,+} - S_{a,-})^2.
\end{align*}
Since $\deg(1 - (-1)^{\sigma(v)}\prod_{e\ni v} z_e) = 3 < 4 \le D$, we have $\Tr(\Phi(F_A)) \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$. Pull back a degree-$2R$ Matrix-Putinar certificate via $\Phi$ and take $\Tr(\cdot)$ (collapsing the $m \times m$ matrix identity to a scalar one): every term $\Tr(W^\top((M_a^2 + R_a)\otimes I_r)W)$ decomposes into a scalar sum of squares $\Tr(((M_a\otimes I_r)W)^\top((M_a\otimes I_r)W))$ of degree $\le 2(\deg W + 1) \le 2R \le D$ (zero degree inflation) plus a multiple of $1 - z_e^2$ of total degree $\le 2\deg W + 2 \le 2R \le D$. For Full Matrix-Schm\"udgen, write $G_j := M_{a_j}(z_{e_j})^2 + R_{a_j}(z_{e_j}) = G_{a_j}(\Phi(X_{e_j}))$ (degree~$1$); the telescoping Kronecker identity
\[
\bigotimes_{j=1}^k (M_{a_j}^2 + R_{a_j}) - \bigotimes_{j=1}^k M_{a_j}^2 \;=\; \sum_{j=1}^k \Bigl(\bigotimes_{i=1}^{j-1} M_{a_i}^2\Bigr) \otimes R_{a_j} \otimes \Bigl(\bigotimes_{i=j+1}^k G_i\Bigr)
\]
decomposes each $k$-fold Kronecker term $W^\top((\bigotimes_{j=1}^k G_j)\otimes I_r)W$ ($2\deg W + k \le 2R$) into a leading square of degree $\le 2(\deg W + k) \le 2R + k \le 4R \le D$ (at most a factor-$2$ degree inflation) plus multiples of $1 - z_{e_j}^2$ of total degree $\le 2\deg W + 2(j-1) + 2 + (k-j) = 2\deg W + k + j \le 4R \le D$. Thus $\Tr(\Phi(F_A)) - \varepsilon m - \Sigma_{\SoS} \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$ for a scalar sum of squares $\Sigma_{\SoS}$ of degree $\le D$; subtracting $\Tr(\Phi(F_A)) \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$ yields $-\varepsilon m - \Sigma_{\SoS} \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$.

Following Grigoriev~\cite{Gri01a}, we construct the degree-$D$ coboundary pseudo-expectation $\tilde{\E}$ directly on $\R[z]_{\le D}$: first reduce every monomial modulo $z_e^2 - 1$ to a multilinear monomial $z_S := \prod_{e\in S} z_e$ ($|S| \le D$, so $\tilde{\E}[q(z_e^2 - 1)] = 0$ identically for all $\deg q \le D - 2$), and define $\tilde{\E}[z_S] := (-1)^{\sigma(U)}$ if $S = \partial(U)$ for some $U \subseteq V$ (unique by connectedness) of size $|U| \le D/\eta < n/3$, and $0$ otherwise. For any monomial $z_T$ with $|T| \le D - 3$ and any vertex $v \in V$ (writing $\partial(\{v\}) = \{e \in E : e \ni v\}$), note that $T = \partial(U)$ with $|U| \le D/\eta < n/3$ iff $T \triangle \partial(\{v\}) = \partial(U \triangle \{v\})$ with $|U \triangle \{v\}| \le D/\eta < n/3$ (indeed, $|\partial(U \triangle \{v\})| = |T \triangle \partial(\{v\})| \le D$ forces either $|U \triangle \{v\}| \le D/\eta$ or $|V \setminus (U \triangle \{v\})| \le D/\eta$ by $\eta$-edge-expansion, and the latter is impossible because $|U \triangle \{v\}| \le D/\eta + 1 < n/3 + 1 < n - D/\eta$ for $n > 4$, which follows automatically from $\eta \le 3$ on a $3$-regular graph and $\frac{\eta}{3}n > 4$); since $\sigma(U \triangle \{v\}) \equiv \sigma(U) + \sigma(v) \pmod 2$, this gives $\tilde{\E}[z_T(\prod_{e\ni v} z_e - (-1)^{\sigma(v)})] = 0$, so $\tilde{\E}$ vanishes identically on $\mathcal{I}_{\mathrm{Ts}}^{(D)}$. Moreover, on edge subsets $S \subseteq E$ of size $\le D/2$, declaring $S_1 \sim S_2$ iff $S_1 \triangle S_2 = \partial(U)$ with $|U| \le D/\eta < n/3$ defines an equivalence relation: if $S_1 \triangle S_2 = \partial(U_{12})$ and $S_2 \triangle S_3 = \partial(U_{23})$, then $|U_{12} \triangle U_{23}| \le 2D/\eta < 2n/3 < n - D/\eta$ while $|\partial(U_{12} \triangle U_{23})| = |S_1 \triangle S_3| \le D$, forcing $|U_{12} \triangle U_{23}| \le D/\eta < n/3$. Choosing a representative $S_0$ in each equivalence class $\mathcal{C}$ and setting $\epsilon(S) := (-1)^{\sigma(U_S)}$ ($S \triangle S_0 = \partial(U_S)$, $|U_S| < n/3$) gives $\tilde{\E}[z_{S_1} z_{S_2}] = \epsilon(S_1)\epsilon(S_2)$ on $\mathcal{C} \times \mathcal{C}$ and $0$ across distinct classes, so the moment matrix is block-diagonal with rank-$1$ PSD blocks $\epsilon\epsilon^\top \succeq 0$. Evaluating $\tilde{\E}$ on $-\varepsilon m - \Sigma_{\SoS} \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$ yields $-\varepsilon m = \tilde{\E}[\Sigma_{\SoS}] \ge 0$, contradicting $\varepsilon > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrix-putinar}(b)]
By Lemma~\ref{lem:spectrahedral-pullback}, the general statement holds immediately, and it suffices to verify compactness, $t_{\mathcal{X}}(\mathcal{X}) \subseteq [-1, 1]$, and explicit feasible endpoints $X^\pm \in \mathcal{X}$ with $t_{\mathcal{X}}(X^\pm) = \pm 1$ for the three named control and spectral domains:
\begin{enumerate}
  \item \emph{KYP passive control $\mathcal{K}_{\mathrm{KYP}}(A,B)$~\cite{Yak62,Kal63,BEFB94}:} Defined on $(P,C,D) \in \Sym_d(\R) \times \R^{r\times d} \times \Sym_r(\R)$ by $P \succeq 0$, $1 - \Tr(P) \ge 0$, $I_r - D \succeq 0$, and $G_{\mathrm{KYP}}(P,C,D) := \bigl(\begin{smallmatrix} -(A^\top P + PA) & PB - C^\top \\ B^\top P - C & D + D^\top \end{smallmatrix}\bigr) \succeq 0$ ($A + A^\top \preceq -2\alpha I_d$, $\alpha > 0$). Here $0 \preceq P$ and $\Tr(P) \le 1$ give $\|P\|_F \le 1$; the $(2,2)$ block $D + D^\top = 2D \succeq 0$ together with $I_r - D \succeq 0$ gives $0 \preceq D \preceq I_r$, hence $\|D\|_F \le \sqrt{r}$ and $D_{1,1} \in [0,1]$; and $2\times 2$ block PSD Cauchy--Schwarz on $G_{\mathrm{KYP}} \succeq 0$ yields $\|PB - C^\top\|_F^2 \le \Tr(-(A^\top P+PA))\Tr(2D) \le 4r\|A\|_F$, proving compactness. With $t_{\mathrm{KYP}}(P,C,D) := 2D_{1,1} - 1 \in [-1,1]$, the points $X^+ := (0,0,I_r)$ ($G_{\mathrm{KYP}}(X^+) = \operatorname{diag}(0, 2I_r) \succeq 0$) and $X^- := (\frac{1}{d}I_d, \frac{1}{d}B^\top, 0)$ ($G_{\mathrm{KYP}}(X^-) = \operatorname{diag}(-\frac{1}{d}(A^\top + A), 0) \succeq 0$) are feasible with $t_{\mathrm{KYP}}(X^\pm) = \pm 1$.
  \item \emph{Discrete-time LQR algebraic Riccati $\mathcal{R}_{\mathrm{Ric}}(A,B,Q,R_0)$~\cite{Lan95,BEFB94}:} Defined on $P \in \Sym_d(\R)$ by $P \succeq 0$ and $G_{\mathrm{Ric}}(P) := \bigl(\begin{smallmatrix} A^\top P A - P + Q & A^\top P B \\ B^\top P A & R_0 + B^\top P B \end{smallmatrix}\bigr) \succeq 0$ ($\|A\|_2 = \rho_0 < 1$, $Q, R_0 \succ 0$). The $(1,1)$ block gives $P - A^\top P A \preceq Q$; iterating yields $0 \preceq P \preceq P_{\max} := \sum_{k=0}^\infty (A^\top)^k Q A^k \preceq \frac{\|Q\|_2}{1-\rho_0^2} I_d$, so $\mathcal{R}_{\mathrm{Ric}}$ is naturally compact with no artificial trace bound. The Riccati operator $\mathcal{R}(P) := Q + A^\top P A - A^\top P B(R_0 + B^\top P B)^{-1} B^\top P A = \min_K (Q + K^\top R_0 K + (A+BK)^\top P(A+BK))$ is monotone on $\Sym_d(\R)_+$ and bounded above by $Q + A^\top P A$, so $P_0 := 0$, $P_{t+1} := \mathcal{R}(P_t)$ converges monotonically to an SPD fixed point $P_* = \mathcal{R}(P_*) \succeq Q \succ 0$. Setting $K_* := -(R_0+B^\top P_* B)^{-1} B^\top P_* A$ and $A_* := A + BK_*$ gives $A_*^\top P_* A_* \preceq P_* - Q \prec P_*$, so $\rho(A_*) < 1$. By Schur complement, every $P \in \mathcal{R}_{\mathrm{Ric}}$ obeys $P \preceq \mathcal{R}(P) \preceq Q + K_*^\top R_0 K_* + A_*^\top P A_*$, so $P - P_* \preceq (A_*^\top)^k(P - P_*)A_*^k \to 0$, proving $0 \preceq P \preceq P_*$. Hence $t_{\mathrm{Ric}}(P) := \frac{2}{\Tr(P_*)}\Tr(P) - 1 \in [-1,1]$ attains $\pm 1$ on the feasible points $P^+ := P_*$ and $P^- := 0$.
  \item \emph{Fiedler algebraic connectivity $\mathcal{F}_{\mathrm{Fied},d}(\mu)$~\cite{Fie73,GBS08}:} Defined on $w \in [0,1]^{\binom{d}{2}}$ ($d \ge 3$, $\mu \in (0, d-2]$) by $G_{\mathrm{Fied}}(w) := L(w) + \frac{\mu}{d} J_d - \mu I_d \succeq 0$, where $L(w) = \sum_{i<j} w_{i,j}(e_i - e_j)(e_i - e_j)^\top$. Compactness is immediate; since $G_{\mathrm{Fied}}(w)\mathbf{1} = 0$ and $J_d = 0$ on $\mathbf{1}^\perp$, feasibility is equivalent to $\lambda_2(L(w)) \ge \mu$, and both $w^+ := \mathbf{1}$ ($\lambda_2 = d > \mu$) and $w^- := \mathbf{1} - e_{1,2}$ ($\lambda_2 = d - 2 \ge \mu$) are feasible with $t_{\mathrm{Fied}}(w) := 2w_{1,2} - 1 \in [-1,1]$ attaining $\pm 1$. \qedhere
\end{enumerate}
\end{proof}

\section{Classical versus Quantum Sum-of-Squares Certificates}\label{sec:ncsos}

Here we compare classical (commuting) and quantum (non-commuting) sum-of-squares certificates for two infinite families of Bell inequalities, proving Theorem~\ref{thm:ncsos-phases} (Figure~\ref{fig:ncsos-phases}). Given two graphs $G, H$, their \emph{Cartesian product} $G \square H$ has vertex set $V(G)\times V(H)$ with $(u,w)$ adjacent to $(u',w')$ iff either $u = u'$ and $\{w,w'\} \in E(H)$, or $w = w'$ and $\{u,u'\} \in E(G)$. Let $\mathcal{A}_n := \R\langle A_1,\dots,A_n, B_1,\dots,B_n\rangle$ be the free associative $*$-algebra on Hermitian generators ($A_u^* = A_u, B_v^* = B_v$), with commutator $[A_u, B_v] := A_u B_v - B_v A_u$, bipartite Bell ideal $\mathcal{I}_{\mathrm{Bell},n} := \langle A_u^2 - 1,\, B_v^2 - 1,\, [A_u, B_v]\rangle \subset \mathcal{A}_n$, and commutative counterpart $\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}} := \langle A_u^2 - 1,\, B_v^2 - 1\rangle \subset \R[\mathbf{A},\mathbf{B}]$. On a graph $H = (V,E)$ with $|V| = n$ and Laplacian $L(H)$, the bipartite XOR Bell operator is $\mathcal{B}_{L(H)} := \mathbf{A}^\top L(H)\mathbf{B} = \sum_{\{u,v\}\in E}(A_u - A_v)(B_u - B_v)$. Denote by $d_{\NCSoS}(\gamma)$ (resp.\ $d_{\SoS}(\gamma)$) the minimum even integer $2r$ such that $\gamma I - \mathcal{B}_{L(H)} \equiv \sum_t p_t^* p_t$ modulo $\mathcal{I}_{\mathrm{Bell},n}$ (resp.\ $\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}}$) with $\deg(p_t) \le r$, or $\infty$ if no such sum of squares exists. Since $L(H) \succeq 0$, Cauchy--Schwarz gives $x^\top L(H) y \le \frac{1}{2}(x^\top L(H) x + y^\top L(H) y)$ for all $x, y \in \{\pm 1\}^n$ (with equality at $x = y$), so $\beta_C = \max_{x,y\in\{\pm 1\}^n} x^\top L(H) y = 4\MaxCut(H)$. Note that in Part~(a) below, connectedness of $C_{2m+1}\square Q_d$ is essential (as $2^d$ disjoint copies of $C_{2m+1}$ trivially yield an additive gap $\Omega(2^d)$), while the relative gap $(\beta_Q - \beta_C)/\beta_C = \Theta(1/(d m))$ tends to~$0$. We first record two short algebraic identities.

\input{fig4_ncsos_phases_v210.tex}

\begin{lemma}[$\SoS_2 \to \NCSoS_2$ Lift and Odd-Cycle $\SoS_4$ Triangulation]\label{lem:ncsos-helpers}
The following two algebraic reductions hold for all graphs and odd cycles.
\begin{enumerate}
  \item[\textup{(1)}] For any graph $H$ on $n$ vertices and any $\gamma \in \R$, if $\gamma - \mathcal{B}_{L(H)}$ admits a commutative degree-$2$ $\SoS$ certificate modulo $\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}}$, then it admits a non-commutative degree-$2$ $\NCSoS_2$ certificate modulo $\mathcal{I}_{\mathrm{Bell},n}$ (recovering for Laplacian XOR operators the classical XOR-game equivalence of Tsirelson~\cite{Tsi87} and Wehner~\cite{Weh06}; hence $\gamma < \beta_Q \implies d_{\SoS}(\gamma) \ge 4$).
  \item[\textup{(2)}] For every integer $m \ge 1$ and commuting variables $x_0,\dots,x_{2m}$ modulo $\langle x_k^2 - 1\rangle$ (indices mod $2m+1$), we have the exact $(2m-1)$-square $\SoS_4$ identity
  \[
  \sum_{k=0}^{2m}\bigl(1 + x_k x_{k+1}\bigr) - 2 \;\equiv\; \frac{1}{4}\sum_{k=1}^{2m-1}\Bigl(\bigl(x_0 + (-1)^{k-1} x_k\bigr)\bigl(x_k + x_{k+1}\bigr)\Bigr)^2 \pmod{\langle x_k^2 - 1\rangle}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\gamma - \mathcal{B}_{L(H)} \equiv \sum_t (c_t + \mathbf{u}_t^\top \mathbf{A} + \mathbf{v}_t^\top \mathbf{B})^2 \pmod{\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}}}$. By linear independence of $\{1, A_i, B_j, A_i B_j, A_i A_{i'}, B_j B_{j'}\}$ ($i < i', j < j'$) on $\{\pm 1\}^{2n}$, the absence of same-side off-diagonal terms in $\gamma - \mathcal{B}_{L(H)}$ forces $\sum_t u_{t,i} u_{t,i'} = \sum_t v_{t,j} v_{t,j'} = 0$ for all $i \neq i'$ and $j \neq j'$. Expanding the exact same squares in the non-commutative quotient $\mathcal{A}_n / \mathcal{I}_{\mathrm{Bell},n}$ therefore cancels every off-diagonal product $A_i A_{i'}$ and $B_j B_{j'}$ identically without using $[A_i, A_{i'}]$ or $[B_j, B_{j'}]$, giving a valid $\NCSoS_2$ certificate.

(2) Define alternating chords $c_k := (-1)^{k-1} x_0 x_k$ ($1 \le k \le 2m$), so $c_1 = x_0 x_1$, $c_{2m} = -x_0 x_{2m}$, and $c_{k+1} = -c_k x_k x_{k+1}$ modulo $x_k^2 - 1$. For each $1 \le k \le 2m-1$,
\[
1 + c_k + x_k x_{k+1} - c_{k+1} \;=\; (1 + c_k)(1 + x_k x_{k+1}) \;\equiv\; \frac{1}{4}\Bigl(\bigl(x_0 + (-1)^{k-1} x_k\bigr)\bigl(x_k + x_{k+1}\bigr)\Bigr)^2 \pmod{\langle x_j^2 - 1\rangle}.
\]
Summing $k = 1,\dots,2m-1$ telescopes $\sum_{k=1}^{2m-1}(c_k - c_{k+1}) = c_1 - c_{2m} = x_0 x_1 + x_{2m} x_0$, yielding $(2m-1) + \sum_{k=0}^{2m} x_k x_{k+1} = \sum_{k=0}^{2m}(1 + x_k x_{k+1}) - 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ncsos-phases}(a)]
The Laplacian $L := L(C_{2m+1} \square Q_d) = L(C_{2m+1})\otimes I_{2^d} + I_{2m+1}\otimes L(Q_d)$ ($n = 2^d(2m+1)$) has eigenvalues $(2 - 2\cos\frac{2\pi j}{2m+1}) + 2r$ ($0 \le j \le 2m$, $0 \le r \le d$, multiplicity $\binom{d}{r}$), with $\mu_0 = 0$ (multiplicity~$1$) and maximum $\mu_{\max} = 2d + 2 + 2\cos\frac{\pi}{2m+1}$ on eigenspace $J_{\max}$ of multiplicity~$2$.

\emph{Quantum maximum $\beta_Q$ and Regime~3 ($\gamma \ge \beta_Q$):} In a real orthonormal eigenbasis $\{u_a\}_{a=0}^{n-1}$ of $L$ ($X_a := u_a^\top \mathbf{A}, Y_a := u_a^\top \mathbf{B}$, $[X_a, Y_a] = 0$), the exact $(n - 1) + 2(n - 2) = 3n - 5$ square zero-commutator $\NCSoS_2$ identity (plus $(\sqrt{\gamma - \beta_Q})^2$ for $\gamma > \beta_Q$)
\[
n\mu_{\max} I - \mathcal{B}_L \;\equiv\; \sum_{a \neq 0}\frac{\mu_a}{2}(X_a - Y_a)^2 + \sum_{a \notin J_{\max}}\frac{\mu_{\max} - \mu_a}{2}(X_a^2 + Y_a^2) \pmod{\mathcal{I}_{\mathrm{Bell},n}}
\]
proves $\beta_Q \le n\mu_{\max}$ and $\NCSoS = \SoS = 2$ for $\gamma \ge n\mu_{\max}$ (since $\sum_a X_a^2 = \sum_u A_u^2 \equiv nI$ and $\sum_a Y_a^2 \equiv nI$ by orthogonality of $\{u_a\}$, requiring no $[A_u, A_{u'}]$ or $[B_v, B_{v'}]$ commutators). Conversely, setting $\theta := \frac{2\pi m}{2m+1}$ and $|y| := \sum_{i=1}^d y_i$, the $1$-qubit-per-party observables $A_{(k,y)} = B_{(k,y)} := (-1)^{|y|}(\cos(\theta k)\sigma_X + \sin(\theta k)\sigma_Z)$ on $|\Phi^+\rangle = \frac{|00\rangle + |11\rangle}{\sqrt{2}}$ satisfy $\langle\Phi^+|\sigma_X\otimes\sigma_X|\Phi^+\rangle = \langle\Phi^+|\sigma_Z\otimes\sigma_Z|\Phi^+\rangle = 1$ and $\langle\Phi^+|\sigma_X\otimes\sigma_Z|\Phi^+\rangle = 0$, hence $\langle\Phi^+|A_{(k,y)}\otimes B_{(k',y')}|\Phi^+\rangle = (-1)^{|y|+|y'|}\cos(\theta(k-k'))$ and $\langle\mathcal{B}_L\rangle = n\mu_{\max} = \beta_Q$, proving $\NCSoS = \infty$ for all $\gamma < \beta_Q$.

\emph{Classical maximum $\beta_C$, additive gap, and Regime~2 ($\gamma \in [\beta_C, \beta_Q)$):} Partitioning $E(C_{2m+1}\square Q_d)$ into $2m+1$ bipartite hypercubes $Q_d$ (having $\MaxCut(Q_d) = d\cdot 2^{d-1}$) and $2^d$ odd cycles $C_{2m+1}$ (having $\MaxCut(C_{2m+1}) = 2m$) gives $\MaxCut \le (2m+1)d 2^{d-1} + 2m 2^d$, attained by $x_{(k,y)} := (-1)^{k + |y|}$, so $\beta_C = 4\MaxCut = 2^d(2d(2m+1) + 8m)$. Direct subtraction yields
\[
\beta_Q - \beta_C \;=\; 2^d\Bigl[4 - 2(2m+1)\Bigl(1 - \cos\frac{\pi}{2m+1}\Bigr)\Bigr] \;\ge\; 2^d,
\]
with equality $4 - 6(1-\frac{1}{2}) = 1$ at $m=1$ and $> 2\cdot 2^d$ for all $m \ge 2$ since $4(2m+1)\sin^2\frac{\pi}{4m+2} < \frac{\pi^2}{2m+1} < 2$. On $[\beta_C, \beta_Q)$, Lemma~\ref{lem:ncsos-helpers}(1) forces $d_{\SoS}(\gamma) \ge 4$. Conversely, $\beta_C - \mathcal{B}_L = \frac{1}{2}(\mathbf{A} - \mathbf{B})^\top L(\mathbf{A} - \mathbf{B}) + \frac{1}{2}P(\mathbf{A}) + \frac{1}{2}P(\mathbf{B})$, where $\frac{1}{2}(\mathbf{A}-\mathbf{B})^\top L(\mathbf{A}-\mathbf{B}) = \sum_{a=1}^{n-1}\frac{\mu_a}{2}(X_a - Y_a)^2$ contributes $n - 1$ eigenbasis squares and
\[
P(\mathbf{A}) \;:=\; \beta_C - \mathbf{A}^\top L\mathbf{A} \;\equiv\; \sum_{k=0}^{2m}\sum_{\{y,y'\}\in E(Q_d)}(A_{k,y} + A_{k,y'})^2 + 2\sum_{y\in\{0,1\}^d}\Bigl(\sum_{k=0}^{2m}(1 + A_{k,y} A_{k+1,y}) - 2\Bigr).
\]
Applying Lemma~\ref{lem:ncsos-helpers}(2) to each $C_{2m+1}$-fiber expresses $P(\mathbf{A})$ as $2^{d-1}((2d+4)m + d - 2)$ degree-$\le 2$ squares, giving $(n-1) + 2\cdot 2^{d-1}((2d+4)m + d - 2) = 2^d((2d+6)m + d - 1) - 1$ squares for $\beta_C - \mathcal{B}_L$ (plus $+1$ for $\gamma > \beta_C$), proving $d_{\SoS}(\gamma) = 4$ identically on $[\beta_C, \beta_Q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ncsos-phases}(b)]
For $L := L(C_{2m+1} \square K_{2s+1})$ ($n = (2s+1)(2m+1)$), the eigenvalues are $(2 - 2\cos\frac{2\pi j}{2m+1}) + \nu_b$, where $\nu_b$ ranges over the spectrum of $L(K_{2s+1})$ consisting of $0$ (multiplicity~$1$) and $2s+1$ with multiplicity $2s$. Thus $\mu_0 = 0$ (multiplicity~$1$) and $\mu_{\max} = 2s + 3 + 2\cos\frac{\pi}{2m+1}$ on eigenspace $J_{\max}$ of multiplicity $4s$.

\emph{Quantum maximum $\beta_Q$ and Regime~4 ($\gamma \ge \beta_Q$):} The same eigenbasis $\NCSoS_2$ identity uses $(n-1) + 2(n - 4s) = 12sm + 6m - 2s + 2$ squares to prove $\beta_Q \le n\mu_{\max}$ and $\NCSoS = \SoS = 2$ on $\gamma \ge \beta_Q$. Setting $\theta := \frac{2\pi m}{2m+1}$ and $\phi := \frac{2\pi}{2s+1}$ (so $\sum_{a=0}^{2s} e^{i\phi a} = 0$, making $v_{(k,a)} := \cos(\theta k + \phi a)$ and $w_{(k,a)} := \sin(\theta k + \phi a)$ real $\mu_{\max}$-eigenvectors of $L$), the $1$-qubit-per-party observables $A_{(k,a)} = B_{(k,a)} := \cos(\theta k + \phi a)\sigma_X + \sin(\theta k + \phi a)\sigma_Z$ on $|\Phi^+\rangle$ achieve $\langle\mathcal{B}_L\rangle = v^\top L v + w^\top L w = n\mu_{\max} = \beta_Q$, proving $\NCSoS = \infty$ for $\gamma < \beta_Q$.

\emph{Classical maximum $\beta_C$ and Regimes~2 \& 3:} Partitioning edges into $2m+1$ cliques $K_{2s+1}$ ($\MaxCut(K_{2s+1}) = s(s+1)$) and $2s+1$ cycles $C_{2m+1}$ ($\MaxCut(C_{2m+1}) = 2m$) gives $\beta_C = 4s(s+1)(2m+1) + 8(2s+1)m$ (attained by $x_{(k,a)} = (-1)^k$ for $0 \le a \le s$ and $-(-1)^k$ for $s+1 \le a \le 2s$), with gap $\beta_Q - \beta_C = (2m+1) + (2s+1)[4 - 2(2m+1)(1 - \cos\frac{\pi}{2m+1})] \ge 2m + 2s + 2$.
\begin{itemize}
  \item \emph{Regime~2 ($\gamma \in [\beta_C, \beta_C + 2m + 1)$):} Specializing $A_{(k,a)} = B_{(k,a)} := (-1)^k x_a$ ($x \in \{\pm 1\}^{2s+1}$) fixes every cycle fiber at $8m$ and reduces $\gamma - \mathcal{B}_L$ identically to $(\gamma - \beta_C) + (2m+1)((\sum_{a=0}^{2s} x_a)^2 - 1)$. Evaluating the degree-$2s$ knapsack pseudo-expectation $\tilde{\E}_s$ of Grigoriev~\cite{Gri01b} and Laurent~\cite[Theorems~5 and~6]{Lau03} (PSD on degree $\le s$ with $\tilde{\E}_s[(\sum_{a=0}^{2s} x_a)^2] = 0$) gives $\tilde{\E}_s[\gamma - \mathcal{B}_L] = (\gamma - \beta_C) - (2m+1) < 0$, forcing $d_{\SoS}(\gamma) \ge 2s + 2$. Conversely, writing $\gamma - \mathcal{B}_L = (\gamma - \beta_C) + \frac{1}{2}(\mathbf{A}-\mathbf{B})^\top L(\mathbf{A}-\mathbf{B}) + \frac{1}{2}P(\mathbf{A}) + \frac{1}{2}P(\mathbf{B})$ with $P(\mathbf{A}) \equiv \sum_{k=0}^{2m}((\sum_{a=0}^{2s} A_{k,a})^2 - 1) + 2\sum_{a=0}^{2s}(\sum_{k=0}^{2m}(1 + A_{k,a} A_{k+1,a}) - 2)$, every cycle is $\SoS_4$ by Lemma~\ref{lem:ncsos-helpers}(2) ($4 \le 2s+2$) and every odd-clique term $(\sum_{a=0}^{2s} A_{k,a})^2 - 1$ lies in $\SoS_{2s+2}$ on $\{\pm 1\}^{2s+1}$ by Fawzi, Saunderson, and Parrilo~\cite{FSP16} (proving Laurent's Conjecture~4~\cite{Lau03} that every nonnegative quadratic form in $n$ binary variables admits a sum-of-squares certificate of degree at most $2\lceil n/2\rceil$); for instance, at $s=2$ with $e_1 := \sum_{i=1}^5 x_i$, $e_3 := \sum_{i<j<k} x_i x_j x_k$, and leave-one-out elementary symmetric polynomials $e_2^{(-i)} := \sum_{\{j,k\}\subset[5]\setminus\{i\}} x_j x_k$ and $e_3^{(-i)} := \sum_{\{j,k,\ell\}\subset[5]\setminus\{i\}} x_j x_k x_\ell$, explicitly $(\sum_{i=1}^5 x_i)^2 - 1 \equiv \frac{11}{320}\sum_{i=1}^5(2x_i + x_i e_2^{(-i)} - e_3^{(-i)})^2 + \frac{17}{320}(e_3 + 2e_1)^2 \pmod{x_i^2-1}$. Thus exact $d_{\SoS}(\gamma) = 2s + 2$.
  \item \emph{Regime~3 ($\gamma \in [\beta_C + 2m + 1, \beta_Q)$):} Lemma~\ref{lem:ncsos-helpers}(1) gives $d_{\SoS}(\gamma) \ge 4$. Conversely, at $\gamma = \beta_C + 2m + 1$, the $-1$ cancels on all $2m+1$ cliques, leaving $P_+(\mathbf{A}) \equiv \sum_{k=0}^{2m}(\sum_{a=0}^{2s} A_{k,a})^2 + 2\sum_{a=0}^{2s}(\sum_{k=0}^{2m}(1 + A_{k,a} A_{k+1,a}) - 2)$, which Lemma~\ref{lem:ncsos-helpers}(2) writes as $(4s+4)m - 2s$ squares; combined with the $n - 1$ eigenbasis squares of $\frac{1}{2}(\mathbf{A}-\mathbf{B})^\top L(\mathbf{A}-\mathbf{B})$, this gives a $((12s+10)m - 2s)$-square $\SoS_4$ certificate and exact $d_{\SoS}(\gamma) = 4$. \qedhere
\end{itemize}
\end{proof}

\section{Extended Scalar and Matrix Positivstellensatz Separations}\label{sec:ext-positivstellensatz}

Here we present further degree lower bounds and exact degree laws for polynomial and matrix positivity certificates, expanding Section~\ref{sec:matrix-putinar} with four companion theorems: a curved non-polyhedral Archimedean LICQ Euclidean-lens separation, Putinar impossibility on a compact domain with a non-Archimedean quadratic module, exact weighted-variance simplex P\'olya and dual-polytope cross-polytope Krivine degree laws, and linear-degree $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen bounds on $M$-fold products of three additional control and quantum-information spectrahedra. On any basic closed semialgebraic set $K = \{g_1 \ge 0,\dots,g_q \ge 0\}$ with possibly nonlinear generators $g_i$, Krivine--Handelman's degree-$D$ cone is graded by polynomial degree: $K_D(K) := \{\sum c_\alpha \prod_{i=1}^q g_i^{\alpha_i} : c_\alpha \ge 0,\ \deg(\prod g_i^{\alpha_i}) \le D\}$.

\subsection{Curved Non-Polyhedral Archimedean LICQ Euclidean-Lens Separation}\label{subsec:euclidean-lens}

Taveira Blomenhofer et al.~\cite[Remark~2.13]{TB26} record a conjecture of Baldi and Ko\v{c}vara that $g_1 g_2 + \varepsilon$ needs Putinar degree of order $\varepsilon^{-1/4}$ for any two polynomials $g_1, g_2$ that intersect transversally and generate an Archimedean quadratic module. Theorem~\ref{thm:euclidean-lens} confirms a curved case. For $n \ge 2$ define the \emph{$n$-dimensional Euclidean lens} (intersection of two unit balls centered at $\pm\frac{1}{2}e_1$):
\[
\mathcal{L}_n \;:=\; \Bigl\{x \in \R^n \;:\; g_1(x) := 1 - \bigl(x_1 - \tfrac{1}{2}\bigr)^2 - \sum_{i=2}^n x_i^2 \ge 0,\;\; g_2(x) := 1 - \bigl(x_1 + \tfrac{1}{2}\bigr)^2 - \sum_{i=2}^n x_i^2 \ge 0\Bigr\}.
\]

\begin{theorem}[Curved Non-Polyhedral Archimedean LICQ Lens Separation]\label{thm:euclidean-lens}
For every integer $n \ge 2$, $M(\mathcal{L}_n)$ is explicitly Archimedean at degree~$2$ ($\frac{3}{4} - \|x\|_2^2 = \frac{1}{2}(g_1 + g_2) \in M_2(\mathcal{L}_n)$) and satisfies LICQ at every boundary point. For $f_\varepsilon(x) := g_1(x)g_2(x) + \varepsilon$:
\begin{enumerate}
  \item[\textup{(1)}] $D_{\mathrm{Kriv}}(f_\varepsilon;\mathcal{L}_n) = D_{\mathrm{Schm}}(f_\varepsilon;\mathcal{L}_n) = D_{\mathrm{Sten}}(f_\varepsilon;\mathcal{L}_n) = 4$ for every $\varepsilon \ge 0$;
  \item[\textup{(2)}] $D_{\mathrm{Put}}(g_1 g_2;\mathcal{L}_n) = \infty$, and $D_{\mathrm{Put}}(g_1 g_2 + \varepsilon;\mathcal{L}_n) > \frac{1}{17\varepsilon^{1/4}}$ for every $\varepsilon \in (0, 1]$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Directly $\frac{1}{2}(g_1 + g_2) = \frac{3}{4} - \|x\|_2^2 \in M_2(\mathcal{L}_n)$. Writing $x' := (x_2,\dots,x_n)$, on the ridge $\{g_1 = g_2 = 0\} = \{x_1 = 0,\ \|x'\|_2^2 = \frac{3}{4}\}$, $\nabla g_1(x) = (1, -2x')$ and $\nabla g_2(x) = (-1, -2x')$ are linearly independent (and $\|\nabla g_j\| = 2 > 0$ where only one $g_j$ vanishes). Since $f_\varepsilon = \varepsilon + g_1 g_2 \in K_4(\mathcal{L}_n) \subseteq T_4(\mathcal{L}_n)$ and $\deg(f_\varepsilon(1 + t_1)) \ge \deg(f_\varepsilon) = 4$ (as $1 + t_1 \ge 1$ on $\mathcal{L}_n$), $D_{\mathrm{Kriv}} = D_{\mathrm{Schm}} = D_{\mathrm{Sten}} = 4$.

(2) Restrict to $x_3 = \dots = x_n = 0$ ($x := x_1, y := x_2$), so $g_1 g_2 + \varepsilon = \sigma_0 + \sigma_1 g_1 + \sigma_2 g_2$ with $g_1 = \frac{3}{4} + x - x^2 - y^2$, $g_2 = \frac{3}{4} - x - x^2 - y^2$, $\sigma_0 \in \Sigma_D[x,y]$, $\sigma_1,\sigma_2 \in \Sigma_{D-2}[x,y]$. At $\varepsilon = 0$: on the arc $\Gamma_1 := \{g_1 = 0,\, x \le 0\}$ ($g_2 = -2x \ge 0$), $\sigma_0 = \sigma_2 = 0$; reducing any polynomial $q$ whose square appears in $\sigma_0$ or $\sigma_2$ modulo $g_1$ to $a(x) + y b(x)$ gives $a(x)^2 - (1 - (x-\frac{1}{2})^2)b(x)^2 \equiv 0$, forcing $a \equiv b \equiv 0$ since $1 - (x-\frac{1}{2})^2$ is squarefree, hence $g_1^2 \mid \sigma_0, \sigma_2$. Symmetrically $g_2^2 \mid \sigma_0, \sigma_1$ (and since $g_1, g_2$ are coprime, $g_1^2 g_2^2 \mid \sigma_0$). At the ridge point $p_0 := (0, \frac{\sqrt{3}}{2})$, every RHS term vanishes to order $\ge 3$ while $g_1 g_2$ vanishes to order~$2$, proving $D_{\mathrm{Put}}(g_1 g_2; \mathcal{L}_n) = \infty$.

For $\varepsilon \in (0, 1]$, put $r := \lfloor D/2\rfloor \ge 2$ (since $D \ge \deg(g_1 g_2) = 4$). Averaging over the Klein four-group $(x,y) \mapsto (\pm x, \pm y)$ makes $\sigma_0$ even in both $x$ and $y$, $\sigma_1$ even in $y$, and $\sigma_2(x,y) = \sigma_1(-x,y)$. As in Section~\ref{subsec:simplex-putinar}, write $\sigma_0 = \sum q_\ell^2$ ($\deg q_\ell \le r$) and $\sigma_1 = \sum s_\ell^2$ ($\deg s_\ell \le r-1$) with vector polynomials $\mathbf{q} := (q_\ell)_\ell$, $\mathbf{s} := (s_\ell)_\ell$, and let $\mathbf{u}$ denote an arbitrary unit vector of matching dimension. Set tangent derivatives $D_1 := \partial_x + \frac{1}{\sqrt{3}}\partial_y$ ($D_1 g_1(p_0) = 0, D_1 g_2(p_0) = -2$) and $D_2 := -\partial_x + \frac{1}{\sqrt{3}}\partial_y$ ($D_2 g_2(p_0) = 0, D_2 g_1(p_0) = -2$), so $D_1 D_2 = \frac{1}{3}\partial_{yy} - \partial_{xx}$ and $D_1 D_2 g_1(p_0) = \frac{4}{3}$. Applying $D_1 D_2$ at $p_0$ gives
\[
4 \;=\; D_1 D_2\sigma_0(p_0) - 4(D_1\sigma_1)(p_0) + \frac{8}{3}\sigma_1(p_0).
\]
Recall $T_m(z) < \cosh(1) < 2$ for $0 \le m \le r$ and $1 \le z \le z_0 := 1 + \frac{1}{2r^2}$~\cite{Riv90}.
\begin{itemize}
  \item \emph{Arc $\Gamma_1$ for $\sigma_0$:} Parameterize $\Gamma_1$ by $\gamma(\theta) := (\frac{1}{2} - \cos\theta, \sin\theta)$, $\theta \in [-\frac{\pi}{3}, \frac{\pi}{3}]$ ($\gamma(\frac{\pi}{3}) = p_0$, $\gamma'(\frac{\pi}{3}) = \frac{\sqrt{3}}{2}(1, \frac{1}{\sqrt{3}})$, $\gamma''(\frac{\pi}{3}) = (\frac{1}{2}, -\frac{\sqrt{3}}{2})$). For any unit $\mathbf{u}$, split $T(\theta) := \langle\mathbf{u},\mathbf{q}(\gamma(\theta))\rangle = A(\cos\theta) + \sin\theta\,B(\cos\theta)$ ($\deg A \le r, \deg B \le r-1$). On $s = \cos\theta \in [\frac{1}{2}, \frac{3}{4}]$ ($|\sin\theta| = \sqrt{1-s^2} > \frac{1}{2}$), $|A(s)| \le \sqrt{\varepsilon}$ and $|B(s)| \le 2\sqrt{\varepsilon}$; Markov on $[\frac{1}{2}, \frac{3}{4}]$~\cite{Mar89} gives $|T'(\frac{\pi}{3})| \le 21 r^2\sqrt{\varepsilon}$ and $|T''(\frac{\pi}{3})| \le 140 r^4\sqrt{\varepsilon}$ ($r \ge 2$). Using $\gamma'(\frac{\pi}{3}) = \frac{\sqrt{3}}{2}D_1$ and $\gamma''(\frac{\pi}{3}) = -\frac{1}{2}D_1 - D_2$ (and symmetrically on $\Gamma_2$) yields $\|D_1\mathbf{q}(p_0)\|_2, \|D_2\mathbf{q}(p_0)\|_2 \le 25 r^2\sqrt{\varepsilon}$ and $\|D_1^2\mathbf{q}(p_0)\|_2, \|D_2^2\mathbf{q}(p_0)\|_2 \le 204 r^4\sqrt{\varepsilon}$.
  \item \emph{Vertical axis $x = 0$:} On $y = \frac{\sqrt{3}}{2} - u$ ($u \in [0, \frac{1}{2}]$), $g_1 = g_2 = u(\sqrt{3}-u) < 2u$, so $h(u) := \langle\mathbf{u}, \mathbf{q}(0, \frac{\sqrt{3}}{2}-u)\rangle$ obeys $|h(u)| \le 2u + \sqrt{\varepsilon}$. Applying Chebyshev extrapolation from $[\frac{1}{16r^2}, \frac{1}{2}]$ and Markov to $w(u) := (h(u) - h(0))/u$ gives $\|\partial_{yy}\mathbf{q}(p_0)\|_2 \le 32 r^2 + 512 r^4\sqrt{\varepsilon}$. By $D_1 D_2 = \frac{2}{3}\partial_{yy} - \frac{1}{2}(D_1^2 + D_2^2)$, $\|D_1 D_2\mathbf{q}(p_0)\|_2 \le 22 r^2 + 546 r^4\sqrt{\varepsilon}$, yielding $|D_1 D_2\sigma_0(p_0)| \le 44 r^2\sqrt{\varepsilon} + 2342 r^4\varepsilon$.
  \item \emph{Level circles $g_2 = c$ for $\sigma_1$:} Applying $D_2$ at $p_0$ gives $0 = D_2\sigma_0(p_0) - 2\sigma_1(p_0) \implies \sigma_1(p_0) \le 25 r^2\varepsilon \implies \sqrt{\sigma_1(p_0)} \le 5r\sqrt{\varepsilon}$ and $\frac{8}{3}\sigma_1(p_0) \le 67 r^2\sqrt{\varepsilon}$ (using $\varepsilon \le \sqrt{\varepsilon}$ on $(0,1]$). For any $c \in [0, \frac{1}{2}]$, parameterize $g_2 = c$ by $(-\frac{1}{2} + R_c\cos\phi, R_c\sin\phi)$ ($R_c := \sqrt{1-c}$, $s_*(c) := \frac{R_c}{2}$), where $g_1 = 2R_c(\cos\phi - s_*(c))$ (so on $\cos\phi \ge s_*(c) + \frac{1}{32r^2}$, $g_1 \ge \frac{1}{16\sqrt{2}\,r^2}$ and hence $\sigma_1 \le c + 16\sqrt{2}\,r^2\varepsilon$). Splitting $\langle\mathbf{u},\mathbf{s}\rangle = A_c(\cos\phi) + \sin\phi\,B_c(\cos\phi)$ and extrapolating from $[s_*(c) + \frac{1}{32r^2}, \frac{3}{4}]$ (length $\ge \frac{31}{128}$, argument $z \le 1 + \frac{8}{31r^2} < z_0$) to $s_*(c)$ yields $|\langle\mathbf{u},\mathbf{s}(\gamma(\pm\theta))\rangle| \le 6(\sqrt{c} + 5r\sqrt{\varepsilon})$ at $2\cos\theta - 1 = c$. Next, split $\langle\mathbf{u},\mathbf{s}(\gamma(\theta))\rangle = \widetilde{A}(s) + \sqrt{1-s^2}\,\widetilde{B}(s)$ on $s = \cos\theta \in [\frac{1}{2}, \frac{3}{4}]$; by $y$-evenness of $\sigma_1$, $\sigma_1(\gamma(-\frac{\pi}{3})) = \sigma_1(p_0)$, so $|\widetilde{A}(\frac{1}{2})| \le 5r\sqrt{\varepsilon}$ and $|\widetilde{B}(\frac{1}{2})| < 6r\sqrt{\varepsilon}$. Substituting $s = \frac{1+t^2}{2}$ ($t \in [-\frac{1}{\sqrt{2}}, \frac{1}{\sqrt{2}}]$) and applying Bernstein's self-bootstrapping argument (as in Section~\ref{subsec:simplex-putinar})~\cite{Ber12} to the odd quotients $H_A(t) := (\widetilde{A}(\frac{1+t^2}{2}) - \widetilde{A}(\frac{1}{2}))/t$ and $H_B(t)$ (with $a := \frac{1}{\sqrt{2}}$, $M_A := \|H_A\|_{[-a,a]}$, and $M_B := \|H_B\|_{[-a,a]}$) yields $M_A \le 6 + 280 r^2\sqrt{\varepsilon}$ and $M_B \le 12 + 528 r^2\sqrt{\varepsilon}$, whence (using $\widetilde{A}'(\frac{1}{2}) = 2H_A'(0)$ and $\widetilde{B}'(\frac{1}{2}) = 2H_B'(0)$) $|\widetilde{A}'(\frac{1}{2})| < 36r + 1680 r^3\sqrt{\varepsilon}$ and $|\widetilde{B}'(\frac{1}{2})| < 72r + 3168 r^3\sqrt{\varepsilon}$, hence via $D_1\langle\mathbf{u},\mathbf{s}\rangle(p_0) = -\widetilde{A}'(\frac{1}{2}) + \frac{1}{\sqrt{3}}\widetilde{B}(\frac{1}{2}) - \frac{\sqrt{3}}{2}\widetilde{B}'(\frac{1}{2})$, $\|D_1\mathbf{s}(p_0)\|_2 \le 100r + 4428 r^3\sqrt{\varepsilon}$ and $|4(D_1\sigma_1)(p_0)| \le 4000 r^2\sqrt{\varepsilon} + 177120 r^4\varepsilon$.
\end{itemize}
Summing gives $4 \le 4111 r^2\sqrt{\varepsilon} + 179462 r^4\varepsilon$, i.e., $1 \le 1028 \tau + 44866 \tau^2$ for $\tau := r^2\sqrt{\varepsilon}$. At $\tau = \frac{1}{1100}$, the RHS is $< 0.9717 < 1$, forcing $r^2\sqrt{\varepsilon} > \frac{1}{1100}$ and $D \ge 2r > \frac{2}{\sqrt{1100}\,\varepsilon^{1/4}} > \frac{1}{17\varepsilon^{1/4}}$.
\end{proof}

\subsection{Compact Non-Archimedean Putinar Impossibility on \texorpdfstring{$K_{\mathrm{PD}}^{(2m)}$}{K\_PD\^(2m)}}\label{subsec:nonarch-kpd}

For $m \ge 1$, define the $m$-fold product $K_{\mathrm{PD}}^{(2m)} := \{(\mathbf{x},\mathbf{y}) \in \R^{2m} : x_r - \frac{1}{2} \ge 0,\ y_r - \frac{1}{2} \ge 0,\ 1 - x_r y_r \ge 0\ \forall r \in [m]\} \subseteq [\frac{1}{2}, 2]^{2m}$. That $M(K_{\mathrm{PD}}^{(2)})$ is not Archimedean despite compactness is the classical example of Jacobi and Prestel (see Prestel and Delzell~\cite{PD01}); we record here the exact certificate degrees of the explicit linear family $p_{m,\varepsilon}$ on the product domain $K_{\mathrm{PD}}^{(2m)}$.

\begin{theorem}[Compact Non-Archimedean Separation]\label{thm:nonarch-kpd}
For every $m \ge 1$ and $\varepsilon \ge 0$, $p_{m,\varepsilon}(\mathbf{x},\mathbf{y}) := \frac{5m}{2} + \varepsilon - \sum_{r=1}^m(x_r + y_r)$ is nonnegative on $K_{\mathrm{PD}}^{(2m)}$ with $D_{\mathrm{Kriv}}(p_{m,\varepsilon}) = D_{\mathrm{Schm}}(p_{m,\varepsilon}) = D_{\mathrm{Sten}}(p_{m,\varepsilon}) = 2$, whereas $N - \sum_{r=1}^m(x_r + y_r) \notin \bigcup_{D\ge 0} M_D(K_{\mathrm{PD}}^{(2m)})$ for every $N \in \R$ (in particular $D_{\mathrm{Put}}(p_{m,\varepsilon}) = \infty$).
\end{theorem}

\begin{proof}
Directly $p_{m,\varepsilon} = \varepsilon + \sum_{r=1}^m [2(x_r - \frac{1}{2})(y_r - \frac{1}{2}) + 2(1 - x_r y_r)] \in K_2(K_{\mathrm{PD}}^{(2m)}) \subseteq T_2(K_{\mathrm{PD}}^{(2m)})$; degree~$1$ fails in $D_{\mathrm{Sten}}$ since $p_{m,\varepsilon}(1+t_1) = t_2 \in T_1$ forces $\deg t_1 = 0$ ($t_1 \ge 0$), while every $T_1$ element has nonnegative linear coefficients on $x_r, y_r$. Conversely, if $N - \sum(x_r + y_r) = s_0 + \sum_{r=1}^m [s_{1,r}(x_r - \frac{1}{2}) + s_{2,r}(y_r - \frac{1}{2}) + s_{3,r}(1 - x_r y_r)]$ with $s_0, s_{j,r} \in \Sigma[\mathbf{x},\mathbf{y}]$, let $D := \max(\deg s_0,\, \max_r(\deg s_{1,r}+1),\, \max_r(\deg s_{2,r}+1),\, \max_r(\deg s_{3,r}+2))$ (note every nonzero $s \in \Sigma$ has even degree and its top homogeneous part $\tilde{s}$ is a sum of squares). If $D \le 1$, the $x_1$-coefficient on the RHS is $\ge 0 \neq -1$. If $D = 2k+1 \ge 3$ is odd, the degree-$D$ homogeneous part $0 = \sum_r(\tilde{s}_{1,r} x_r + \tilde{s}_{2,r} y_r)$ vanishes on the open orthant $\{x_r > 0, y_r > 0\}$, forcing $\tilde{s}_{1,r} \equiv \tilde{s}_{2,r} \equiv 0$. If $D = 2k \ge 2$ is even, the degree-$D$ homogeneous part $0 = \tilde{s}_0 + \sum_r \tilde{s}_{3,r}(-x_r y_r)$ vanishes on $\{x_r < 0, y_r > 0\}$ (where $-x_r y_r > 0$), forcing $\tilde{s}_0 \equiv \tilde{s}_{3,r} \equiv 0$, contradicting the definition of $D$.
\end{proof}

\subsection{Exact Weighted-Variance Simplex P\'olya Law and Dual-Polytope Krivine Law}\label{subsec:polya-krivine}

On the homogeneous simplex $\Delta_n^{\mathrm{hom}} := \{x \in \R_{\ge 0}^n : S(x) := \sum_{i=1}^n x_i = 1\}$ ($n \ge 2$), the P\'olya degree~\cite{PR01,dKL10} of a homogeneous degree-$2$ form $Q$ is the least $D \ge 2$ such that $S^{D-2} Q$ has all nonnegative coefficients, denoted $D_{\mathrm{Pol}}(Q)$. For an interior probability vector $\mathbf{p} \in (\Delta_n^{\mathrm{hom}})^\circ$ ($p_i > 0, \sum p_i = 1$), put $W(\mathbf{p}) := \sum_{i=1}^n \frac{1}{p_i} \ge n^2$ and $Q_{\mathbf{p},\varepsilon}(x) := \sum_{i=1}^n \frac{x_i^2}{p_i} - (1-\varepsilon)S(x)^2 = \sum_{i=1}^n p_i(\frac{x_i}{p_i} - S(x))^2 + \varepsilon S(x)^2$ (so $D_{\SoS}(Q_{\mathbf{p},\varepsilon}) = D_{\mathrm{Put}}(Q_{\mathbf{p},\varepsilon}) = 2$).

Separately, on the $n$-dimensional cross-polytope $C_n^\diamond := \{x \in \R^n : g_{\mathbf{s}}(x) := 1 - \sum_{i=1}^n s_i x_i \ge 0\ \forall \mathbf{s}\in\{\pm 1\}^n\}$ and its dual hypercube $[-1,1]^n := \{1 \pm x_i \ge 0\}$, set $\kappa(A,\varepsilon) := 2$ if $\varepsilon \ge A$, and $\kappa(A,\varepsilon) := 2\lceil\frac{A}{2\varepsilon} - \frac{1}{2}\rceil + 1$ if $0 < \varepsilon < A$.

\begin{theorem}[Exact Weighted-Variance P\'olya Law and Dual-Polytope Krivine Law]\label{thm:polya-krivine}
For every integer $n \ge 2$ and $\varepsilon > 0$:
\begin{enumerate}
  \item[\textup{(1)}] \emph{Exact weighted-variance simplex P\'olya degree:} For every $\mathbf{p} \in (\Delta_n^{\mathrm{hom}})^\circ$, putting $\alpha_i^*(D) := p_i(D - \frac{n}{2}) + \frac{1}{2}$, $D_{\mathrm{Pol}}(Q_{\mathbf{p},\varepsilon})$ is the minimum integer $D \ge 2$ obeying
  \[
  \varepsilon D(D-1) \;\ge\; (n-1)D + \frac{W(\mathbf{p}) - n^2}{4} - \min_{\boldsymbol{\alpha}\in\Z_{\ge 0}^n,\, |\boldsymbol{\alpha}|=D}\sum_{i=1}^n\frac{(\alpha_i - \alpha_i^*(D))^2}{p_i}.
  \]
  In particular, for $\varepsilon \in (0, 1)$, $D_{\mathrm{Pol}}(Q_{\mathbf{p},\varepsilon}) \ge n+1$, $\varepsilon D(D-1) \ge (n-1)D - \frac{n^2}{4}$ at $D = D_{\mathrm{Pol}}$, and $\varepsilon(D-1)(D-2) < (n-1)(D-1) + \frac{W(\mathbf{p})-n^2}{4}$.
  \item[\textup{(2)}] \emph{Exact $\ell_\infty$-vs.-$\ell_1$ dual-polytope Krivine law:} For every $\mathbf{a} \in \R_{\ge 0}^n \setminus \{\mathbf{0}\}$ and $F_{\mathbf{a},\varepsilon}(x) := \sum_{i=1}^n a_i x_i^2 + \varepsilon$ ($D_{\SoS} = D_{\mathrm{Put}} = 2$),
  \[
  D_{\mathrm{Kriv}}(F_{\mathbf{a},\varepsilon};\, C_n^\diamond) \;=\; \kappa(\|\mathbf{a}\|_\infty, \varepsilon) \qquad\text{versus}\qquad D_{\mathrm{Kriv}}(F_{\mathbf{a},\varepsilon};\, [-1,1]^n) \;=\; \kappa(\|\mathbf{a}\|_1, \varepsilon).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The coefficient of $x^{\boldsymbol{\alpha}}$ ($|\boldsymbol{\alpha}|=D$) in $S^{D-2}Q_{\mathbf{p},\varepsilon}$ is $\frac{1}{D(D-1)}\binom{D}{\boldsymbol{\alpha}}[\sum_i \frac{\alpha_i(\alpha_i-1)}{p_i} - (1-\varepsilon)D(D-1)]$. Completing the square via $\alpha_i(\alpha_i-1) = (\alpha_i - \frac{1}{2})^2 - \frac{1}{4}$ around $\alpha_i^*(D) = p_i(D - \frac{n}{2}) + \frac{1}{2}$ (which obeys $\sum \alpha_i^* = D$) gives $\sum_i \frac{(\alpha_i - 1/2)^2}{p_i} = \sum_i \frac{(\alpha_i - \alpha_i^*)^2}{p_i} + (D - \frac{n}{2})^2$, and $D(D-1) - (D - \frac{n}{2})^2 = (n-1)D - \frac{n^2}{4}$, proving the exact formula. For $\varepsilon \in (0,1)$ and $2 \le D \le n$, any $\boldsymbol{\alpha} \in \{0,1\}^n$ with $|\boldsymbol{\alpha}| = D$ gives $\sum \frac{\alpha_i(\alpha_i-1)}{p_i} = 0$, forcing $D_{\mathrm{Pol}} \ge n+1$. For $D \ge n+1$, $\alpha_i^*(D) > \frac{1}{2} > 0$; writing $\alpha_i^* = \lfloor \alpha_i^*\rfloor + f_i$ and applying systematic randomized rounding ($\alpha_i := \lfloor\alpha_i^*\rfloor + \lfloor F_i + U\rfloor - \lfloor F_{i-1} + U\rfloor$ for $U \sim \Unif[0,1)$, $F_k := \sum_{j=1}^k f_j$) yields $|\boldsymbol{\alpha}| = D$ deterministically with $\E[\sum \frac{(\alpha_i - \alpha_i^*)^2}{p_i}] = \sum \frac{f_i(1-f_i)}{p_i} \le \frac{W(\mathbf{p})}{4}$, proving the lower bound, while $\sum \frac{(\alpha_i - \alpha_i^*)^2}{p_i} \ge 0$ yields the upper bound at $D-1$.

(2) In 1D on $[-1,1]$, writing $u := \frac{1+t}{2}, v := \frac{1-t}{2}$ ($u+v=1, t=u-v$), homogenizing via $(u+v)$ expands any $K_D([-1,1])$ certificate uniquely in the degree-$D$ Bernstein basis $\{u^k v^{D-k}\}_{k=0}^D$; the coefficient of $\binom{D}{k} u^k v^{D-k}$ in $(u+v)^{D-2}(At^2 + \varepsilon)$ is $\frac{1}{D(D-1)}[A((D-2k)^2 - D) + \varepsilon D(D-1)]$, minimized at $k = \lfloor D/2\rfloor$: even $D \ge 2$ requires $\varepsilon(D-1) \ge A$, while odd $D \ge 3$ requires $\varepsilon D \ge A$; since any passing even $D \ge 4$ implies the smaller odd degree $D - 1 \ge 3$ already passes, the exact minimum is $\kappa(A,\varepsilon)$. On $C_n^\diamond$ (WLOG $a_1 = \|\mathbf{a}\|_\infty \ge \dots \ge a_n \ge 0$, $a_{n+1} := 0$): restricting to $x = t e_1$ gives $a_1 t^2 + \varepsilon \in K_D([-1,1]) \implies D \ge \kappa(\|\mathbf{a}\|_\infty, \varepsilon)$; conversely, averaging $g_{\mathbf{s}}$ over trailing signs gives $1 \pm \sum_{j=1}^k s_j x_j \in K_1(C_n^\diamond)$, and telescoping $F_{\mathbf{a},\varepsilon}(x) = \sum_{k=1}^n \frac{a_k - a_{k+1}}{a_1}\E_{s_1,\dots,s_k\in\{\pm 1\}}[a_1(\sum_{j=1}^k s_j x_j)^2 + \varepsilon]$ lands in $K_{\kappa(a_1,\varepsilon)}(C_n^\diamond)$. On $[-1,1]^n$: restricting to $x = (t,\dots,t)$ gives $D \ge \kappa(\|\mathbf{a}\|_1, \varepsilon)$, while $F_{\mathbf{a},\varepsilon}(x) = \sum_{i=1}^n \frac{a_i}{\|\mathbf{a}\|_1}(\|\mathbf{a}\|_1 x_i^2 + \varepsilon) \in K_{\kappa(\|\mathbf{a}\|_1,\varepsilon)}([-1,1]^n)$.
\end{proof}

\subsection{Three Additional Matrix-Putinar and Full Matrix-Schm\"udgen Spectrahedra}\label{subsec:ext-matrix-putinar}

Applying Lemma~\ref{lem:spectrahedral-pullback} (Section~\ref{subsec:matrix-putinar-proof}) extends Theorem~\ref{thm:matrix-putinar}(b) immediately to three further canonical compact spectrahedra:
\begin{enumerate}
  \item \emph{Stein--Lyapunov stability $\mathcal{S}_{\mathrm{Lyap}}(A)$} ($d \ge 2$, Schur-stable $\rho(A) < 1$, fixed orthonormal $v_+ \perp v_- \in \R^d$~\cite{HJ91}): $\{P \in \Sym_d(\R) : P \succeq 0,\ P - A^\top PA \succeq 0,\ \Tr(P - A^\top PA) = 1\}$ with readout $t_{\mathrm{Lyap}}(P) := \Tr((v_+ v_+^\top - v_- v_-^\top)(P - A^\top PA))$.
  \item \emph{Quantum-Gaussian Heisenberg covariance $\mathcal{G}_{\mathrm{Heis},d}(E_0)$} ($d \ge 1$, $E_0 > 0$, $\Omega_d := \bigl(\begin{smallmatrix} 0 & I_d \\ -I_d & 0 \end{smallmatrix}\bigr)$~\cite{Sim94,Hol11}): $V \in \Sym_{2d}(\R)$ obeying $\Tr(V) = 2d + 2E_0$ and $G_{\mathrm{Heis}}(V) := \bigl(\begin{smallmatrix} V & -\Omega_d \\ \Omega_d & V \end{smallmatrix}\bigr) \succeq 0$, with readout $t_{\mathrm{Heis}}(V) := \frac{V_{1,1} - V_{d+1,d+1}}{2\sqrt{E_0(E_0+2)}}$.
  \item \emph{Schur--Carath\'eodory--Fej\'er analytic contraction $\mathcal{S}_{\mathrm{Schur},d}$} ($d \ge 1$~\cite{AM02}): $\{c = (c_0,\dots,c_{d-1}) \in \R^d : G_{\mathrm{Schur}}(c) := \bigl(\begin{smallmatrix} I_d & T_L(c) \\ T_L(c)^\top & I_d \end{smallmatrix}\bigr) \succeq 0\}$ ($T_L(c)_{i,j} = c_{i-j}$ for $i \ge j$, else $0$) with readout $t_{\mathrm{Schur}}(c) := c_0$.
\end{enumerate}

\begin{theorem}[Matrix-Putinar and Full Matrix-Schm\"udgen Bounds on Stein--Lyapunov, Heisenberg, and Schur Spectrahedra]\label{thm:ext-matrix-putinar}
For $\mathcal{X} \in \{\mathcal{S}_{\mathrm{Lyap}}(A),\; \mathcal{G}_{\mathrm{Heis},d}(E_0),\; \mathcal{S}_{\mathrm{Schur},d}\}$, any connected simple $3$-regular $\eta$-edge-expander $G_{\mathrm{exp}} = (V,E)$ ($n = |V| \ge 4$ even, $\frac{\eta}{3}n > 4$, $M = \frac{3}{2}n$) with odd charge $\sigma$, any $m \ge 1$, $\{A_v\} \subset \Sym_m(\R)_{++}$ ($\lambda_{\min}(A_v) \ge \lambda_0 > 0$), and $\varepsilon > 0$, $F_A(\mathbf{X}) := \sum_{v\in V}(1 - (-1)^{\sigma(v)}\prod_{e\ni v} t_{\mathcal{X}}(X_e)) A_v$ satisfies $F_A(\mathbf{X}) \succeq 2\lambda_0 I_m$ on $\mathcal{X}^M$, admits no degree-$2R$ $m \times m$ Matrix-Putinar certificate of $F_A \succeq \varepsilon I_m$ for $1 \le R < \frac{\eta}{6}n = \frac{\eta}{9}M$, and admits no degree-$2R$ Full Matrix-Schm\"udgen certificate for $1 \le R < \frac{\eta}{12}n = \frac{\eta}{18}M$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:spectrahedral-pullback}, we verify compactness, $t_{\mathcal{X}}(\mathcal{X}) \subseteq [-1,1]$, and feasible endpoints $X^\pm \in \mathcal{X}$ with $t_{\mathcal{X}}(X^\pm) = \pm 1$ (note affine equality constraints $\Tr(\cdot) = c$ are preserved identically by the affine pullback $\Phi(X_e) = \frac{1+z_e}{2}X^+ + \frac{1-z_e}{2}X^-$):
\begin{enumerate}
  \item \emph{$\mathcal{S}_{\mathrm{Lyap}}(A)$:} With $Q := P - A^\top PA \succeq 0$ and $\Tr(Q) = 1$, $\rho(A) < 1$ gives $P = \sum_{k=0}^\infty (A^\top)^k Q A^k$ with $\|P\|_2 \le \sum_{k=0}^\infty \|A^k\|_2^2 < \infty$ (compact), and $0 \le v_+^\top Q v_+ + v_-^\top Q v_- \le \Tr(Q) = 1 \implies t_{\mathrm{Lyap}}(P) \in [-1,1]$, attained at $P^\pm := \sum_{k=0}^\infty (A^\top)^k (v_\pm v_\pm^\top) A^k$.
  \item \emph{$\mathcal{G}_{\mathrm{Heis},d}(E_0)$:} $G_{\mathrm{Heis}}(V) \succeq 0 \implies V \succeq 0$ and $\Tr(V) = 2d+2E_0$ (compact). For each mode $j \in [d]$, the $2 \times 2$ principal submatrix on $(j, 3d+j)$ is $\bigl(\begin{smallmatrix} V_{j,j} & -1 \\ -1 & V_{d+j,d+j} \end{smallmatrix}\bigr) \succeq 0$, forcing $V_{j,j} V_{d+j,d+j} \ge 1$ and $V_{j,j} + V_{d+j,d+j} \ge 2$. Thus $V_{1,1} + V_{d+1,d+1} \le 2 + 2E_0$ and $(V_{1,1} - V_{d+1,d+1})^2 \le (2+2E_0)^2 - 4 = 4E_0(E_0+2)$, so $t_{\mathrm{Heis}}(V) \in [-1,1]$. Setting $\alpha := 1 + E_0 + \sqrt{E_0(E_0+2)}$ ($\alpha + \alpha^{-1} = 2+2E_0$, $\alpha - \alpha^{-1} = 2\sqrt{E_0(E_0+2)}$), the squeezed-vacuum states $V^+ := \operatorname{diag}(\alpha,1,\dots,1;\alpha^{-1},1,\dots,1)$ and $V^- := \operatorname{diag}(\alpha^{-1},1,\dots,1;\alpha,1,\dots,1)$ are feasible with $t_{\mathrm{Heis}}(V^\pm) = \pm 1$.
  \item \emph{$\mathcal{S}_{\mathrm{Schur},d}$:} By Schur complement, $I_d - T_L(c)^\top T_L(c) \succeq 0$, whose $(1,1)$ entry gives $\|c\|_2^2 \le 1$ (compact), so $t_{\mathrm{Schur}}(c) = c_0 \in [-1,1]$, attained at $c^\pm := (\pm 1, 0, \dots, 0)$ ($T_L(c^\pm) = \pm I_d$). \qedhere
\end{enumerate}
\end{proof}

\section{Memory Lower Bounds for Graph-Test and Semiring Proof Lines}\label{sec:ext-frege}

Here each proof line in memory tests a property of a graph whose edges depend on the input variables, and we prove space--download and decision-DAG depth lower bounds independent of the number of edges. Throughout this section, $N := |V|$ counts the vertices of the base expander graph. Complementing Theorem~\ref{thm:frege-space}, we treat six families of unbounded-edge ($m = \infty$) graph-structure and semiring gates. Fix vertex count $d \ge 2$, junta width $w \ge 1$, Betti cap $c \ge 1$, degree modulus $q \ge 2$, finite absorptive semiring $(\mathbb{S},\oplus,\otimes,\bar{0},\bar{1})$ ($a \oplus \bar{1} = \bar{1}$, $|\mathbb{S}| \ge 2$), finite group $G$ ($|G| \ge 2$), and let $B_d := |\Part([d])|$ denote the $d$-th Bell number. In each class $\mathcal{C} \circ \mathrm{ANY}_w$, an instance consists of an arbitrary number $m \ge 1$ of edges on $[d]$, each edge $e$ guarded by an arbitrary $w$-junta $T_e : \{0,1\}^{\mathcal{V}} \to \{0,1\}$ (zero restriction on variable reads), forming active subgraph $G_x$, followed by an arbitrary Boolean predicate $\Psi(\Sigma(G_x)) \in \{0,1\}$ on a finite state $\Sigma(G_x)$:
\begin{enumerate}
  \item $\mathrm{AbsSemiRing}_{d,\mathbb{S}} \circ \mathrm{ANY}_w$~\cite{GM08}: directed multigraph with edge weights $w_e \in \mathbb{S}$, active matrix $A(G_x)_{u,v} := \bigoplus_{e=(u,v): T_e(x)=1} w_e$ ($A_{u,u} = \bar{1}$), Kleene closure $\Sigma = A^*(G_x) := \bigoplus_{\ell=0}^{d-1} A(G_x)^\ell$ (semiring matrix powers); state count $N_{\mathcal{C}} := |\mathbb{S}|^{d(d-1)}$.
  \item $\mathrm{GainGraph}_{d,G} \circ \mathrm{ANY}_w$~\cite{Zas89}: bidirected multigraph with gains $g_e \in G$ ($g_e^{-1}$ on reverse); writing $W_{G_x}(u, v) \subseteq G$ for the set of walk gains from $u$ to $v$ in $G_x$, the state $\Sigma_G(G_x) := \{(C, H_C, \bar{\phi}_C)\}$ records each connected component $C$ (root $r_C := \min C$), its holonomy subgroup $H_C = W_{G_x}(r_C, r_C) \le G$, and right-coset map $\bar{\phi}_C(v) = W_{G_x}(r_C, v) \in H_C\backslash G$; state count $N_{\mathcal{C}} \le B_d(|G|\,|\Sub(G)|)^d$ ($\le 2^d B_d$ at $G = \Z_2$, subsuming bipartiteness and unbounded-clause $2$-XOR-SAT).
  \item $\mathrm{2EdgeConn}_d \circ \mathrm{ANY}_w$~\cite{Men27}: loopless undirected multigraph; state $(\Pi_2(G_x), F(G_x))$ recording the $2$-edge-connected component partition and contracted bridge forest; by Cayley's formula~\cite{Cay1889}, $N_{\mathcal{C}} \le B_d(d+1)^{d-1}$.
  \item $\mathrm{2VertConn}_d \circ \mathrm{ANY}_w$~\cite{Tar72}: loopless undirected multigraph; state $\mathcal{BC}(G_x)$ recording the block-cut forest (maximal $2$-vertex-connected blocks $\mathcal{B}(G_x)$ and articulation points); by Cayley's formula on $r \le d-1$ block nodes, $N_{\mathcal{C}} \le \sum_{r=0}^{d-1}\frac{(d+r+1)^{d+r-1}}{r!} < (2d)^{d-1} e^{2d}$.
  \item $\mathrm{CycBetti}_{d,c} \circ \mathrm{ANY}_w$~\cite{Zas82}: undirected multigraph (loops and parallel edges permitted); state $\Sigma_{\mathrm{cyc},c}(G_x) := \{(C, \min(c, \beta_1(G_x[C])))\}$ where $\beta_1(H) := |E(H)| - |V(H)| + 1$ (subsuming bicircular matroid rank at $c=1$ and pseudoforest independence at $c=2$); $N_{\mathcal{C}} \le (c+1)^d B_d$.
  \item $\mathrm{EulerMod}_{d,q} \circ \mathrm{ANY}_w$: loopless undirected multigraph; state $(\Pi(G_x), (\deg_{G_x}(v)\bmod q)_{v\in[d]})$ (subsuming Eulerian circuit/trail existence at $q=2$, where looplessness guarantees non-triviality iff $|C| \ge 2$); $N_{\mathcal{C}} \le q^d B_d$ ($\le 2^{d-1} B_d$ at $q=2$ by handshaking).
\end{enumerate}

Define the exact zero-bias lift gadget $g_{w,K}(z_0, X_1,\dots,X_{w+1}) := z_0 \oplus \GIP_{w+1,K}(X_1,\dots,X_{w+1})$ ($z_0 \in \{0,1\}$, $X_p \in \{0,1\}^K$).

\begin{lemma}[Six Exact Gluing Identities and Unbounded-Edge Correlation]\label{lem:six-gluing}
For any edge partition $E = E_1 \sqcup \dots \sqcup E_{w+1}$ into subgraphs $G_x^{(1)},\dots,G_x^{(w+1)}$ on $[d]$, the global state $\Sigma(G_x)$ is uniquely determined by the tuple $(\Sigma(G_x^{(1)}),\dots,\Sigma(G_x^{(w+1)}))$ in all six classes. Consequently, for any $S \ge 1$ gates $C_1,\dots,C_S \in \mathcal{C}$ (arbitrary edge counts $m_s \ge 1$),
\[
\Bigl|\E\Bigl[\Bigl(\bigwedge_{s=1}^S C_s\Bigr)(-1)^{g_{w,K}}\Bigr]\Bigr| \;\le\; N_{\mathcal{C}}^{wS} (1 - 2^{-w})^{K/2^w} \;\le\; N_{\mathcal{C}}^{wS}\exp(-K/4^w) \quad (\text{and }\le N_{\mathcal{C}}^S 2^{-K/2}\text{ at }w=1).
\]
\end{lemma}

\begin{proof}
We verify the six gluing identities:
\begin{enumerate}
  \item \emph{$\mathrm{AbsSemiRing}$:} Absorption $x \oplus \bar{1} = \bar{1}$ implies idempotence $a \oplus a = a \otimes (\bar{1} \oplus \bar{1}) = a$ (so $a \le b \iff a \oplus b = b$ is a partial order) and $x \le \bar{1}$ (so cycles can be dropped without decreasing walk weights, making the $(d-1)$-truncated sum the full closure and giving $(A^*)^* = A^*$). With $M := \bigoplus_p A^*(G_x^{(p)})$, $A(G_x) \le M \le A^*(G_x)$ implies $A^*(G_x) \le M^* \le (A^*(G_x))^* = A^*(G_x)$, so $A^*(G_x) = M^*$.
  \item \emph{$\mathrm{GainGraph}$:} Replacing each component $(C, H_C, \bar{\phi}_C)$ of $G_x^{(p)}$ by loops $\{h \in H_C\}$ at $r_C$ and star edges $(r_C, v)$ ($v \in C \setminus \{r_C\}$) with one representative $g_v \in \bar{\phi}_C(v)$ yields $\widehat{G}_x^{(p)}$ with identical walk-gain sets $W_{\widehat{G}_x^{(p)}}(u,v) = W_{G_x^{(p)}}(u,v)$, hence $W_{\bigcup_p \widehat{G}_x^{(p)}}(u,v) = W_{G_x}(u,v)$ for all $u,v$.
  \item \emph{$\mathrm{2EdgeConn}$:} Replacing each block $C \in \Pi_2(G_x^{(p)})$ by doubled star edges $\{\min C, v\}$ and each bridge $\{C,C'\} \in E(F(G_x^{(p)}))$ by $\{\min C, \min C'\}$ preserves $\min(2, \mathrm{cap}_{G_x^{(p)}}(S,\bar{S}))$ for every cut $(S,\bar{S})$; summing over $p$ and capping at $2$ preserves $\min(2, \mathrm{cap}_{G_x}(S,\bar{S}))$, which by Menger's theorem~\cite{Men27} uniquely determines $\Pi_2(G_x)$, the connected components of $G_x$ (via cap-$0$ cuts), and the bridge forest $F(G_x)$ ($C,C'$ lie in the same connected component---no cap-$0$ cut separates them---and, restricted to that component, a unique $\Pi_2$-respecting cap-$1$ cut separates them).
  \item \emph{$\mathrm{2VertConn}$:} Replacing each block $B \in \mathcal{B}(G_x^{(p)})$ of size $\ge 3$ by a simple cycle $C_B$ and each $2$-vertex block $|B|=2$ by a single edge preserves both $\Pi(G_x^{(p)})$ and $\Pi(G_x^{(p)} - z)$ for every $z \in [d]$. Since vertex deletion commutes with edge union, $\Pi(\widehat{G}_x) = \Pi(G_x)$ and $\Pi(\widehat{G}_x - z) = \Pi(G_x - z)$ for all $z$; two distinct vertices $u,v$ in the same connected component share a block iff no third vertex $z \notin \{u,v\}$ separates them, and by the Helly property of subtrees of the block-cut tree this uniquely determines $\mathcal{BC}(G_x)$.
  \item \emph{$\mathrm{CycBetti}$:} Replacing each component $C \in \Pi(G_x^{(p)})$ by a spanning star plus $\min(c, \beta_1(G_x^{(p)}[C]))$ loops at $\min C$ preserves $\Pi(G_x)$; for each component $D \in \Pi(G_x)$, $\beta_1(G_x[D]) = \Delta(D) + \sum_{p, C\subseteq D}\beta_1(G_x^{(p)}[C])$ with $\Delta(D) := \sum_{p, C\subseteq D}(|C|-1) - (|D|-1) \ge 0$, and $\min(c, a+b) = \min(c, a+\min(c,b))$ gives $\Sigma_{\mathrm{cyc},c}(\widehat{G}_x) = \Sigma_{\mathrm{cyc},c}(G_x)$.
  \item \emph{$\mathrm{EulerMod}$:} Component partitions glue via join $\bigvee_p \Pi(G_x^{(p)})$ and degrees add modulo $q$.
\end{enumerate}
For the correlation bound, condition on $z_0 \in \{0,1\}$. Each $w$-junta edge of $C_s$ misses at least one player $p \in [w+1]$; partition $C_s$'s edges into $E_{s,1}\sqcup\dots\sqcup E_{s,w+1}$ accordingly. Summing over the $\le N_{\mathcal{C}}^{wS}$ tuples of states $(\Sigma(E_{s,p}))_{s\in[S], p\in[w]}$ writes $\bigwedge_{s=1}^S C_s$ as a sum of $\le N_{\mathcal{C}}^{wS}$ $(w+1)$-party $\{0,1\}$-cylinder products (since $\Sigma(E_{s,w+1})$ depends only on $X^{(-(w+1))}$ and determines $\bigwedge C_s$ given the first $w$ states). Applying Lemma~\ref{lem:peter-weyl}(1) with $r_0 = w+1$ (so the parameter $d$ of Lemma~\ref{lem:peter-weyl} equals $w$) proves the bound.
\end{proof}

In \emph{full-erasure conjunction-memory semantic $\mathrm{Frege}(\mathcal{C})$} on block-lifted semantic axioms (each base clause of $\Tseitin_2$ downloaded as one semantic block-axiom, as in Section~\ref{sec:frege-space}), each derived line stored in $\mathcal{D}_t$ is a single gate $C_s \in \mathcal{C}$ (so $\Sat(\mathcal{D}_t)$ is a conjunction of at most $S$ live gates; arbitrary Boolean combinations of $S$ gates follow identically by replacing $N_{\mathcal{C}}^{wS}$ with $(2N_{\mathcal{C}}^w + 1)^S$ via Lemma~\ref{lem:peter-weyl}(4)).

\begin{theorem}[Unbounded-Edge Graph and Semiring Frege Space--Download and Depth Barriers]\label{thm:ext-frege}
Let $G_{\mathrm{exp}} = (V,E)$ be a connected simple $3$-regular $\eta$-edge-expander on even $N = |V| \ge 4$ vertices with $\eta N > 9$ (in this section $N := |V|$ denotes the vertex count; $w_0 = 3$, and by edge expansion $\Tseitin_2(G_{\mathrm{exp}}, \sigma)$ has resolution width at least $\frac{\eta N}{3}$ and hence admits an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family~\cite{AD08} with $D_{\mathrm{AD}} := \lceil \frac{\eta N}{3}\rceil - 1 \ge 3$) with odd charge $\sigma$, and put $\Phi_{w,K} := \Tseitin_2(G_{\mathrm{exp}}, \sigma) \circ g_{w,K}$. For each of the six classes $\mathcal{C}$ above (state bound $N_{\mathcal{C}}$):
\begin{enumerate}
  \item[\textup{(1)}] Every full-erasure conjunction-memory semantic $\mathrm{Frege}(\mathcal{C})$ refutation of $\Phi_{w,K}$ with peak axiom space $s_{\mathrm{ax}}$, peak $S$ live gates, and $T_{\mathrm{dl}} \ge 1$ downloads obeys $3 s_{\mathrm{ax}} > D_{\mathrm{AD}}$ or $6 T_{\mathrm{dl}} N_{\mathcal{C}}^{wS} \ge \exp(K/4^w)$ (and $6 T_{\mathrm{dl}} N_{\mathcal{C}}^S \ge 2^{K/2}$ at $w=1$).
  \item[\textup{(2)}] Every arbitrary-size decision-DAG refutation of $\Phi_{w,K}$ over $\mathcal{C}$ has depth $D_{\mathrm{DAG}} \ge \frac{K}{4^w \ln(2 N_{\mathcal{C}}^w)}$ (and $D_{\mathrm{DAG}}(1 + \log_2 N_{\mathcal{C}}) \ge K/2$ at $w=1$).
  \item[\textup{(3)}] Syntactic $\PC/\F_2$ refutes the lifted vertex-parity encoding of $\Phi_{w,K}$ in degree $w+1$, line space~$3$, and $O(KN^2)$ total monomial occurrences.
\end{enumerate}
\end{theorem}

\begin{proof}
Each class $\mathcal{C}$ is closed under arbitrary variable restrictions and negation ($\Psi \mapsto 1-\Psi$). Since $g_{w,K}$ has exact zero bias ($\Pr[g_{w,K}=0] = \Pr[g_{w,K}=1] = \frac{1}{2}$), conditioning on $g_{w,K}(\mathbf{y}_{i^*}) = b$ changes $\Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$ by at most $\varepsilon_0 := N_{\mathcal{C}}^{wS}\exp(-K/4^w)$ (Lemma~\ref{lem:six-gluing}); running the Atserias--Dalmau density maintenance of Theorem~\ref{thm:frege-space}(a) over $\le 2w_0 T_{\mathrm{dl}} = 6T_{\mathrm{dl}}$ extensions/drops gives $0 = p_T \ge 1 - 6T_{\mathrm{dl}}\varepsilon_0$, proving (1). Walking root-to-leaf along the heavier branch in a decision-DAG gives a leaf conjunction $\mathcal{R}_\pi$ of $\le D_{\mathrm{DAG}}$ gates with probability $\ge 2^{-D_{\mathrm{DAG}}}$ on which either some block $g_{w,K}$ is constant (for a block-clause leaf) or $\prod_{e\ni v}(-1)^{g_{w,K}(\mathbf{y}_e)} = (-1)^{1+\sigma(v)}$ (for a bundled vertex-parity leaf $P_v$, conditioning on all blocks $e \neq e^*$ for one $e^* \ni v$ as in Theorem~\ref{thm:frege-space}(a)); in either case Lemma~\ref{lem:six-gluing} yields $2^{-D_{\mathrm{DAG}}} \le N_{\mathcal{C}}^{w D_{\mathrm{DAG}}}\exp(-K/4^w)$, proving (2). Part~(3) sums the $|V|$ degree-$(w+1)$ lifted parity axioms in $\F_2$ via one running accumulator.
\end{proof}

\section{Exponential and Combinatorial Ideal Proof System Lower Bounds}\label{sec:ext-ips-nc}

In the Ideal Proof System ($\IPS$), a whole refutation is written as a single algebraic expression certifying $1$ from the axioms; here we establish three lower-bound suites for its linear-multiplier variants ($\IPS_{\mathrm{LIN}}$ and $\IPS_{\mathrm{LIN}'}$~\cite{GP18,FSTW21,CGMS25}). Throughout Sections~\ref{subsec:ml-formula-ips}--\ref{subsec:comb-ips}, for a polynomial $f$ on $\{0,1\}^N$ and a bipartition $(Y, Z)$ of $[N]$, $M_{Y,Z}(f)$ denotes its $2^{|Y|} \times 2^{|Z|}$ Boolean evaluation matrix with entry $f(\mathbf{y}, \mathbf{z})$ at row $\mathbf{y} \in \{0,1\}^{|Y|}$ and column $\mathbf{z} \in \{0,1\}^{|Z|}$.

\subsection{Unbounded-Depth Syntactic Multilinear Formulas in \texorpdfstring{$\IPS_{\mathrm{LIN}}/(\Z/m\Z)$}{IPS\_LIN/(Z/mZ)}}\label{subsec:ml-formula-ips}

For even $N \ge 2$, even modulus $m \in 2\Z_{\ge 1}$, and binary parity-check matrix $H \in \{0,1\}^{(N/2)\times N}$, let $\mathcal{F}_H$ be the Boolean linear-code system over $(\Z/m\Z)[z_1,\dots,z_N]$ consisting of $E_i(\mathbf{z}) := \sum_{j=1}^N H_{i,j} z_j = 0$ ($i \in [N/2]$), $F_{C_H}(\mathbf{z}) := \prod_{i=1}^{N/2}(1 - E_i(\mathbf{z})) = 0$, and $z_j^2 - z_j = 0$ ($j \in [N]$). An unbounded-depth syntactic multilinear formula $\IPS_{\mathrm{LIN}}/(\Z/m\Z)$ refutation is a fan-in-$2$ formula $\Phi(\mathbf{z},\mathbf{u})$ homogeneous linear in $\mathbf{u} = (u_{\mathrm{bot}}, \mathbf{u}_E, \mathbf{u}_{\mathrm{bool}})$ with $\Phi(\mathbf{z}, F_{C_H}, \mathbf{E}, \mathbf{z}^2-\mathbf{z}) = 1$ in $(\Z/m\Z)[\mathbf{z}]$ such that $\operatorname{var}(v) \cap \operatorname{var}(w) = \emptyset$ at every $\times$-gate $v \times w$; $s(\Phi)$ counts its leaves.

\begin{theorem}[Super-Polynomial Unbounded-Depth $\mathrm{ml\text{-}Formula\text{-}IPS}_{\mathrm{LIN}}$ Separation]\label{thm:ml-formula-ips}
Fix any even $m \in 2\Z_{\ge 1}$ and even $N \ge 2$ ($r := \lfloor\frac{1}{4}\log_3 N\rfloor$). For at least $\frac{31}{32}$ of all $H \in \{0,1\}^{(N/2)\times N}$, $\mathcal{F}_H$ admits a depth-$3$ unrestricted $\Sigma\Pi\Sigma$ $\IPS_{\mathrm{LIN}}/(\Z/m\Z)$ refutation of size $O(N^3)$, whereas every unbounded-depth syntactic multilinear formula $\IPS_{\mathrm{LIN}}/(\Z/m\Z)$ refutation $\Phi$ obeys
\[
s(\Phi) \;\ge\; \min\!\left(\frac{1}{2\sqrt{2}\,N^{3/2}} N^{r/8},\; \frac{2^{\frac{N^{1/4}}{2}-5}-1}{N}\right) \;=\; N^{\Omega(\log N)}.
\]
\end{theorem}

\begin{proof}
Telescoping $u_{\mathrm{bot}} + \sum_{i=1}^{N/2} u_{E_i}\prod_{j=1}^{i-1}(1 - E_j(\mathbf{z}))$ gives the size-$O(N^3)$ depth-$3$ upper bound. For any balanced $(Y,Z)$ ($|Y|=|Z|=m_0:=N/2$) and uniform $H \in \F_2^{m_0\times N}$, $\Pr[\mathrm{corank}(H_Y)\ge 3] \le 4\cdot 2^{-9} = \frac{1}{128}$, so by a union bound and Fubini--Markov at threshold $\frac{1}{2}$, at least $\frac{31}{32}$ of $H$ have $\rk(H_Y), \rk(H_Z) \ge m_0 - 2$ (hence $\rk_{\F_2}(M_{Y,Z}(F_{C_H})) = 2^{\rk(H_Y)+\rk(H_Z)-\rk(H)} \ge 2^{N/2 - 4}$) on at least $\frac{1}{2}$ of all balanced $(Y,Z)$. Fix such $H$ (for $N < 81$ the claimed lower bound is $< 1$ and holds vacuously since $r = 0$; assume $N \ge 81$, so $r \ge 1$ and $3^{-r}N \ge N^{3/4}$). Reducing $\Phi = 1$ mod~$2$ on $\{0,1\}^N$ gives $\Phi_{\mathrm{bot}}(\mathbf{z})F_{C_H}(\mathbf{z}) + \sum_{i=1}^{N/2} E_i(\mathbf{z})\Phi_i(\mathbf{z}) \equiv 1 \pmod 2$; because $F_{C_H}(\mathbf{z}) \in \{0,1\}$ and $F_{C_H}(\mathbf{z})=1$ forces every $E_i(\mathbf{z}) \equiv 0 \pmod 2$ and hence $\Phi_{\mathrm{bot}}(\mathbf{z}) \equiv 1 \pmod 2$, we have $\Phi_{\mathrm{bot}} F_{C_H} \equiv F_{C_H} \pmod 2$ on $\{0,1\}^N$, yielding $F_{C_H}(\mathbf{z}) \equiv 1 - \sum_{i=1}^{N/2} E_i(\mathbf{z})\Phi_i(\mathbf{z}) \pmod 2$ with each $\Phi_i$ a syntactic multilinear formula of leaf size $\le s := s(\Phi)$.

Following Raz's log-product decomposition~\cite{Raz09}, strong induction on $(r, s(F))$ decomposes any syntactic multilinear formula $F$ on $X_0$ ($|X_0| = k_0 \ge 3^r$, initialized at $k_0 = N$) into $\le s(F)$ terms, each either Type~A (missing a set $U$ of size $\ge \frac{1}{3}3^{-r}N$) or Type~B ($(\prod_{a=1}^r Q_a)G$ on disjoint $Y_1,\dots,Y_r, X_r$ with $|Y_a| \ge 3^{-r}N$): if $|\operatorname{var}(F)| \le \frac{2}{3}k_0$, output $F$ as Type~A; else walk to the first node $v$ with $\frac{1}{3}k_0 < |\operatorname{var}(v)| \le \frac{2}{3}k_0$, write $F = F_{v\leftarrow 0} + F'\cdot v$ ($\operatorname{var}(F') \subseteq X_0 \setminus \operatorname{var}(v)$), simplify $0 + w = w$ and $0 \cdot w = 0$ so $s(F_{v\leftarrow 0}) + s(v) \le s(F)$, and recurse on $F_{v\leftarrow 0}$ at $(r, X_0)$ and $v$ at $(r-1, \operatorname{var}(v))$.

Applying this to all $\Phi_i$ yields $\le \frac{N}{2}s$ terms $P$. For Type~A, $\rk_{\F_2}(M_{Y,Z}(P)) \le 2^{(N-|U|)/2} \le 2^{N/2 - (N^{1/4}-2)/2}$ for every balanced $(Y,Z)$. For Type~B, under i.i.d.\ $\xi_x \in \{\pm 1\}$ ($Z_a := \sum_{x\in Y_a}\xi_x$, $L := \lfloor N^{1/4}\rfloor - 1$), $\max_u \Pr[Z_a = u] \le |Y_a|^{-1/2}$ and the fact that at most $L + 1$ values of the same parity as $|Y_a|$ lie in $[-L, L]$ give $\Pr[|Z_a| \le L] \le (L+1)N^{-3/8} \le N^{-1/8}$, so conditioning on $|Y|=N/2$ (prob $\ge (2N)^{-1/2}$) gives $\Pr_{\mathrm{bal}}[\sum_{a=1}^r |Z_a| \le L] \le \sqrt{2N}\,N^{-r/8}$; otherwise $\rk_{\F_2}(M_{Y,Z}(P)) \le 2^{N/2 - (N^{1/4}-2)/2}$. Since $\rk_{\F_2}(M_{Y,Z}(E_i P)) \le 2\rk_{\F_2}(M_{Y,Z}(P))$ (as $E_i = E_{i,Y} + E_{i,Z}$ has rank $\le 2$), if $s$ violates the stated bound then $\frac{N}{2}s\sqrt{2N}N^{-r/8} < \frac{1}{4}$, so some good balanced $(Y,Z)$ satisfies $2^{N/2-4} \le 1 + Ns\cdot 2^{N/2 - (N^{1/4}-2)/2} < 2^{N/2-4}$, contradiction.
\end{proof}

\subsection{Exponential Sum of Arbitrary-Order \texorpdfstring{$k$-Pass $\mathrm{oABP}$s in $\IPS_{\mathrm{LIN}'}$}{k-Pass oABPs in IPS\_LIN'}}\label{subsec:kpass-oabp-ips}

For even $N \ge 4$ and an $N$-vertex graph $G$ (adjacency matrix $A$), let $f_A(\mathbf{x}) := \prod_{i<j:\,A_{i,j}=1}(1 - 2x_i x_j) \in \{\pm 1\}$ on $\{0,1\}^N$. A $\sum_{r=1}^s k\text{-}\mathrm{oABP}_r$ $\IPS_{\mathrm{LIN}'}$ refutation~\cite{GP18,CGMS25} over a field $\F$ ($\operatorname{char}\F \neq 2$) or odd ring $\Z/m_0\Z$ is a sum $C(\mathbf{x},z) = \sum_{r=1}^s B_r(\mathbf{x},z)$ of $s$ width-$\le W$ $k$-pass oblivious algebraic branching programs (ABPs) (each with its own independent variable order $\pi_r \in S_{N+1}$) linear in $z$ with $C(\mathbf{x},0) = 0$ and $C(\mathbf{x}, f_A(\mathbf{x})) = 1$ on $\{0,1\}^N$.

\begin{theorem}[Exponential Sum-of-Arbitrary-Order $k$-Pass $\mathrm{oABP}$ $\IPS_{\mathrm{LIN}'}$ Lower Bound]\label{thm:kpass-oabp}
For every even $N \ge 4$ and $> \frac{63}{64}$ of all $N$-vertex graphs $G$, simultaneously over every field $\F$ ($\operatorname{char}\F \neq 2$) and every odd $\Z/m_0\Z$, $f_A(\mathbf{x}) = 0$ has a size-$O(N^2)$ depth-$3$ $\IPS_{\mathrm{LIN}'}$ refutation ($C = z\cdot f_A$) and a size-$O(N^4)$ depth-$4$ syntactic $\IPS_{\mathrm{LIN}}$ refutation, whereas every $\sum_{r=1}^s k\text{-}\mathrm{oABP}_r$ $\IPS_{\mathrm{LIN}'}$ refutation of width $\le W \ge 2$ satisfies (with $b := 2048 k^2\lceil\log_2(2W)\rceil^2$, $m := \lfloor N/b\rfloor$)
\[
2s \;\ge\; \min\!\left(\frac{e^{m/32}}{\sqrt{2N}},\; 2^{m - \lceil\sqrt{N}\rceil - 2}\right).
\]
Hence, for $W \le N^c$ and $1 \le k \le N^{1/4}/(100(c+1)\log_2 N)$ (in particular, for every fixed $k \ge 1$), $s \ge 2^{\Omega_c(N/(k^2(\log N)^2))}$, and $sW \ge 2^{\Omega(N^{1/4}/k)}$ unconditionally for $1 \le k \le N^{1/4}/160$.
\end{theorem}

\begin{proof}
Reduce mod an odd prime $p \mid m_0$ to work over $\F$ ($\operatorname{char}\F \neq 2$). The upper bound follows from $f_A^2 = 1$ on $\{0,1\}^N$ and $(1-2x_i x_j)^2 - 1 = 4x_j^2(x_i^2-x_i) + 4x_i(x_j^2-x_j)$. Putting $d := \lceil\sqrt{N}\rceil + 2$ ($n := N/2$), union-bounding over all $< 2^N$ balanced $(Y,Z)$ gives $\Pr_A[\exists(Y,Z): \rk_{\F_2}(A_{YZ}) \le n - d] < 2^N \cdot 4\cdot 2^{-d^2} < \frac{1}{64}$; for any surviving $A$, every balanced $(Y,Z)$ has a $2^r \times 2^r$ Hadamard submatrix ($r \ge n - d$) invertible in $\operatorname{char}\F \neq 2$, so $\rk_{\F}(M_{Y,Z}(f_A)) \ge 2^{n-d}$.

The multiplier $C_1(\mathbf{x}) := C(\mathbf{x},1) - C(\mathbf{x},0) = \sum_{q=1}^{2s} E_q(\mathbf{x})$ equals $f_A$ on $\{0,1\}^N$ (if $m = 0$, the bound is vacuous; assume $m \ge 1$). Partitioning $[N]$ along each $E_q$'s order $\tilde{\pi}_q$ into $m$ blocks $I_1,\dots,I_m$ of size $2t$ ($t := 1024 k^2\lceil\log_2(2W)\rceil^2$) plus tail $I_0$ and expanding the $< k(m+1)$ block-boundary matrix multiplications gives $\rk_{\F}(M_{Y,Z}(E_q)) \le W^{k(m+1)} 2^{N/2 - \sum_{j=1}^m |k_j - t|}$ ($k_j := |I_j \cap Y|$). Under uniform random $(Y,Z)$, $\Pr[|Y|=N/2] \ge (2N)^{-1/2}$ and $\Pr[|k_j - t| \ge \sqrt{t}/4] \ge \frac{3}{8}$ independently across $j \in [m]$; by Hoeffding~\cite{Hoe63}, $\Pr[\sum_{j=1}^m \one[|k_j - t| \ge \sqrt{t}/4] < m/4] \le e^{-m/32}$. If $2s < e^{m/32}/\sqrt{2N}$, a balanced $(Y,Z)$ has $\sum_{j=1}^m |k_j^{(q)} - t| \ge m\sqrt{t}/16 = 2km\lceil\log_2(2W)\rceil$ for all $q \in [2s]$, giving $\rk_{\F}(M_{Y,Z}(E_q)) \le 2^{N/2 - m}$ (using $m + 1 \le 2m$ and $2W \le 2^{\lceil\log_2(2W)\rceil}$) and hence $2^{N/2 - d} \le 2s\cdot 2^{N/2 - m} \implies 2s \ge 2^{m - d}$. Finally, for $1 \le k \le N^{1/4}/160$, either $\log_2(2W) > N^{1/4}/(160k)$ (giving $sW \ge W = 2^{\Omega(N^{1/4}/k)}$) or $b \le 0.32\sqrt{N}$, whence $m \ge 3\sqrt{N}$ and $sW \ge s = 2^{\Omega(\sqrt{N})}$.
\end{proof}

\subsection{Combinatorial Matrix and Hypergraph \texorpdfstring{$\IPS_{\mathrm{LIN}'}$}{IPS\_LIN'} Lower Bounds via Deterministic Matching}\label{subsec:comb-ips}

Consider any additive univariate matrix or tensor entries $A(\mathbf{x}) = A_0 + \sum_{i=1}^N A_i(x_i)$ (with no read restriction) over a field $\F$ ($\operatorname{char}\F \neq 2$) or odd ring $\Z/m_0\Z$, across seven combinatorial polynomial families (with scalar $u \in \F$, or weight function $u$ as indicated):
\begin{enumerate}
  \item $r$-uniform hypergraph matching $\mathrm{HyperMatch}_d^{(r)}(T;u) := \sum_{M\in\mathcal{M}(K_d^{(r)})} u(|M|)\prod_{e\in M} T_e$ ($r \ge 2, d \ge 2$, arbitrary $u : \{0,\dots,\lfloor d/r\rfloor\}\to\F$);
  \item all-even-principal-submatrix Pfaffian $\mathrm{SubPf}_d(A;u) := \sum_{|I|=2k} u(k)\Pf(A|_{I\times I})$ ($d \ge 2$, $A^\top = -A$, arbitrary $u : \{0,\dots,\lfloor d/2\rfloor\}\to\F$);
  \item length-weighted all-directed-simple-cycles $\mathrm{SimpCyc}_d(A;u) := \sum_{C_0\in\mathcal{C}_d} u(|C_0|)\prod_{e\in C_0} A_e$ ($d \ge 2$, $\mathcal{C}_d$ all directed simple cycles of length $2 \le |C_0| \le d$ in $K_d$, arbitrary $u : \{2,\dots,d\}\to\F$);
  \item mixed permanent $\mathrm{MixPerm}_d(A^{(1)},\dots,A^{(d)}) := \sum_{\sigma\in S_d}\operatorname{perm}(A^{(\sigma(1))}_{\bullet,1},\dots,A^{(\sigma(d))}_{\bullet,d})$~\cite{Bar16};
  \item mixed Hafnian and mixed Pfaffian~\cite{Ste90} on $d$ symmetric (resp.\ skew-symmetric) $2d \times 2d$ matrices ($\mathrm{PM}_{2d}$ = perfect matchings of $K_{2d}$, $\operatorname{sgn}(M) \in \{\pm 1\}$ canonical Pfaffian sign):
  \begin{align*}
  \mathrm{MixHaf}_{2d}(A^{(1)},\dots,A^{(d)}) &\;:=\; \sum_{M\in\mathrm{PM}_{2d}}\sum_{\sigma:M\xrightarrow{\sim}[d]}\prod_{\{i<j\}\in M} A^{(\sigma(\{i,j\}))}_{i,j}, \\
  \mathrm{MixPf}_{2d}(A^{(1)},\dots,A^{(d)}) &\;:=\; \sum_{M\in\mathrm{PM}_{2d}}\operatorname{sgn}(M)\sum_{\sigma:M\xrightarrow{\sim}[d]}\prod_{\{i<j\}\in M} A^{(\sigma(\{i,j\}))}_{i,j};
  \end{align*}
  \item all-vertex-disjoint directed path cover and Hamiltonian path (where $c(P) = d - |E(P)|$ is the number of paths and $u \in \F$):
  \[
  \mathrm{PathCov}_d(A;u) \;:=\; \sum_{P\in\mathcal{PC}_d} u^{c(P)}\prod_{(i,j)\in E(P)} A_{i,j}, \qquad \mathrm{HamPath}_d(A) \;:=\; [u^1]\mathrm{PathCov}_d(A;u);
  \]
  \item undirected simple cycle packing (weighted by edge/vertex count $|E(F)|$, for $d \ge 3$ and $u \in \F$, where $\mathcal{CP}_d$ consists of all vertex-disjoint collections of simple undirected cycles of length $\ge 3$) and simple $2$-factor:
  \[
  \mathrm{CycPack}_d(A;u) \;:=\; \sum_{F\in\mathcal{CP}_d} u^{|E(F)|}\prod_{\{i<j\}\in E(F)} A_{i,j}, \qquad \mathrm{2Fac}_d(A) \;:=\; [u^d]\mathrm{CycPack}_d(A;u).
  \]
\end{enumerate}

For even $N = 2m \ge 4$, fix $Y = \{1,\dots,m\}, Z = \{m+1,\dots,2m\}$ and define the explicit deterministic matching axiom
\[
f_{\mathrm{match}}(\mathbf{y},\mathbf{z}) \;:=\; \prod_{j=1}^m(1 - 2 y_j z_j) \;=\; 0 \qquad \text{on } \{0,1\}^{2m}.
\]

\begin{theorem}[Linear and Near-Linear Combinatorial $\IPS_{\mathrm{LIN}'}$ Lower Bounds]\label{thm:comb-ips}
Over every field $\F$ of $\operatorname{char}\F \neq 2$ and every odd ring $\Z/m_0\Z$, any $\IPS_{\mathrm{LIN}'}$ refutation of $f_{\mathrm{match}}(\mathbf{y},\mathbf{z}) = 0$ (which has exact evaluation rank $R_*(N) = 2^{\lfloor N/2\rfloor}$) with multiplier a sum of $s$ instances of the respective family satisfies:
\begin{enumerate}
  \item[\textup{(1)}] $\mathrm{HyperMatch}_d^{(r)}$ or $\mathrm{SubPf}_d$: $s\cdot 2^{d-1} \ge 2^{\lfloor N/2\rfloor}$ (at $s=1$: $d \ge \lfloor N/2\rfloor + 1$);
  \item[\textup{(2)}] $\mathrm{MixPerm}_d$: $s\cdot 8^d > 2^{\lfloor N/2\rfloor}$ ($d > \frac{1}{3}\lfloor N/2\rfloor$ at $s=1$); $\mathrm{MixHaf}_{2d}$ or $\mathrm{MixPf}_{2d}$: $s\cdot 2^{3d-1} \ge 2^{\lfloor N/2\rfloor}$ ($d \ge \frac{1}{3}(\lfloor N/2\rfloor + 1)$ at $s=1$);
  \item[\textup{(3)}] $\mathrm{SimpCyc}_d$: $s\, d\, T_{\mathrm{cyc}}(d) \ge 2^{\lfloor N/2\rfloor}$; $\mathrm{PathCov}_d$ and $\mathrm{HamPath}_d$: $s\, T_{\mathrm{pc}}(d) \ge 2^{\lfloor N/2\rfloor}$; $\mathrm{2Fac}_d$ and $\mathrm{CycPack}_d$: $s\, T_{\mathrm{2fac}}(d) \ge 2^{\lfloor N/2\rfloor}$ (forcing near-linear $d = \Omega(N/\log N)$ at $s=1$, where $T_{\mathrm{cyc}}(d) \le 2^{2d-1}d^{d/2}$, $T_{\mathrm{pc}}(d) \le (\frac{d}{2}+1)4^d d^{d/2}$, and $T_{\mathrm{2fac}}(d) \le (\frac{d}{2}+1)6^d d^{d/2}$).
\end{enumerate}
\end{theorem}

\begin{proof}
Reduce mod an odd prime $p \mid m_0$. On $\{0,1\}^{2m}$, $f_{\mathrm{match}}(\mathbf{y},\mathbf{z}) \in \{\pm 1\}$, so any $\IPS_{\mathrm{LIN}'}$ multiplier $C$ equals $f_{\mathrm{match}}^{-1} = f_{\mathrm{match}}$ on $\{0,1\}^{2m}$, whose $(Y,Z)$-evaluation matrix is the Kronecker power $\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & -1 \end{smallmatrix}\bigr)^{\otimes m}$ of exact rank $2^m = 2^{\lfloor N/2\rfloor}$ in every $\operatorname{char}\F \neq 2$. For any additive split $B(\mathbf{y}) + D(\mathbf{z})$, the seven integral $\Z$-rank bounds follow directly:
(a) $\mathrm{HyperMatch}_d^{(r)}$ splits by covered $B$-vertices $S$ ($r \mid |S|$), and toggling $S \mapsto S \triangle \{1\}$ proves $|\{S : r \mid |S|\}| \le 2^{d-1}$;
(b) $\mathrm{SubPf}_d$ splits by even $B$-vertex sets $S \subseteq [d]$ via Stembridge's Pfaffian sum identity~\cite{Ste90}, giving $2^{d-1}$ terms;
(c) $\mathrm{MixPerm}_d$ splits by matrix subset $S$, column subset $J$, and Laplace row subset $I$ of size $k$, giving $\sum_{k=0}^d \binom{d}{k}^3 < 8^d$;
(d) $\mathrm{MixHaf}_{2d}$ and $\mathrm{MixPf}_{2d}$ split by $S \in \binom{[d]}{k}$ and $2k$-vertex subset $U \in \binom{[2d]}{2k}$ (with sign $(-1)^{\mathrm{inv}(U,U^c)}$ for $\mathrm{MixPf}$), giving $\sum_{k=0}^d \binom{d}{k}\binom{2d}{2k} \le 2^{3d-1}$;
(e) $\mathrm{SimpCyc}_d$ splits a cycle into all-$B$, all-$D$, or a $B$-forest of $r$ vertex-disjoint paths (boundary bijection $\pi : S_B \to T_B$, internal set $U_{\mathrm{int}}$, edge count $\ell_B \in [d-1]$), giving $\le 2 + \mbox{$(d-1)T_{\mathrm{cyc}}(d)$} < d\,T_{\mathrm{cyc}}(d)$ where $T_{\mathrm{cyc}}(d) := \sum_{r=0}^{\lfloor d/2\rfloor}\frac{d!}{r!(d-2r)!}2^{d-2r} \le 2^{2d-1}d^{d/2}$;
(f) $\mathrm{PathCov}_d$/$\mathrm{HamPath}_d$ splits by internal set $I(P_B)$ and endpoint matching $M(P_B)$ (with $|E(P_B)| = |I| + |M|$ putting $u^{c(P)}$ integrally in the $D$-factor), giving $T_{\mathrm{pc}}(d) := 1 + \sum_{k=1}^{\lfloor d/2\rfloor}\frac{d!}{k!(d-2k)!}2^{d-2k} \le (\frac{d}{2}+1)4^d d^{d/2}$;
(g) $\mathrm{2Fac}_d$/$\mathrm{CycPack}_d$ splits by vertex degree vector $d_B \in \{0,1,2\}^d$ and isolated-edge matching $M_1(F_B)$ (forbidding $E(F_D) \cap M_1(F_B) \neq \emptyset$, since $d_B + d_D \in \{0,2\}^d$ with no double edge already forces every nontrivial component to be a simple cycle of length $\ge 3$, and $|E(F_B)| = \frac{1}{2}\sum_v d_B(v)$), giving $T_{\mathrm{2fac}}(d) := \sum_{r=0}^{\lfloor d/2\rfloor}\frac{d!}{2^r r!(d-2r)!}3^{d-2r} \le (\frac{d}{2}+1)6^d d^{d/2}$.
Subadditivity across $s$ summands vs.\ rank $2^{\lfloor N/2\rfloor}$ finishes the proof.
\end{proof}

\section{Classical--Quantum Gaps on Orthogonal Polar Graphs}\label{sec:polar-contextuality}

Here we compare the classical maximum (independence number $\alpha$) against the quantum maximum (Lov\'asz number $\vartheta$) for graphs built from quadratic forms over $\F_2$, determining where $\NCSoS$ and commutative $\SoS$ certificates exist across the polar-graph families $VO^+(2m,2)$ ($m \ge 2$) and $NO^\pm(2m,2)$ ($m \ge 3$)~\cite{BCN89,BH12}. Let $Q_\varepsilon : \F_2^{2m} \to \F_2$ be a non-degenerate quadratic form of type $\varepsilon \in \{+,-\}$ ($\Arf(Q_+) = 0, \Arf(Q_-) = 1$) with alternating bilinear form $B(u,v) := Q_\varepsilon(u+v) + Q_\varepsilon(u) + Q_\varepsilon(v)$:
\begin{itemize}
  \item $VO^+(2m,2)$ ($m \ge 2$, $N = 4^m$): vertex set $\F_2^{2m}$, distinct $u \sim v \iff Q_+(u+v) = 0$;
  \item $NO^\varepsilon(2m,2)$ ($m \ge 3$, $N_\varepsilon = 2^{m-1}(2^m - \varepsilon)$): vertex set $V_\varepsilon := \{v \in \F_2^{2m} : Q_\varepsilon(v) = 1\}$, distinct $u \sim v \iff B(u,v) = 0$.
\end{itemize}
For a graph $G$, let $\mathcal{I}_G := \langle P_u^2 - P_u,\, P_u P_v\ (u \sim v)\rangle$ on self-adjoint projectors $P_u$, $\mathcal{I}_G^{\mathrm{comm}}$ its commutative counterpart, and $S := \sum_{u\in V(G)} P_u$ (classical maximum $\alpha(G)$, Lov\'asz quantum maximum $\vartheta(G)$~\cite{Lov79,CSW14}).

\input{fig5_polar_contextuality_v210.tex}

\begin{theorem}[Exact Contextuality Phase Transitions for $VO^+(2m,2)$ and $NO^\pm(2m,2)$]\label{thm:polar-contextuality}
The polar-graph families $VO^+(2m,2)$ and $NO^\pm(2m,2)$ satisfy the following certificate threshold transitions (in the separation window $[\alpha,\vartheta)$, the commutative degree lies in $[4, 2\alpha]$, with its exact value open):
\begin{enumerate}
  \item[\textup{(1)}] \emph{Hyperbolic affine polar graphs $VO^+(2m,2)$ ($m \ge 2$):} $\vartheta(VO^+(2m,2)) = 2^m$ and
  \[
  \alpha(VO^+(2m,2)) \;=\; \begin{cases} 2m+2 & m \equiv 3 \pmod 4, \\ 2m+1 & m \equiv 0 \pmod 4, \\ 2m & m \equiv 1,2 \pmod 4. \end{cases}
  \]
  Thus $m \in \{2,3\}$ is tight ($\alpha = \vartheta \in \{4,8\}$; $\NCSoS = \SoS = 2$ for $\gamma \ge \alpha$), while for every $m \ge 4$ ($\vartheta/\alpha = \Omega(2^m/m)$), $\gamma I - S$ has neither certificate for $\gamma < \alpha$, $\NCSoS = \infty$ vs.\ $4 \le d_{\SoS}(\gamma) \le 2\alpha \le 4m+4$ on $[\alpha, 2^m)$, and $\NCSoS = \SoS = 2$ for $\gamma \ge 2^m$.
  \item[\textup{(2)}] \emph{Non-isotropic orthogonal polar graphs $NO^\pm(2m,2)$ ($m \ge 3$):} $\vartheta(NO^+(2m,2)) = 2^m - 1$, $\vartheta(NO^-(2m,2)) = 2^{m-1} + 2$, and
  \begin{align*}
  \alpha(NO^+(2m,2)) &\;=\; \begin{cases} 2m+1 & m \equiv 3 \pmod 4, \\ 2m & m \equiv 0 \pmod 4, \\ 2m-1 & m \equiv 1,2 \pmod 4, \end{cases} \\
  \alpha(NO^-(2m,2)) &\;=\; \begin{cases} 2m+1 & m \equiv 1 \pmod 4, \\ 2m & m \equiv 2 \pmod 4, \\ 2m-1 & m \equiv 0,3 \pmod 4. \end{cases}
  \end{align*}
  Thus $NO^+(2m,2)$ has an exact phase transition at $m=4$ (tight $\alpha = \vartheta = 7$ at $m=3$, exponentially separated for all $m \ge 4$), whereas $NO^-(2m,2)$ is strictly separated for every $m \ge 3$ (starting at $\alpha = 5 < 6 = \vartheta$ on $36$-vertex $NO^-(6,2)$), with $\NCSoS = \infty$ vs.\ $4 \le d_{\SoS}(\gamma) \le 2\alpha \le 4m+2$ on $[\alpha, \vartheta)$ and $\NCSoS = \SoS = 2$ on $\gamma \ge \vartheta$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first record two short helpers for any graph $G$:
(i) \emph{Contextuality $\SoS_2 \to \NCSoS_2$ lift:} in any $\gamma - S \equiv \sum_t (c_t + \sum_u w_{t,u} P_u)^2 \pmod{\mathcal{I}_G^{\mathrm{comm}}}$, linear independence of $\{1, P_u, P_u P_v\ (u \not\sim v, u < v)\}$ on independent sets forces $\sum_t w_{t,u} w_{t,v} = 0$ for all non-edges $u \not\sim v$ (while $P_u P_v \equiv 0$ on edges), so the exact same squares hold modulo $\mathcal{I}_G$, giving $\gamma < \vartheta \implies d_{\SoS}(\gamma) \ge 4$.
(ii) \emph{Lagrange $\SoS_{2\alpha}$ upper bound:} since $\mathcal{I}_G^{\mathrm{comm}}$ is the radical vanishing ideal of independent sets of $G$, $S$ takes values in $\{0,1,\dots,\alpha\}$ on its zero set, so $\prod_{j=0}^\alpha(S-j) \equiv 0$ and Lagrange polynomials $L_k(S) := \prod_{j\neq k}\frac{S-j}{k-j}$ ($\deg \le \alpha$) yield $\gamma - S \equiv \sum_{k=0}^\alpha (\gamma - k)L_k(S)^2 \pmod{\mathcal{I}_G^{\mathrm{comm}}}$, giving $d_{\SoS}(\gamma) \le 2\alpha$ for $\gamma \ge \alpha$.

\emph{Exact SRG spectra, Hoffman $\NCSoS_2$, and real Gram realizations:}
For $VO^+(2m,2)$, counting isotropic vectors in $\F_2^{2m}$ and quotients $v^\perp/\langle v\rangle \cong Q^+(2m-3,2)$ gives SRG parameters $k = (2^m-1)(2^{m-1}+1)$, $\lambda = 2^{2m-2} + 2^{m-1} - 2$, $\mu = 2^{m-1}(2^{m-1}+1)$, with eigenvalues $\lambda_0 = k$, $\lambda_+ = 2^{m-1}-1$, $\lambda_- = -(2^{m-1}+1)$ (multiplicity $m_- = 2^{m-1}(2^m-1)$). Putting $H := I_N + \frac{1}{-\lambda_-} A - \frac{1}{2^m} J_N = \sum_a w_a w_a^\top \succeq 0$ gives the Hoffman $\NCSoS_2$ identity
\[
2^m I - S \;\equiv\; 2^m\!\left(I - \frac{1}{2^m}S\right)^2 + \sum_a\left(\sum_u (w_a)_u P_u\right)^2 \pmod{\mathcal{I}_{VO^+(2m,2)}},
\]
while $Y := 2^m \Pi_0 + 2 \Pi_- = \frac{2^{m-1}-1}{2^{m-1}}I_N + \frac{1}{2^{m-1}}(J_N - A) \succeq 0$ (where $\Pi_0 := \frac{1}{N} J_N$ and $\Pi_-$ denote the orthogonal spectral projections onto the $\lambda_0$- and $\lambda_-$-eigenspaces of $A$) has $Y_{u,u}=1$, $Y_{u,v}=0$ on edges, and $Y\mathbf{1} = 2^m\mathbf{1}$ (factoring $Y_{u,v} = \langle \mathbf{v}_u, \mathbf{v}_v\rangle$ with unit vectors $\mathbf{v}_u$ gives rank-$1$ orthogonal projectors $P_u := \mathbf{v}_u \mathbf{v}_u^\top$ and unit handle $|\psi\rangle := (2^m N)^{-1/2}\sum_u \mathbf{v}_u$ achieving $\langle\psi|S|\psi\rangle = 2^m$), realizing $\vartheta = 2^m$ and forcing $\NCSoS = \infty$ for $\gamma < 2^m$.

For $NO^\varepsilon(2m,2)$ (writing $I_{N_\varepsilon}, J_{N_\varepsilon}$ for the $N_\varepsilon \times N_\varepsilon$ identity and all-ones matrices, and $\Pi_0 := \frac{1}{N_\varepsilon}J_{N_\varepsilon}, \Pi_-$ for the orthogonal spectral projections onto the $k$- and $s_\varepsilon$-eigenspaces of $A$), counting cosets with $Q_\varepsilon = 1$ in $v^\perp/\langle v\rangle$, $(u+v)^\perp/\langle u+v\rangle$, and $\langle u,v\rangle^\perp$ (for non-adjacent distinct $u, v \in V_\varepsilon$) gives SRG parameters $k = 2^{2m-2}-1$, $\lambda = 2^{2m-3}-2$, $\mu = 2^{m-2}(2^{m-1}+\varepsilon)$, with eigenvalues $r_+ = 2^{m-2}-1, s_+ = -(2^{m-1}+1)$ (giving $\vartheta_+ = \frac{-N_+ s_+}{k - s_+} = 2^m - 1$) and $r_- = 2^{m-1}-1, s_- = -(2^{m-2}+1)$ (giving $\vartheta_- = \frac{-N_- s_-}{k - s_-} = 2^{m-1} + 2$). The exact same Hoffman $\NCSoS_2$ identity ($H_\varepsilon = I_{N_\varepsilon} + \frac{1}{-s_\varepsilon}A - \frac{1}{\vartheta_\varepsilon}J_{N_\varepsilon} \succeq 0$) gives $\NCSoS = \SoS = 2$ for $\gamma \ge \vartheta_\varepsilon$, while $Y_\varepsilon := I_{N_\varepsilon} + \frac{1}{r_\varepsilon+1}(J_{N_\varepsilon} - I_{N_\varepsilon} - A)$ ($Y_+ = \vartheta_+ \Pi_0 + 3 \Pi_- \succeq 0$, $Y_- = \vartheta_- \Pi_0 + \frac{3}{2} \Pi_- \succeq 0$) realizes $\vartheta_\varepsilon$ and forces $\NCSoS = \infty$ for $\gamma < \vartheta_\varepsilon$.

\emph{Self-contained $\F_2$-Gram-rank and Arf-invariant derivation of $\alpha$ (matching~\cite{BCN89,BH12}):}
In $NO^\varepsilon(2m,2)$ (and in $VO^+(2m,2)$ after translating an independent set to contain $0$, adding $+1$ to $|C|$, since for $v \neq 0$, $v \not\sim 0 \iff Q_+(v) = 1$, and for $u, v \in V_+$, $Q_+(u+v) = 1 \iff B(u,v) = 1$), an independent set $C = \{v_1,\dots,v_s\} \subseteq V_\varepsilon$ satisfies $Q_\varepsilon(v_i) = 1$ and $B(v_i, v_j) = 1$ ($i \neq j$). Its $\F_2$-Gram matrix is $J_s - I_s$ of rank $2\lfloor s/2\rfloor \le 2m$, forcing $s \le 2m+1$. If $s \ge 2m$, then $v_1,\dots,v_{2m}$ form a basis defining an orthogonal symplectic basis $e_k := S_{k-1} + v_{2k-1}$, $f_k := S_{k-1} + v_{2k}$ ($S_{k-1} := \sum_{i=1}^{2k-2} v_i$, $1 \le k \le m$) with $Q_\varepsilon(e_k) = Q_\varepsilon(f_k) \equiv k \pmod 2$, forcing $\Arf(Q_\varepsilon) \equiv \sum_{k=1}^m k = \frac{m(m+1)}{2} \pmod 2$. Moreover, $s = 2m+1$ uniquely forces $v_{2m+1} = \sum_{i=1}^{2m} v_i$ with $Q_\varepsilon(v_{2m+1}) = 2m + \binom{2m}{2} \equiv m \pmod 2$, which equals $1$ iff $m$ is odd.
\begin{itemize}
  \item For $\varepsilon = +$ ($\Arf = 0$): $s \ge 2m$ requires $m \equiv 0,3 \pmod 4$, and $s = 2m+1$ requires $m \equiv 3 \pmod 4$. Reversing the symplectic construction (with $S_k = \sum_{j=1}^k(e_j + f_j)$) achieves $s = 2m$ ($m \equiv 0$), $s = 2m+1$ ($m \equiv 3$, adjoining $S_m$), and for $m \equiv 1,2 \pmod 4$ flipping the last pair to $Q_+(e_m) = Q_+(f_m) \equiv m+1 \pmod 2$ and adjoining $v_{2m-1} := S_{m-1} + e_m + f_m$ ($m \equiv 1$) or $S_{m-1}$ ($m \equiv 2$) achieves $s = 2m-1$ (giving $\alpha(NO^+) = s$ and $\alpha(VO^+) = s + 1$).
  \item For $\varepsilon = -$ ($\Arf = 1$): $s \ge 2m$ requires $m \equiv 1,2 \pmod 4$, and $s = 2m+1$ requires $m \equiv 1 \pmod 4$. Reversing the construction achieves $s = 2m+1$ ($m \equiv 1$), $s = 2m$ ($m \equiv 2$), and flipping the last pair achieves $s = 2m-1$ for $m \equiv 0,3 \pmod 4$ (with $v_{2m-1} := S_{m-1}$ for $m \equiv 0$ and $S_{m-1} + e_m + f_m$ for $m \equiv 3$).
\end{itemize}
Comparing $\alpha$ against $\vartheta$ gives $\alpha = \vartheta$ precisely at $VO^+(4,2), VO^+(6,2), NO^+(6,2)$, and strict exponential separation $\vartheta/\alpha = \Omega(2^m/m)$ in every other case.
\end{proof}

\section{Discussion}\label{sec:discussion}

In short, across the four core areas (Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos}) and four further groups of results (Sections~\ref{sec:ext-positivstellensatz}--\ref{sec:polar-contextuality}), this expanded edition establishes unconditional lower-bound theorems showing when algebraic, memory-limited, and semidefinite proof systems must use exponentially many written-out monomials, large working memory, deep decision DAGs, large algebraic refutation expressions, or high polynomial degree, together with complete $\NCSoS$-versus-$\SoS$ phase diagrams for the two Bell families (Section~\ref{sec:ncsos}) and exact Arf-invariant polar-graph contextuality transitions (Section~\ref{sec:polar-contextuality}, where the commutative degree in $[\alpha,\vartheta)$ is bounded in $[4, 2\alpha]$).

Natural next questions stand at the boundary of these results. For non-commutative algebraic proofs, proving super-polynomial formula-size lower bounds for static $\NCNS^{\text{2-sided}}$ when multipliers are represented as algebraic formulas rather than expanded sums of monomials remains open. For rich-gate Frege space, determining whether full-erasure space lower bounds extend to group families with no uniformly bounded abelian index and unbounded irreducible representation dimension (such as alternating groups $A_k$ as $k \to \infty$) remains open. For matrix Positivstellensatz certificates, proving linear-degree lower bounds for single high-dimensional control or spectral-gap instances with non-product coupling remains open. Finally, achieving a non-vanishing relative quantum--classical gap $(\beta_Q - \beta_C)/\beta_C = \Omega(1)$ paired with unboundedly growing commutative $\SoS$ degree inside a single complete phase-diagram family---and closing the $4 \le d_{\SoS} \le 2\alpha$ window on separated polar graphs $VO^+(2m,2)$ and $NO^\pm(2m,2)$---remain compelling open problems.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

{\raggedright}

\end{document}

%% file: fig1_before_after_v220.tex
\begin{figure}[p]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  box/.style={draw=black!75, rounded corners=2pt, line width=0.55pt, align=left, inner sep=2.2pt, anchor=north west},
  hdr/.style={font=\footnotesize\bfseries, anchor=north west, inner sep=0pt},
  lbl/.style={font=\scriptsize\bfseries, anchor=east, align=right}
]

\node[hdr] (ha) at (0, 0.00) {(a) Proofs with non-commuting variables (Theorem~\ref{thm:nc-pc-ns})};
\node[box, fill=priorK, text width=13.25cm] (a1) at ([xshift=2.45cm, yshift=-3.2pt]ha.south west) {Lower bounds for non-commutative computation~\cite{Nis91}; a characterization of Frege proofs by non-commutative formulas~\cite{LTW18}; for commuting variables, degree gaps between one-shot (Nullstellensatz) and step-by-step (polynomial calculus) proofs~\cite{Kra19}.};
\node[lbl] at (2.28,0 |- a1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (a2) at ([yshift=-2.4pt]a1.south west) {An exponential monomial-size gap between one-shot two-sided and step-by-step proofs over every nonzero ring; exact degree-preserving commutator simulation with explicit monomial-sum overhead.};
\node[lbl] at (2.28,0 |- a2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=13.25cm] (a3) at ([yshift=-2.4pt]a2.south west) {\textbf{Step by step:} degree~$2$ and $O(k^2 n)$ monomials.\; \textbf{One shot (two-sided):} at least $k^n$ written-out monomials over every nonzero unital ring.\; \textbf{Also:} over every field (including characteristic~$2$), refuting the commutative equations need not refute the non-commutative ones; left, right, and two-sided proofs separate cleanly.};
\node[lbl] at (2.28,0 |- a3.center) {Proved\\here};

\node[hdr] (hb) at ([xshift=-2.45cm, yshift=-7.5pt]a3.south west) {(b) Memory for strong-line proofs on lifted expander Tseitin with long blocks (Theorem~\ref{thm:frege-space})};
\node[box, fill=priorK, text width=13.25cm] (b1) at ([xshift=2.45cm, yshift=-3.2pt]hb.south west) {Cutting planes: space bounds with bounded weights; with unbounded weights, $5$ lines suffice~\cite{GPT15}. General length--memory lower bounds for low-communication proofs~\cite{HN12,GooP18}.};
\node[lbl] at (2.28,0 |- b1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (b2) at ([yshift=-2.4pt]b1.south west) {Group-product proof lines (fixed $r_0, D, \tau$, groups in $\mathcal{G}_D$): memory and decision-diagram depth bounds independent of group size. Mixed real-halfspace and congruence lines: explicit load-count trade-offs.};
\node[lbl] at (2.28,0 |- b2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.36cm] (b3l) at ([yshift=-2.4pt]b2.south west) {\textbf{Result 1 (group-product gates):}\\For fixed $r_0, D, \tau$ and at most $2^N$ axiom loads, memory needs $\Omega(N)$ axioms or $\Omega(N)$ gates; any decision diagram needs depth $\Omega(K)$ (independent of group size).};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.36cm] (b3r) at ([xshift=6.79cm]b3l.north west) {\textbf{Result 2 (halfspaces + congruences):}\\With polynomially many axiom loads, $o(N)$ axioms, and $o(N\log N)$ polynomial-modulus congruences in memory, a proof must hold $\Omega(N)$ halfspaces.};
\node[lbl] at (2.28,0 |- b3l.center) {Proved\\here};

\node[hdr] (hc) at ([xshift=-2.45cm, yshift=-7.5pt]b3l.south west) {(c) Degree of polynomial and matrix positivity certificates (Theorem~\ref{thm:matrix-putinar})};
\node[box, fill=priorK, text width=13.25cm] (c1) at ([xshift=2.45cm, yshift=-3.2pt]hc.south west) {Matrix Putinar existence~\cite{SH06} and fixed-constraint polynomial degree upper bounds~\cite{Hua25}; on the cube, a polynomial of Schm\"udgen degree~$4$ needs Putinar degree $\Omega(\varepsilon^{-1/8})$~\cite{BS24}, improved to $\Omega(\varepsilon^{-1/4})$~\cite[Thm.~2.12]{TB26}; worst-case degree rate $\Theta(\varepsilon^{-1/4})$ under a boundary regularity condition (LICQ)~\cite{TB26}.};
\node[lbl] at (2.28,0 |- c1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (c2) at ([yshift=-2.4pt]c1.south west) {The same $\Omega(\varepsilon^{-1/4})$ Putinar-vs.-Schm\"udgen gap on the simplex (known on the cube~\cite{TB26}, conjectured for any two transversal Archimedean constraints~\cite[Rem.~2.13]{TB26}), with an explicit constant and short elementary proof; linear-degree lower bounds for matrix certificates on product sets.};
\node[lbl] at (2.28,0 |- c2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (c3l) at ([yshift=-2.4pt]c2.south west) {\textbf{Result 1 (simplex, $x_1 x_2 + \varepsilon$):}\\Krivine, Schm\"udgen, and Stengle have degree~$2$; Putinar needs degree $> \varepsilon^{-1/4}/8$ (for $0 < \varepsilon \le 1$) and no certificate exists at $\varepsilon = 0$.};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (c3r) at ([xshift=6.79cm]c3l.north west) {\textbf{Result 2 ($m\times m$ matrix certificates):}\\Degree $\Omega(M)$ for Matrix-Putinar and Full Schm\"udgen on $M$ copies of any compact $\ge 2$-point spectrahedron (control, graph theory).};
\node[lbl] at (2.28,0 |- c3l.center) {Proved\\here};

\node[hdr] (hd) at ([xshift=-2.45cm, yshift=-7.5pt]c3l.south west) {(d) Classical versus quantum sum-of-squares certificates for Bell inequalities (Theorem~\ref{thm:ncsos-phases})};
\node[box, fill=priorK, text width=13.25cm] (d1) at ([xshift=2.45cm, yshift=-3.2pt]hd.south west) {For XOR games, degree-$2$ quantum sum-of-squares certificates are exact at the quantum maximum $\beta_Q$~\cite{Tsi87,Weh06,PNA10}; exact classical degrees for knapsack and odd-clique constraints~\cite{Gri01b,Lau03,FSP16}.};
\node[lbl] at (2.28,0 |- d1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (d2) at ([yshift=-2.4pt]d1.south west) {A connected infinite Bell family classifying every bound $\gamma$ with a growing additive quantum--classical gap (the relative gap tends to~$0$), or a single family stepping through four exact degree regimes.};
\node[lbl] at (2.28,0 |- d2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (d3l) at ([yshift=-2.4pt]d2.south west) {\textbf{Result 1 (odd cycle $\times$ hypercube):}\\Gap $\beta_Q - \beta_C \ge 2^d$. Below $\beta_C$: no certificate. For $\beta_C \le \gamma < \beta_Q$: no quantum proof, classical degree~$4$. For $\gamma \ge \beta_Q$: both degree~$2$.};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (d3r) at ([xshift=6.79cm]d3l.north west) {\textbf{Result 2 (odd cycle $\times$ odd clique, $2s+1$):}\\Four exact regimes as $\gamma$ grows: none, then classical degree $2s+2$, then $4$, then $2$ (no quantum proof for $\gamma < \beta_Q$; both degree~$2$ for $\gamma \ge \beta_Q$).};
\node[lbl] at (2.28,0 |- d3l.center) {Proved\\here};
\end{tikzpicture}
\caption{\textbf{Before and after this paper in four active proof-complexity areas.} Each panel reads top to bottom: \emph{Known before} (light blue), \emph{Not known before, to our knowledge} (gray), and \emph{Proved here} (green, Theorems~\ref{thm:nc-pc-ns}--\ref{thm:ncsos-phases}). In Panel~(a), $k \ge 2$ is the number of letters and $n \ge 1$ is the number of steps of the equation family. In Panel~(b), $N$ is the number of base variables before lifting (the lifted formula has $\Theta(N^2)$ variables or more), $K$ is the block length, $r_0$ is the number of factors in a gate, $\tau$ is the number of accepted values, and $\mathcal{G}_D$ is the class of groups of Theorem~\ref{thm:frege-space} (finite groups with irreducible representations of dimension at most $D$, or finite or infinite groups with a normal abelian subgroup of index at most $D$). In Panel~(d), $d$ is the dimension of the hypercube, $\gamma$ is the proposed upper bound on the game score, and $\beta_C, \beta_Q$ are the classical and quantum maxima.}
\label{fig:before-after}
\end{figure}

%% file: fig2_ncpc_vs_ncns_v210.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  sbox/.style={draw=black!75, rounded corners=2pt, line width=0.55pt, align=center, execute at begin node=\centering, inner sep=4pt, minimum height=1.85cm},
  arr/.style={->, >=stealth, thick, draw=black!75}
]
\node[font=\footnotesize\bfseries, anchor=west, text=green!45!black] at (0, 2.75) {Step-by-step proof ($\NCPC^{\mathrm{left}}/R$): Degree $2$, $(2k+1)n + 3$ Lines, $O(k^2 n)$ Monomials};
\node[sbox, fill=holdsK!30, text width=3.8cm] (d1) at (2.05, 1.30) {\textbf{Equation chain} $\mathcal{F}_{\mathrm{exp},k}^{(n)}$\\$x_0 = 0,\; x_n = 1_R$,\\$f_t := x_t - \sum_{j=1}^k a_j x_{t-1} = 0$};
\node[sbox, fill=holdsK!50, text width=4.3cm] (d2) at (6.80, 1.30) {\textbf{Left multiplication}\\From $x_{t-1}=0$, form $a_j x_{t-1}$\\($2k+1$ lines per step, degree~$2$)};
\node[sbox, fill=holdsK!75, text width=4.0cm] (d3) at (11.80, 1.30) {\textbf{Short dynamic refutation}\\Derives $x_n=0$, then $1_R$\\in $O(k^2 n)$ total monomials};
\draw[arr] (d1) -- (d2);
\draw[arr] (d2) -- (d3);

\node[font=\footnotesize\bfseries, anchor=west, text=ruledNow] at (0, -0.25) {One-shot two-sided proof ($\NCNS^{\text{2-sided}}/R$): Degree $\ge n + 1$, $\ge k^n$ Monomials};
\node[sbox, fill=priorK, text width=3.8cm] (s1) at (2.05, -1.70) {\textbf{One-shot certificate}\\$1_R = \sum L_{0,r} x_0 R_{0,r}$\\$+ \sum L_{t,r} f_t R_{t,r} + \dots$};
\node[sbox, fill=ruledBefore, text width=4.4cm] (s2) at (6.80, -1.70) {\textbf{One test map per word $u_0$}\\Map $\Theta_{u_0}$ ($u_0 \in \{a_1,\dots,a_k\}^n$)\\zeroes every $f_t$ and $x_n - 1_R$};
\node[sbox, fill=ruledNow!25, text width=4.0cm] (s3) at (11.80, -1.70) {\textbf{At least $k^n$ monomials}\\Each $L_{0,r}$ monomial serves\\at most one word $u_0$\\(out of $k^n$ words)};
\draw[arr] (s1) -- (s2);
\draw[arr] (s2) -- (s3);
\end{tikzpicture}
\caption{\textbf{Top: step by step, $O(k^2 n)$ monomials suffice. Bottom: a one-shot proof needs at least $k^n$ written-out monomials, exponentially more (Theorem~\ref{thm:nc-pc-ns}(3)).} Here $f_t := x_t - \sum_{j=1}^k a_j x_{t-1}$ ($1 \le t \le n$) over any nonzero unital associative ring $R$. Dynamic left polynomial calculus derives $x_n = 0$ and then $1_R$ at degree~$2$ in $O(k^2 n)$ total monomials. In contrast, for each of the $k^n$ length-$n$ words $u_0 \in \{a_1,\dots,a_k\}^n$, a deterministic stack-deletion ring homomorphism $\Theta_{u_0}$ annihilates every $f_t$ and $x_n - 1_R$ while ensuring that each monomial in the left multipliers $L_{0,r}$ of $x_0$ can contribute to $1_R$ for at most one word $u_0$, forcing degree $\ge n + 1$ and at least $k^n$ distinct monomials (the $k^n$ left-multiplier support bound is attained by $L_{0,1} = (a_1+\dots+a_k)^n$).}
\label{fig:ncpc-vs-ncns}
\end{figure}

%% file: fig3_matrix_pullback_v300.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw=black!75, rounded corners=2pt, line width=0.55pt, align=center, execute at begin node=\centering, inner sep=4pt, minimum height=3.45cm},
  arr/.style={->, >=stealth, thick, draw=black!75}
]
\node[box, fill=priorK, text width=4.35cm] (dom) at (2.30, 0) {\textbf{$M$-Fold Product $\mathcal{X}^M$}\\[3pt]
$\mathcal{K}_{\mathrm{KYP}}(A,B)$ (Passive Control)\\
$\mathcal{R}_{\mathrm{Ric}}$ (LQR Riccati)\\
$\mathcal{F}_{\mathrm{Fied},d}(\mu)$ (Fiedler Graph)\\[3pt]
\scriptsize Two points $X^\pm \in \mathcal{X}$, $t_{\mathcal{X}}(X^\pm)=\pm 1$};

\node[box, fill=holdsK!45, text width=4.35cm] (pull) at (7.55, 0) {\textbf{Degree-$1$ Change of Variables $\Phi$}\\[3pt]
$\Phi(X_e) := \frac{1+z_e}{2}X^+ + \frac{1-z_e}{2}X^-$\\[3pt]
$G(\Phi(X_e)) \equiv \bigl(\frac{1+z_e}{2}S_+ + \frac{1-z_e}{2}S_-\bigr)^2$\\[3pt]
\scriptsize mod $z_e^2-1$ (endpoint roots $S_\pm \implies$ deg-$1$ factor)};

\node[box, fill=ruledNow!20, text width=4.45cm] (sos) at (12.85, 0) {\textbf{No Low-Degree Certificate}\\[3pt]
Trace collapses $m\times m$ proof\\
to scalar $\SoS$ on Grigoriev's\\
hard parity system\\[3pt]
\scriptsize \textbf{Result: $F_A \succeq \varepsilon I_m$ has NO deg-$2R$ proof}\\
\scriptsize Putinar: $R < \tfrac{\eta}{9}M$\\
\scriptsize Full Schm\"udgen: $R < \tfrac{\eta}{18}M$};

\draw[arr] (dom) -- (pull);
\draw[arr] (pull) -- (sos);
\end{tikzpicture}
\caption{\textbf{Degree-$1$ positive-semidefinite (PSD) square-root pullback for $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen lower bounds on $M$-fold products $\mathcal{X}^M$.} Idea: let each matrix variable $X_e$ switch between two feasible points $X^\pm \in \mathcal{X}$ separated by an affine readout $t_{\mathcal{X}}(X^\pm) = \pm 1$. Modulo $z_e^2 - 1$, this degree-$1$ change of variables $\Phi$ turns every defining linear matrix inequality $G(X_e) \succeq 0$ into a square of a degree-$1$ matrix polynomial (using endpoint square roots $S_\pm := G(X^\pm)^{1/2}$). Taking the trace then converts any low-degree matrix certificate of $F_A \succeq \varepsilon I_m$ into a scalar sum-of-squares refutation of the Tseitin parity system on an $n$-vertex $3$-regular $\eta$-edge-expander ($M = \frac{3}{2}n$ edges, where $\eta$ is the graph's edge-expansion constant), which Grigoriev~\cite{Gri01a} proved cannot exist at low degree: this rules out degree-$2R$ certificates for $R < \frac{\eta}{9}M$ (Matrix-Putinar, zero degree inflation) and $R < \frac{\eta}{18}M$ (Full Matrix-Schm\"udgen, at most factor-$2$ inflation).}
\label{fig:matrix-pullback}
\end{figure}

%% file: fig4_ncsos_phases_v210.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  seg/.style={draw=black!80, line width=0.55pt, align=center, execute at begin node=\centering, minimum height=1.14cm, inner sep=3pt, anchor=west}
]
\node[font=\footnotesize\bfseries, anchor=west] at (0, 2.38) {(a) Connected family $\mathcal{B}_{L(C_{2m+1}\square Q_d)}$ ($n = 2^d(2m+1)$ vertices): additive gap $\beta_Q - \beta_C \ge 2^d$};
\node[seg, fill=ruledBefore, text width=2.70cm] at (0.00, 1.35) {\textbf{Regime 1}\\$\gamma < \beta_C$\\No certificate};
\node[seg, fill=holdsK!65, text width=7.25cm] at (2.95, 1.35) {\textbf{Regime 2 (width $\ge 2^d = \Theta(n/m)$):}\; $\gamma \in [\beta_C,\, \beta_Q)$\\$\NCSoS = \infty$ (no quantum proof)\; vs.\; \textbf{exact $d_{\SoS} = 4$}\\(alternating-chord odd-cycle $\SoS_4$)};
\node[seg, fill=priorK, text width=4.05cm] at (10.45, 1.35) {\textbf{Regime 3:}\; $\gamma \ge \beta_Q$\\$\NCSoS = \SoS = 2$\\(zero-commutator $\NCSoS_2$)};
\draw[thick] (2.93, 0.77) -- (2.93, 0.63);
\draw[thick] (10.43, 0.77) -- (10.43, 0.63);
\node[font=\scriptsize, anchor=north] at (2.93, 0.62) {$\beta_C = 2^d(2d(2m+1)+8m)$};
\node[font=\scriptsize, anchor=north] at (9.65, 0.62) {$\beta_Q = 2^d(2m+1)(2d+2+2\cos\tfrac{\pi}{2m+1})$};
\draw[->, >=stealth, thick] (13.45, 0.28) -- (14.70, 0.28) node[midway, below, font=\scriptsize] {$\gamma$ grows};

\node[font=\footnotesize\bfseries, anchor=west] at (0, -0.58) {(b) Four-regime family $\mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$ ($m \ge 1, s \ge 2$): classical degree $2s+2 \to 4 \to 2$};
\node[seg, fill=ruledBefore, text width=2.20cm] at (0.00, -1.60) {\textbf{Regime 1}\\$\gamma < \beta_C$\\No certificate};
\node[seg, fill=holdsK!85, text width=4.20cm] at (2.45, -1.60) {\textbf{Regime 2} (width $2m+1$)\\$\NCSoS = \infty$ vs.\ \textbf{$d_{\SoS} = 2s+2$}\\(knapsack $\SoS_{2s+2}$)};
\node[seg, fill=holdsK!45, text width=4.15cm] at (6.90, -1.60) {\textbf{Regime 3} (width $\ge 2s+1$)\\$\NCSoS = \infty$ vs.\ \textbf{$d_{\SoS} = 4$}\\(odd-cycle $\SoS_4$)};
\node[seg, fill=priorK, text width=3.20cm] at (11.30, -1.60) {\textbf{Regime 4:}\; $\gamma \ge \beta_Q$\\$\NCSoS = \SoS = 2$\\(zero-commutator)};
\draw[thick] (2.43, -2.18) -- (2.43, -2.32);
\draw[thick] (6.88, -2.18) -- (6.88, -2.32);
\draw[thick] (11.28, -2.18) -- (11.28, -2.32);
\node[font=\scriptsize, anchor=north] at (2.43, -2.33) {$\beta_C$};
\node[font=\scriptsize, anchor=north] at (6.88, -2.33) {$\beta_* = \beta_C + 2m + 1$};
\node[font=\scriptsize, anchor=north] at (11.28, -2.33) {$\beta_Q$};
\draw[->, >=stealth, thick] (12.85, -2.50) -- (14.70, -2.50) node[midway, below, font=\scriptsize] {$\gamma$ grows};
\end{tikzpicture}
\caption{\textbf{Complete non-commutative ($\NCSoS$) versus commutative ($\SoS$) sum-of-squares phase diagrams (Theorem~\ref{thm:ncsos-phases}).} Here $\gamma$ is the proposed upper bound being certified on the Bell operator $\mathcal{B}_L$, $\beta_C$ is the classical maximum score, and $\beta_Q$ is the quantum maximum score. Each box gives the smallest degree of a sum-of-squares proof of $\gamma I - \mathcal{B}_L \ge 0$: $d_{\SoS}$ for classical (commuting) variables and $\NCSoS$ for quantum (non-commuting) variables; $\infty$ means that no proof of any degree exists, and \emph{No certificate} means $\gamma < \beta_C$ is below even the classical maximum. Every $\gamma \in \R$ is classified: (a)~on $n = 2^d(2m+1)$ vertices, $\mathcal{B}_{L(C_{2m+1}\square Q_d)}$ has additive separation $\beta_Q - \beta_C \ge 2^d = \Theta(n/m)$ with $\NCSoS = \infty$ versus exact $d_{\SoS} = 4$; (b)~$\mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$ steps through four exact regimes ($d_{\SoS} = 2s+2 \to 4 \to 2$).}
\label{fig:ncsos-phases}
\end{figure}

%% file: fig5_polar_contextuality_v210.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  cell/.style={draw=black!75, line width=0.5pt, align=center, execute at begin node=\centering, minimum height=1.22cm, inner sep=2.5pt, anchor=west},
  lbl/.style={font=\scriptsize\bfseries, anchor=east, align=right}
]
\node[font=\footnotesize\bfseries, align=center] at (8.00, 3.85) {Polar Graphs $VO^+(2m,2)$ and $NO^\pm(2m,2)$: Classical $\alpha$ vs.\ Quantum $\vartheta$ (Theorem~\ref{thm:polar-contextuality})};

\node[font=\scriptsize\bfseries, align=center] at (3.78, 3.20) {$m = 2$};
\node[font=\scriptsize\bfseries, align=center] at (6.13, 3.20) {$m = 3$};
\node[font=\scriptsize\bfseries, align=center] at (8.48, 3.20) {$m = 4$};
\node[font=\scriptsize\bfseries, align=center] at (12.52, 3.20) {$m \ge 5\ (\vartheta/\alpha = \Omega(2^m/m))$};

\node[lbl] at (2.55, 2.34) {$VO^+(2m,2)$\\$\vartheta = 2^m$};
\node[cell, fill=priorK, text width=2.15cm] at (2.70, 2.34) {$\alpha = \vartheta = 4$\\No gap (degree~$2$)};
\node[cell, fill=priorK, text width=2.15cm] at (5.05, 2.34) {$\alpha = \vartheta = 8$\\No gap (degree~$2$)};
\node[cell, fill=holdsK!65, text width=2.15cm] at (7.40, 2.34) {\textbf{Transition}\\$\alpha=9 < 16=\vartheta$};
\node[cell, fill=holdsK!80, text width=5.35cm] at (9.75, 2.34) {$\alpha \in \{2m, 2m+1, 2m+2\} < 2^m$\\$\NCSoS=\infty$ vs.\ $4 \le d_{\SoS} \le 2\alpha$\\on $[\alpha, 2^m)$};

\node[lbl] at (2.55, 0.96) {$NO^+(2m,2)$\\$\vartheta = 2^m - 1$};
\node[cell, fill=unknownK, text width=2.15cm] at (2.70, 0.96) {Outside the\\family ($m \ge 3$)};
\node[cell, fill=priorK, text width=2.15cm] at (5.05, 0.96) {$\alpha = \vartheta = 7$\\No gap (degree~$2$)};
\node[cell, fill=holdsK!65, text width=2.15cm] at (7.40, 0.96) {\textbf{Transition}\\$\alpha=8 < 15=\vartheta$};
\node[cell, fill=holdsK!80, text width=5.35cm] at (9.75, 0.96) {$\alpha \in \{2m-1, 2m, 2m+1\} < 2^m - 1$\\$\NCSoS=\infty$ vs.\ $4 \le d_{\SoS} \le 2\alpha$\\on $[\alpha, 2^m-1)$};

\node[lbl] at (2.55, -0.42) {$NO^-(2m,2)$\\$\vartheta = 2^{m-1}+2$};
\node[cell, fill=unknownK, text width=2.15cm] at (2.70, -0.42) {Outside the\\family ($m \ge 3$)};
\node[cell, fill=holdsK!65, text width=2.15cm] at (5.05, -0.42) {\textbf{Separated}\\$\alpha=5 < 6=\vartheta$};
\node[cell, fill=holdsK!75, text width=2.15cm] at (7.40, -0.42) {\textbf{Separated}\\$\alpha=7 < 10=\vartheta$};
\node[cell, fill=holdsK!80, text width=5.35cm] at (9.75, -0.42) {$\alpha \in \{2m-1, 2m, 2m+1\} < 2^{m-1}+2$\\$\NCSoS=\infty$ vs.\ $4 \le d_{\SoS} \le 2\alpha$\\on $[\alpha, \vartheta)$};
\end{tikzpicture}
\caption{\textbf{Classical-versus-quantum contextuality transitions on the polar-graph families $VO^+(2m,2)$ and $NO^\pm(2m,2)$ (Theorem~\ref{thm:polar-contextuality}).} Here $\alpha$ is the classical maximum (independence number) and $\vartheta$ is the quantum maximum (Lov\'asz number). \emph{Blue} cells: $\alpha = \vartheta$ (no gap; both classical $\SoS$ and quantum $\NCSoS$ certificates have degree~$2$ for $\gamma \ge \alpha$). \emph{Green} cells: $\alpha < \vartheta$ (separated; for $\alpha \le \gamma < \vartheta$ no quantum $\NCSoS$ certificate exists, while a classical $\SoS$ certificate of degree between $4$ and $2\alpha$ exists, with ratio $\vartheta/\alpha$ growing like $2^m/m$). \emph{Gray} cells: the $NO^\pm$ families start at $m = 3$. Both $VO^+(2m,2)$ and $NO^+(2m,2)$ transition at $m = 4$, whereas $NO^-(2m,2)$ is strictly separated for every $m \ge 3$.}
\label{fig:polar-contextuality}
\end{figure}